\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{hyp}[thm]{Hypothesis}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\PP}{\mathbb P}\newcommand{\CH}{\mathrm{CH}}
\tikzset{base/.style={rectangle,draw=black!75,align=center,inner sep=3pt,font=\small,text width=39mm,minimum height=11mm},
inside/.style={base,thin},outside/.style={base,dashed,draw=citeblue},result/.style={base,thick,fill=black!8},assume/.style={base,draw=linkred,double,double distance=.8pt,line width=.7pt},arr/.style={-{Stealth[length=2mm]},semithick}}
\newcommand{\figlegend}{\par\smallskip{\footnotesize Thin borders indicate internal steps, dashed borders external inputs, double borders hypotheses and shaded boxes main results. Arrows run from premises to conclusions.\par}}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{17 December 2026}

\newcommand{\Lef}{\mathbb L}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Bir}{\operatorname{Bir}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Kvar}{K_0(\Var_{\C})}
\title[Products of Dwork quintics and their mirrors]{Dominant maps, derived equivalence and classes of products of Dwork quintics and their mirrors}
\hypersetup{pdftitle={Dominant maps, derived equivalence and classes of products of Dwork quintics and their mirrors},pdfauthor={Santiago Pineda Montoya}}
\begin{document}
\lefthyphenmin=3\relax\righthyphenmin=3\relax
\hyphenation{Dwork crepant Fermat}
\begin{abstract}
A dominant rational map between products of smooth connected projective varieties of the same dimension at least two separates into single-factor maps if each target factor carries a nonzero top form and each source factor has no intermediate holomorphic forms. We apply this observation to classify smooth Dwork hypersurfaces of degrees at least five, including products mixing dimensions, up to stable birational equivalence. For quintic threefolds together with their mirrors, independent symplectic monodromy imposes an integral degree restriction and recovers all labelled multiplicities from the derived category. We compare arbitrary smooth projective crepant models by piecewise isomorphism. We prove algebraic independence in the Grothendieck ring of the original and mirror classes together with the affine line and both Fermat classes under the same symplectic hypothesis. Joint divisibility conditions on integral cohomology at five distinguish all multiplicities even if auxiliary Jacobians coincide. This independence persists after inverting all nonempty varieties and, more generally, signed sums with nonzero net count of top-dimensional components. This applies to arbitrary distinct transcendental labels. On curves over number fields with distinct nonconstant fifth powers it holds at all but finitely many points of bounded degree. For prescribed nonzero rational labels we use an external monodromy theorem. A dominant rational map from a mirror back to its original would require curve centres of total genus at least one hundred in every resolution by smooth blow-ups. We identify its exceptional lattice under the monodromy hypothesis and also at the Fermat fibre. There the cyclotomic action forces the degree of any map changing type to be divisible by $25$. For every smooth complex label a correspondence calculation prescribes an isogeny factor in the product of the centre Jacobians without a monodromy assumption. Existence of the reverse map remains open here.

\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection*{Models and notation}
Let $D_t$ be the smooth complex projective threefold
\[
 D_t=\left\{\sum_{i=0}^4 x_i^5=5t\prod_{i=0}^4 x_i\right\}\subset\PP^4,
 \qquad t^5\ne1.
\]
Replacing $t$ by $\zeta t$ with $\zeta^5=1$ gives an isomorphic threefold. We choose one representative per value of $t^5$ and call it a label. Put
\[
 H=\ker\big((\mu_5)^5\xrightarrow{\ \prod\ }\mu_5\big)/\mu_5,\qquad
 q_t\colon D_t\dashrightarrow W_t ,
\]
where the denominator is diagonal, $W_t$ is one fixed smooth projective crepant model obtained by toric subdivision of $D_t/H$, and $q_t$ is the quotient followed by the inverse birational identification. The model is described in Section~\ref{sec:blocks}. All products are finite, repetitions are allowed, and the empty product is a point. Write
\[
 X=\prod_t D_t^{d_t(X)}\times W_t^{b_t(X)},\qquad
 m_t(X)=d_t(X)+b_t(X).
\]
A map will mean a rational map over $\C$ unless indicated otherwise. We write $\Lef=[\mathbb A^1]$ in $\Kvar$.

The quotient map makes the distinction between two classification problems concrete. A dominant map of degree $125$ exists for every smooth label. Its graph identifies the spaces carrying the two holomorphic volume forms over $\Q$, although the third Betti numbers are $204$ and $4$. A product can therefore retain its number of rank-four summands at each label even while the dimensions of its factors' middle cohomology change. We ask which information survives passage to a rational map, a derived category or a class in the ring of varieties.

There are two ways in which multiplicities enter the answer. On a product of varieties the top forms of the individual factors exclude mixed dependence of a dominant map on several coordinates. On a product of cohomological representations one can vary one trace at a time. The resulting orders of vanishing record the two multiplicities separately. A polynomial relation requires a further step because the same trace occurs on both sides of the quotient. Ordinary traces see the other $200$ dimensions but can lose information if two auxiliary factors coincide. We keep the integral lattice inside the middle cohomology. A pair of choices of an output vector at each label measures its contribution to the denominator of a rank-one operator. The resulting submodules distinguish the two sorts of multiplicities simultaneously.

\subsection*{Scope and antecedents}
Koll\'ar and Larsen \cite[Theorem~3]{KL} prove that a dominant
rational map from a smooth simply connected projective
Calabi--Yau variety to a non-uniruled variety factors through
a direct factor, with a generically finite map from that factor.
The setting here specifies the projections in advance. Our
criterion uses only spaces of holomorphic forms. In particular
it imposes no condition on the fundamental group or the numerical
canonical class of the source and it allows an auxiliary factor.
The equal dimension of the displayed factors and the top forms
on the targets are important for this version.

Bini and Garbagnati \cite[Proposition~3.2]{BG} compute the automorphism group of a generic member of the Dwork pencil in the dimensions under consideration. We give a uniform test for projective equivalence of two possibly distinct smooth members. Its combination with separation of rational maps treats repetitions and stabilization, with no genericity condition for the original hypersurfaces. For a change of crepant model, the piecewise isomorphism theorem of Ivorra and Sebag \cite[Corollary~5.6(1)]{IS} already applies to individual threefolds. We use it factor by factor.

Katz \cite{Katz} supplies the geometric monodromy of Dwork character spaces. For prescribed rational parameters our arithmetic input is the simultaneous monodromy assertion in Pineda Montoya, \emph{Simultaneous arithmetic monodromy and Tate classes for rational mirror quintics} \cite[Theorem~A]{PMmon}. We isolate the exact projection needed in Hypothesis~\ref{hyp:sep} and keep this use conditional on that external result. For our applications it suffices to choose one coefficient prime. Neither a period-orbit hypothesis nor the algebraicity of general Hodge classes enters the classification.

Larsen and Lunts \cite[Theorem~2.3 and Proposition~2.7]{LL} identify the quotient by $\Lef$ with a monoid ring. Their result reduces independence in the quotient to distinctness of stable birational classes. Lifting independence together with $\Lef$ calls for another argument, since Borisov \cite{Bor} showed that $\Lef$ is a zero divisor. Naumann \cite[Theorem~2]{Nau} gives a criterion via weight one in a Galois realization. Here every threefold has zero first cohomology. We use the two contributions to weight three and analyze the remaining trace functions when an original and a mirror share a label.

A second approach uses Bittner's presentation \cite[Theorem~3.1]{Bit} and the additive integral realization method of Efimov \cite[\S3]{Efi}. We retain a rational Galois action on a Betti lattice localized at five. This detects polynomial independence in cases where character calculations alone would require an extra rank test. For arbitrary moving labels we use Long's joint monodromy lemma \cite[Lemma~7.1]{Long}, including his calculation with the double logarithm. We give the details for the original hypersurface periods. The fixed part theorem of Schmid \cite[Theorem~7.22]{Schmid} and bounded-degree specialization of Cadoret and Tamagawa \cite[Theorem~1.1]{CT} allow us to distinguish the geometric input from the assertion at algebraic points.

\subsection*{Main results}

\begin{introtheorem}\label{A}
Fix integers $n\ge2$ and $a,b\ge0$. Let $(X_i)_{1\le i\le a}$ and
$(Z_j)_{1\le j\le b}$ be smooth connected projective complex
$n$-folds. Let $R$ be a smooth connected projective complex variety.
Suppose that
\[
 \begin{aligned}
 H^0(X_i,\Omega_{X_i}^p)&=0 &&(1\le i\le a,\ 0<p<n),\\
 H^0(Z_j,K_{Z_j})&\ne0 &&(1\le j\le b),\\
 H^0(R,\Omega_R^n)&=0 .
 \end{aligned}
\]
A rational map
\[
 f:R\times\prod_{i=1}^a X_i\dashrightarrow\prod_{j=1}^b Z_j
\]
is dominant if and only if there exist an injection
$\sigma:\{1,\ldots,b\}\hookrightarrow\{1,\ldots,a\}$ and dominant
rational maps $h_j:X_{\sigma(j)}\dashrightarrow Z_j$ such that
\[
                   \pr_{Z_j}\circ f=h_j\circ\pr_{X_{\sigma(j)}}
                        \quad(1\le j\le b).
\]
These data are unique. If $R$ is a point and $a=b$, then
$\deg f=\prod_{j=1}^b\deg h_j$ for every dominant $f$.

For any two finite products $X,Y$ of smooth original Dwork
quintics, allowing zero and all other smooth labels, one has
\[
 X\sim_{\rm sb}Y
   \quad\Longleftrightarrow\quad
 d_t(X)=d_t(Y)\ \text{for every label }t
   \quad\Longleftrightarrow\quad X\simeq Y ,
\]
where $\sim_{\rm sb}$ denotes stable birational equivalence over $\C$.
\end{introtheorem}
The dimension constraint in the first assertion is useful for dominant maps. For stable birational maps the inverse permits us to remove the factors of smallest dimension and repeat. Section~\ref{sec:fact} gives this argument and applies it simultaneously to smooth degree-$d$ Dwork hypersurfaces in $\PP^{d-1}$ for all $d\ge5$.

The next question is whether maps can change a label once mirrors are included. A dominant map must preserve the summand carrying a top form. Within that summand the integral graph, and in particular its primitive normalization on the full middle cohomology, controls the degree.

For a smooth label put $V_t=H^3(W_t,\Q)$ and let $M_t$ be the
kernel of averaging over $H$ on $H^3(D_t,\Q)$. The group in
Hypothesis~\ref{hyp:sep} is the identity component of joint algebraic
Galois monodromy, after descent to a finitely generated field and
comparison at a prime $\ell$. On a finite set $T$ of nonzero labels
we require its projection to the mirror factors to contain
$\prod_{t\in T}\Sp(V_t\otimes\overline\Q_\ell)$. The hypothesis
places no separation condition on the $M_t$. It suffices to take distinct transcendental labels, by Theorem~\ref{GIV} below. One may add distinct rational labels different from $0,1$ under the arithmetic assertion of \cite[Theorem~A]{PMmon}, used at a single coefficient prime. We treat that assertion as an external hypothesis throughout. Theorem~\ref{F} supplies rational families for which no such input is necessary.

\begin{introtheorem}\label{B}
Let $T$ be a finite set of distinct nonzero smooth labels, and put
$T^+=T\cup\{0\}$. In parts \textup{(i)} and \textup{(ii)}
assume Hypothesis~\ref{hyp:sep} for $T$ at one prime and let
$X,Y$ be products with labels in $T^+$.

\smallskip\noindent\textup{(i) Matching.}
Every dominant rational map $f:X\dashrightarrow Y$ matches
target factors to distinct source factors of the same label.
Such a map exists if and only if for every $t\in T^+$ one has
\[
 \begin{aligned}
 &m_t(X)\ge m_t(Y),\\
 &d_t(X)<d_t(Y)\quad\Longrightarrow\quad
             \exists\text{ a dominant }h_t:W_t\dashrightarrow D_t .
 \end{aligned}
\]

\smallskip\noindent\textup{(ii) Degrees.}
Suppose $\dim X=\dim Y$ and $f$ is dominant.
Write $\Delta_t=|d_t(X)-d_t(Y)|$. If the label zero is absent
and $\nu$ counts all matched pairs of opposite types, then
\[
 \deg f=125^\nu a^2=125^{\sum_{t\in T}\Delta_t} b^2,
                         \qquad a,b\in\Z_{>0}.
\]
With zero allowed, every such map satisfies
\[
 \deg f=125^{\sum_{t\in T}\Delta_t}25^{\Delta_0}c,\qquad
 c\in\Z_{>0},\quad
 v_l(c)\in2\Z\ \text{for every prime }l\equiv2,3,4\bmod5 .
\]

\smallskip\noindent\textup{(iii) Exceptional cohomology.}
For any smooth label $t$ suppose a dominant rational map
$W_t\dashrightarrow D_t$ of degree $d$ has a resolution
\[
 W_t\xleftarrow{p} Z\xrightarrow{r}D_t
\]
in which $p$ is a sequence of blow-ups at smooth points and
along connected smooth curves $C_i$. Then $\sum_i g(C_i)\ge100$.
If $t=0$ or $\{t\}$ satisfies Hypothesis~\ref{hyp:sep}, let
$e$ be the averaging projector for $H$, $M_t=\ker e$ in
$H^3(D_t,\Q)$ and $N=H^3(D_t,\Z)_{\rm free}\cap M_t$.
The pairing dual $N^\vee$ of this rank-$200$ lattice admits
an integral embedding
\[
 \begin{aligned}
 \tau:N^\vee&\lhook\joinrel\longrightarrow
                  E_p=\bigoplus_i H^1(C_i,\Z)(-1),\\
 (1-e)x&\longmapsto(1-p^*p_*)r^*x
              \qquad(x\in H^3(D_t,\Z)_{\rm free}).
 \end{aligned}
\]
Using the negative sum of the curve pairings on $E_p$, we have
\[
 \langle\tau u,\tau v\rangle_{E_p}=d\langle u,v\rangle_{M_t},
 \qquad
 [E_p:\tau N^\vee]=d^{100}/25^2
                    \quad\text{if }\sum_i g(C_i)=100 .
\]

\smallskip\noindent\textup{(iv) Centre Jacobians.}
In \textup{(iii)} assume only $t\in\Q\setminus\{0,1\}$.
For the abelian surfaces $P_{v,t}$ of Section~\ref{sec:shared}
there is a complex abelian variety $B'$ with
\[
 \prod_i\operatorname{Jac}(C_i)\ \sim\
 P_{3,t}^{20}\times P_{4,t}^{30}\times B',\qquad
 \dim B'=\sum_i g(C_i)-100 ,
\]
where $\sim$ denotes isogeny over $\C$.
If both surfaces are geometrically simple, then
\[
 \sum_i g(C_i)\ge100+\#\{i:g(C_i)\ \text{is odd}\}.
\]
Both surfaces are geometrically simple whenever
$\operatorname{ord}_p(t)>0$ at some prime $p\equiv1\bmod5$.
\end{introtheorem}
Sections~\ref{sec:integral} and~\ref{sec:degrees} prove the degree and lattice assertions. Section~\ref{sec:shared} proves the isogeny and parity assertions. Corollary~\ref{centres:all} extends the isogeny assertion to all smooth complex labels using the curve correspondences. It gives the parity bound also at zero and at all rational labels other than $0,1,-1$. The degree restriction does not assert that every indicated square factor occurs.
In particular the criterion in \textup{(i)} isolates the unresolved
existence question at a single label. No reverse map is needed if
$d_t(X)\ge d_t(Y)$ for all $t$.

The preceding argument uses an individual graph. A derived equivalence of two products has a kernel whose cohomology class can mix many degrees. Restricting the Galois action to the kernel of the Tate character lets us take the alternating trace of that whole transformation. For clarity, a piecewise isomorphism below means a pair of finite partitions into locally closed subvarieties with pairwise isomorphic parts.

\begin{introtheorem}\label{C}
Assume Hypothesis~\ref{hyp:sep} for a finite set $T$ of distinct
nonzero smooth labels. Fix one smooth projective crepant
model $W_t$ obtained by toric subdivision at each $t\in T\cup\{0\}$. For any two products $X,Y$
of these models and the corresponding originals, the following
conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item $(d_t(X),b_t(X))=(d_t(Y),b_t(Y))$ for every $t\in T\cup\{0\}$.
\item $X\simeq Y$ over $\C$.
\item $X$ and $Y$ are birational over $\C$.
\item $X$ and $Y$ are stably birational over $\C$.
\item There exists a $\C$-linear exact equivalence
$D^b(\operatorname{Coh}X)\simeq D^b(\operatorname{Coh}Y)$.
\item $X$ and $Y$ are piecewise isomorphic over $\C$.
\item $[X]=[Y]$ in $\Kvar$.
\item $[X]=[Y]$ in $\Kvar/(\Lef)$.
\item There exists $\Gamma\in\CH^{\dim X}(X\times Y)_{\Q}$
whose action
\[
 \Gamma_*:H^i(X,\Q)\longrightarrow H^i(Y,\Q),\quad
 x\longmapsto(\pr_Y)_*(\pr_X^*x\cup[\Gamma])
\]
is an isomorphism for every integer $i$.
\end{enumerate}
If each mirror factor is allowed its own smooth projective
crepant resolution of the given quotient, the conditions other
than \textup{(ii)} remain equivalent.
\end{introtheorem}
Section~\ref{sec:derived} treats the change of model on
individual threefolds before taking exterior products.

Theorem~\ref{C} distinguishes individual monomials. For a polynomial relation there may be many monomials with different coefficients. The role of a common label becomes visible by subtracting the traces of the two kinds of factors. Their rank-four contributions cancel, leaving one complementary trace and an explicit polynomial in the Tate character.

\begin{introtheorem}[Polynomial independence]\label{D}
Let $T$ be a finite set of distinct nonzero smooth labels satisfying
Hypothesis~\ref{hyp:sep} at a prime $\ell$. Then the map
\[
 \Z[x_t,y_t\mid t\in T\cup\{0\}]\longrightarrow\Kvar/(\Lef),
 \qquad (x_t,y_t)\longmapsto([D_t],[W_t])
\]
is injective. Moreover the full evaluation homomorphism
\[
 \begin{aligned}
 \Z[L,x_t,y_t\mid t\in T\cup\{0\}]&\longrightarrow\Kvar,\\
 (L,x_t,y_t)&\longmapsto(\Lef,[D_t],[W_t])
 \end{aligned}
\]
is injective, without any condition on auxiliary isogenies.
Write $A$ for its image. If $b=\sum_i n_i[Z_i]$, with $n_i\in\Z$
and $\dim Z_i\le d$, let $h_d(Z_i)$ count the irreducible
components of dimension $d$. Then
\[
 \sum_i n_i h_d(Z_i)\ne0
 \quad\Longrightarrow\quad \operatorname{Ann}_{\Kvar}(b)\cap A=0 .
\]
In particular the evaluation stays injective after localization at
the classes of all nonempty complex varieties.

There is also a test using only rational characters.
For subsets $I,J\subseteq T$, put $S=I\cap J$.
Let $G$ be the connected group of Section~\ref{sec:blocks} at
$\ell$, with $m$ the character on $\Q_\ell(-1)$ and $w_s$ the
trace on $M_s$. If
\[
     (m,(w_s)_{s\in S}):G\longrightarrow
              \mathbb A^{1+|S|}_{\overline\Q_\ell}
         \quad\text{has Zariski dense image},
\]
the evaluation homomorphism below is injective.
\[
 \begin{aligned}
 \rho_{I,J}:\Z[L,(x_t)_{t\in I},(y_u)_{u\in J}]&\longrightarrow\Kvar,\\
 L&\longmapsto\Lef,\qquad
 x_t\longmapsto[D_t],\qquad y_u\longmapsto[W_u].
 \end{aligned}
\]
The density hypothesis holds in either of the following situations.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item $|S|\le1$.
\item $T=T_c\sqcup T_v$ with $T_c\subset\Q\setminus\{0,1\}$,
$T_v$ algebraically independent over $\overline\Q$, and
$|S\cap T_c|\le1$.
\end{enumerate}
\end{introtheorem}
The proof modulo $\Lef$ is in Section~\ref{sec:ring}.
\hyperref[thm:fullring]{Theorem~\ref*{thm:fullring}} proves full
independence by an integral argument. Theorem~\ref{thm:external}
proves the annihilator assertion. Section~\ref{sec:ring}
also proves the rational criterion and both its ranges. Part (b) permits arbitrarily many common transcendental labels. No independence of the traces of several fixed rational labels is assumed in that assertion.

For the rational character test with several prescribed labels the arithmetic of the complementary pieces matters. To each such label we associate two genus-two Jacobians. The point count expresses the missing trace as a weighted sum of their traces. Keeping track of geometric isogenies then gives a finite linear algebra problem. A useful sufficient test needs only the prime divisors of the numerator of $t^5-1$.

\begin{introcorollary}\label{E}
Let $T=T_c\sqcup T_v$ satisfy the hypotheses of
Theorem~\ref{D}\textup{(b)} except for the bound on the
number of common rational labels. For $I,J\subseteq T$ put
$R=I\cap J\cap T_c$. Define
\[
 \mathcal C_t=\{p\text{ prime}:p\ne5,\
                         \operatorname{ord}_p(t^5-1)>0\}
                  \quad(t\in R).
\]
Suppose that at least one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item The $2|R|$ surfaces $P_{v,t}$ for
$(v,t)\in\{3,4\}\times R$ of Section~\ref{sec:shared} are
pairwise geometrically nonisogenous.
\item $\mathcal C_s\ne\mathcal C_t$ for any distinct $s,t\in R$.
\end{enumerate}
Then the characters
\[
       m,\quad (F_{D_t})_{t\in I\cup\{0\}},\quad
                      (F_{W_t})_{t\in J\cup\{0\}}
\]
are algebraically independent on $G$, where $F_X$ denotes the
alternating trace of the full cohomology of $X$.
In particular the extension of $\rho_{I,J}$ sending $x_0$ and $y_0$
to $[D_0]$ and $[W_0]$, respectively, is injective. No
simplicity assumption is imposed on the surfaces.

In particular, under \cite[Theorem~A]{PMmon} for each finite
sublist, there exists a sequence of distinct $t_j\in\Q\setminus
\{0,1\}$ for which
\[
 \{\Lef,[D_0],[W_0]\}\cup
 \{[D_{t_j}],[W_{t_j}]:j\ge1\}
\]
is algebraically independent over $\Z$ in $\Kvar$. One may
adjoin $[D_u],[W_u]$ for every $u$ in any family algebraically
independent over $\overline\Q$.
\end{introcorollary}
The proof in Section~\ref{sec:shared} gives a weaker sufficient condition on isogeny coincidences. It uses a trace identity available by point counting, even without a correspondence identifying individual curve factors.

When the rational parameters can be chosen together, we can dispense with the arithmetic input on prescribed labels. We allow them to be rational functions of a single variable, so there can be strong algebraic relations among them. What matters for this argument is whether two of the pulled-back local systems can have the same nontrivial local monodromy at every point.

\begin{introtheorem}\label{F}
Fix $r\ge1$, nonconstant $p_1,\ldots,p_r\in\Q(x)$ and a finite
nonempty set $\Lambda$ of coefficient primes. For each unordered
pair of distinct indices assume there is an ordering $(i,j)$
and a point $x_{ij}\in\PP^1(\overline\Q)$ with
\[
 p_i(x_{ij})\in\mu_5,\qquad p_j(x_{ij})\notin\mu_5\cup\{\infty\}.
 \tag{$*$}\label{eq:contactIV}
\]
There exists a thin subset $\mathcal E\subset\Q$ such that
for every $x\in\Q\setminus\mathcal E$ the values $t_i=p_i(x)$
are finite, pairwise distinct and in $\Q\setminus\{0,1\}$.
For $T_x=\{t_1,\ldots,t_r\}$ at every $\ell\in\Lambda$ one has
\[
 \pr_{(V_t)_{t\in T_x}}(G_{T_x,\ell})
                  \supseteq\prod_{t\in T_x}\Sp(V_t)
\]
in the notation of Hypothesis~\ref{hyp:sep}, and the classes
\[
 \{\Lef,[D_0],[W_0]\}\cup
            \{[D_t],[W_t]:t\in T_x\}
\]
are algebraically independent over $\Z$ in $\Kvar$. Moreover,
for every integer $N\ge1$,
\[
 \#(\mathcal E\cap\{1,\ldots,N\})
            \ll_{p_1,\ldots,p_r,\Lambda}\sqrt N\log(2N).
\]
One can choose positive integers $x_1<x_2<\cdots$ with the
sets $T_{x_j}$ pairwise disjoint, each of size $r$, so that
both conclusions hold with $T_x$ replaced by any finite
subset of $\bigcup_j T_{x_j}$. At step $j$ one may prescribe
the residue class of $x_j$ modulo any positive integer.
In both assertions one may adjoin any finite family of
labels algebraically independent over $\overline\Q$.
\end{introtheorem}
Examples of \eqref{eq:contactIV} include distinct affine functions
$a_ix+c_i$ with $a_i\in\Q^\times$ and $c_i\in\Q$, and monomials
$x^{n_i}$ of distinct positive degrees.
Sections~\ref{sec:fermat} and~\ref{sec:hilbert} prove Theorem~\ref{F} using geometric monodromy and Hilbert irreducibility alone for the moving labels. The exceptional set depends on the functions and primes. The theorem does not decide membership in that set for a given integer. A thin set here means a subset covered by a finite set and the images on rational points of finitely many dominant maps from integral curves of degree at least two over the parameter line.

There is a second version with independent parameter directions. For a dominant rational map $\mathbb A^d_\Q\dashrightarrow\mathbb A^r_\Q$ the same conclusions about the $r$ labels and the ring hold outside a thin set in the source. Among integer vectors in $[1,N]^d$ there are at most $O(N^{d-1/2}\log(2N))$ exceptions, with the map and primes fixed. We prove this at the end of Section~\ref{sec:hilbert}.

\begin{introtheorem}[Moving parameters]\label{GIV}
Every finite set $T$ of distinct transcendental labels satisfies
Hypothesis~\ref{hyp:sep} at every prime, even for algebraically
dependent parameters. One may adjoin a finite set of algebraic
labels satisfying the hypothesis at a given prime, preserving
the assertion at that prime. In particular, under
\cite[Theorem~A]{PMmon} the classes
\[
  \{\Lef,[D_0],[W_0]\}\cup
  \{[D_t],[W_t]:t\ \text{rational or transcendental},\ t^5\ne0,1\}
\]
are algebraically independent over $\Z$ in $\Kvar$, with one
label per fifth power.

Independently of the arithmetic hypothesis on prescribed fibres,
let $C$ be a smooth geometrically connected curve over a number
field $K$, and let $p_1,\ldots,p_r\in K(C)$ be nonconstant with
distinct fifth powers. Fix $d\ge1$ and a finite nonempty set
of primes $\Lambda$. For all but finitely many closed points
$x$ of degree at most $d$, the labels $p_i(x)$ are defined,
nonzero, smooth and distinct, and for each $\ell\in\Lambda$,
\[
 \pr_{(V_t)_{t\in T_x}}(G_{T_x,\ell})
       \supseteq\prod_{t\in T_x}\Sp(V_t),\qquad
 T_x=\{p_i(x):1\le i\le r\}.
\]
The polynomial independence assertion of Theorem~\ref{D} holds
on $T_x\cup\{0\}$, including $\Lef$.
\end{introtheorem}
\noindent\hyperref[cor:anyIV]{Corollary~\ref*{cor:anyIV}}
and \hyperref[thm:ctIV]{Theorem~\ref*{thm:ctIV}} prove these
assertions, including the version with additional constants.
Theorem~\ref{GIV} removes the contact condition of Theorem~\ref{F}
for the symplectic projection and the ring statement, and improves
the thin set there to a finite set. The Hilbert argument has a
different use. With the contact condition it retains the full
compact images on a larger representation, and also gives
independence by ordinary traces. The bounded-degree assertion
only requires openness on the mirror representation.

\subsection*{Related results}
The arithmetic and integral cohomological calculations have complementary formulations in \cite[Theorems~A--B]{Series02} for the mirrors and \cite[Theorems~B--E]{Series03} for products containing the original quintics. Only the projection to the mirror factors is prescribed in Hypothesis~\ref{hyp:sep}. Lemma~\ref{lem:groups} handles the complementary factors separately. The isogeny classification of auxiliary surfaces is investigated in \cite[Theorems~A--B]{Series05}. Our geometric classification and cancellation arguments below are stated with their own separation conditions, including cases in which coincidences of auxiliary factors are allowed.

\section{Proof strategy and dependencies}\label{sec:proofs}

First the kernel of contraction with a pulled-back volume form selects one source factor. Second, a symplectic group acting on just one rank-four space determines how maps act on that line of forms. We use the hypersurface formulas of Batyrev \cite{Bat} and the integral calculation of Pham in the form of Looijenga \cite{Loo} to identify and normalize this space. For derived equivalences we use Orlov's representability theorem \cite{Orl} and Bridgeland's result on birational Calabi--Yau threefolds \cite{Bri}. The full ring argument uses a split integral realization and the elementary divisors of the quotient graph. The alternative trace test uses purity over finite fields \cite{Del} and the geometric monodromy in \cite{Katz}.

For the test on prescribed common rational labels we compute the toric ranks of two Jacobians at every place away from five. We use the point count of Goutet \cite{Gou} and Faltings's isogeny and semisimplicity theorems \cite{Fal,LP}. The other route to rational labels uses the Hodge--Tate decomposition \cite{Sch,BC} for the Fermat fibre and Hilbert irreducibility \cite{Ser} for families of rational functions. The local argument uses the normalization of tame covers in \cite{BW} and the description of semistable Jacobians in \cite{BLR}. Neither route needs the construction of an incidence correspondence for the complementary rank two hundred.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=46mm,y=-17mm]
\node[inside] (forms) at (0,0) {Contraction and\\cubes, \S\ref{sec:fact}};
\node[outside] (rank) at (1,0) {Fibre calculation\\\cite{Bat,Loo}};
\node[assume] (sym) at (2,0) {Hypothesis~\ref{hyp:sep}\\see \cite{Katz}, \cite[Thm.~A]{PMmon}};
\node[result] (a) at (0,1) {Theorem~\ref{A}\\factorization};
\node[inside] (integral) at (1,1) {Primitive matrix\\Lemma~\ref{lem:index}};
\node[inside] (groups) at (2,1) {Independent groups\\Lemma~\ref{lem:groups}};
\node[result] (b) at (0,2) {Theorem~\ref{B}\\degrees};
\node[outside] (equiv) at (1,2) {Equivalences\\\cite{LL,Orl,Bri,IS}};
\node[result] (c) at (2,2) {Theorem~\ref{C}\\classification};
\node[outside] (trace) at (1,3) {Variable traces\\\cite{Katz,Del}};
\node[result] (d) at (2,3) {Theorem~\ref{D}\\trace test};
\node[outside] (rm) at (1,4) {Surface inputs\\\cite{Gou,Fal,BW,BLR}};
\node[result] (e) at (2,4) {Corollary~\ref{E}\\rational families};
\foreach \u/\v in {forms/a,rank/integral,rank/groups,sym/groups,a/b,integral/b,groups/integral,groups/c,equiv/c,c/d,trace/d,rm/e,d/e}
{\draw[arr] (\u)--(\v);}
\end{tikzpicture}
\figlegend
\caption{Dependencies for the main results. The degree branch concerns Theorem~\ref{B}\textup{(i)--(iii)}. Part \textup{(iv)} uses the cancellation argument of Section~\ref{sec:degrees}, the point count and Faltings. The classification does not require the degree formula.}
\label{fig:dependencies}
\end{figure}

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=46mm,y=-17mm]
\node[outside] (cyc) at (0,0) {Fermat characters\\\cite{Loo,Sch,BC}};
\node[inside] (tr) at (1,1) {Meridians\\Lemma~\ref{lem:translate}};
\node[outside] (spe) at (2,0) {Hilbert and Cohen\\\cite{Ser}};
\node[inside] (t) at (0,1) {Three coordinates\\Lemma~\ref{lem:fermat}};
\node[inside] (ge) at (1,0) {Trace variation\\Lemma~\ref{lem:onew}};
\node[inside] (im) at (2,1) {Full image\\Lemma~\ref{lem:hilbert}};
\node[inside] (fi) at (1,2) {Extended criterion\\\S\ref{sec:fermat}};
\node[result] (f) at (2,2) {Theorem~\ref{F}\\rational functions};
\foreach \u/\v in {cyc/t,ge/tr,spe/im,t/fi,tr/fi,im/f,fi/f}
{\draw[arr] (\u)--(\v);}
\end{tikzpicture}
\figlegend
\caption{The specialization argument works on the joint representation, including the constant Fermat fibre.}
\label{fig:spec}
\end{figure}

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=46mm,y=-17mm]
\node[outside] (bi) at (0,0) {Split classes\\\cite{Bit,Efi}};
\node[inside] (pr) at (1,0) {Lattices and groups\\Lemmas~\ref{lem:groups}, \ref{lem:index}};
\node[outside] (mo) at (2,0) {Moving blocks\\\cite{Long,Schmid}};
\node[inside] (sp) at (0,1) {Cancellation\\Lemma~\ref{lem:split}};
\node[inside] (op) at (1,1) {Leading operator\\\eqref{eq:rankoneIV}};
\node[inside] (mv) at (2,1) {Joint monodromy\\Lemma~\ref{lem:longIV}};
\node[inside] (fe) at (0,2) {Fermat torus\\Lemma~\ref{lem:fermat}};
\node[result] (po) at (1,2) {Theorem~\ref{D}\\full ring};
\node[inside] (tr) at (2,2) {Transcendental\\Corollary~\ref{cor:anyIV}};
\node[outside] (ct) at (0,3) {Open image\\\cite{CT}};
\node[inside] (ctt) at (1,3) {Specialization\\Theorem~\ref{thm:ctIV}};
\node[result] (gg) at (2,3) {Theorem~\ref{GIV}\\moving labels};
\foreach \u/\v in {bi/sp,pr/op,mo/mv,sp/op,op/po,fe/po,mv/tr,po/ctt,ct/ctt,ctt/gg,tr/gg}
{\draw[arr] (\u)--(\v);}
\draw[arr] (tr.south west)--(ctt.north east);
\end{tikzpicture}
\figlegend
\caption{The integral argument replaces the condition on auxiliary
traces. Theorem~\ref{thm:fullring} proves the full ring assertion.
Adjoining prescribed rational labels to the transcendental set
uses \cite[Theorem~A]{PMmon}.}
\end{figure}

\begin{figure}[H]\centering
\begin{tikzpicture}[x=46mm,y=-18mm]
\node[outside] (res) at (0,0) {Resolution\\\cite{Hir}};
\node[inside] (split) at (1,0) {Split realization\\Lemma~\ref{lem:split}};
\node[inside] (det) at (2,0) {Detection\\Theorem~\ref{thm:fullring}};
\node[inside] (top) at (0,1) {Top coefficient\\\eqref{eq:topvirtual}};
\node[inside] (tors) at (1,1) {Torsion-free group\\\eqref{eq:multcancel}};
\node[result] (loc) at (2,1) {Cancellation\\Theorem~\ref{thm:external}};
\foreach \u/\v in {res/top,split/top,split/tors,det/loc,tors/loc}
{\draw[arr] (\u)--(\v);}
\draw[arr] (top.south) -- ++(0,.38) -| (loc.south);
\end{tikzpicture}
\figlegend
\caption{Localization in Theorem~\ref{D}. The symplectic hypothesis
enters through detection on the indicated subring alone.}
\end{figure}

\section{Separation of factors and the original pencil}\label{sec:fact}

The first step is local on the source. A pulled-back volume form has a kernel of prescribed codimension at a general point. On a product its expression as a sum of forms from different factors gives a second computation of the same codimension. To obtain a statement about rational maps we will then descend from the differential at the generic point to the corresponding function field.

\subsection*{Contraction and descent}

\begin{proof}[Proof of the factorization in Theorem~\ref{A}]\label{proof:loc1}\phantomsection\label{idx:st1}
If $b=0$, the unique map to a point has the empty factorization.
For $b>0$ each composite with a target projection is dominant.
We first determine its unique source coordinate and then prove
that these coordinates cannot repeat.

First suppose there is one target $Z$. A nonzero top form $\omega$ on $Z$ pulls back to a nonzero $n$-form. Indeed, the map has rank $n$ at a general point in characteristic zero. Properness of $Z$ and normality of the source give a regular locus with complement of codimension at least two. More explicitly, at a codimension one point the local ring is a discrete valuation ring, so the valuative criterion extends the map there. The extension is defined on an open neighbourhood by finite presentation. A regular differential on the resulting locus extends uniquely, since on a local trivialization its coefficients are functions on a normal variety regular at every codimension one point. Put $X=R\times\prod_i X_i$. The splitting of $\Omega^1_X$ into pullbacks gives
\[
 H^0(X,\Omega_X^n)=\!
 \bigoplus_{p_R+\sum p_i=n} H^0(R,\Omega_R^{p_R})\otimes
 \bigotimes_i H^0(X_i,\Omega_{X_i}^{p_i}).
\]
A multidegree $(p_R,p_1,\ldots,p_a)$ of total $n$ contributes the tensor product of the spaces of global forms of those degrees by K\"unneth. Every nonzero summand has each $p_i$ either $0$ or $n$. The choice $p_R=n$ is excluded, and degree-zero factors contribute only scalars. By the decomposition of differentials on a product and the stated vanishings,
\[
 f^*\omega=\sum_{i\in B}\pr_i^*\eta_i,\qquad
 0\ne\eta_i\in H^0(X_i,K_{X_i}),\qquad B\ne\varnothing.
\]
Take a general point $x$ at which all the indicated forms are nonzero and $df_x$ is surjective. We may also suppose $\omega(f(x))\ne0$. Contraction with $f^*\omega$ has kernel $\ker df_x$, of codimension $n$. Indeed contraction with the target volume form is injective, and the induced pullback on $(n-1)$-covectors is injective because $df_x$ is surjective. On the other hand, the contractions of the right side belong to distinct direct summands of $\bigwedge^{n-1}T_x^*$ because $n-1>0$. Each $\eta_i$ is a volume form at the corresponding point. Writing $v=(v_R,v_1,\ldots,v_a)$, the two descriptions give
\[
 \begin{aligned}
 \iota_v(f^*\omega)_x
 &= (df_x)^*(\iota_{df_x(v)}\omega_{f(x)})
  =\sum_{i\in B}\pr_i^*(\iota_{v_i}\eta_i),\\
 \ker df_x&=T_{x_R}R\oplus\bigoplus_{i\notin B}T_{x_i}X_i .
 \end{aligned}
\]
Thus $n=\operatorname{rank}(df_x)=n|B|$, so $B=\{i\}$.
In particular when $a=0$ and $b>0$ dominance is impossible,
since the sum describing the pulled-back form would be empty.
For $a>0$ we have proved equality of kernels with the vertical
tangent space of $\pr_i$ on a dense open. The morphism from
the relative tangent bundle to $f^*T_Z$ is therefore zero
at the generic point.
 This calculation applies also if $h^0(X_i,K_{X_i})>1$ or the chosen forms have zeros.

Let $K=\C(X_i)$ and let $F$ be the function field of the entire source. The equality of kernels says that the vertical differential vanishes at the generic point. The matrix of
\[
 \Omega^1_{\C(Z)/\C}\otimes_{\C(Z)} F
 \xrightarrow{df^*}\Omega^1_{F/\C}
 \longrightarrow\Omega^1_{F/K}
\]
is the transpose of that restricted differential, so
$d_{F/K}(f^*u)=0$ for every $u\in\C(Z)$. In characteristic zero the kernel of $d_{F/K}$ is the relative algebraic closure of $K$ in $F$. Indeed any transcendental element can be completed to a separating transcendence basis, whose differentials are linearly independent. Here the generic fibre is a product of geometrically integral varieties over $K$, so $K$ is algebraically closed in $F$. For if $F$ contained a nontrivial finite separable extension of $K$, its scalar extension to an algebraic closure would have zero divisors in $F\otimes_K\overline K$. Thus $f^*\C(Z)\subset K$. The induced field embedding gives the required dominant $h$, and equality on function fields gives $f=h\circ\pr_i$.

For several targets apply this argument to each component. Two using the same index would have combined image of dimension at most $n$ in a product of dimension $2n$. Conversely, a projection onto the selected distinct factors is
surjective, and the product of the dense constructible images
of the $h_j$ contains a product of nonempty opens. This proves
dominance. Each $h_j$ is generically finite and separable,
since both varieties have dimension $n$ in characteristic zero.
Choose nonempty opens on which $h_j$ is finite étale of degree
$\deg h_j$, by normalizing the target in the source field and
shrinking to the common regular locus. If $R$ is a point and
$a=b$, the fibre over a geometric point of the product open is
a Cartesian product of these finite fibres. Hence
$\deg f=\prod_j\deg h_j$.

The index is intrinsic to a given component. In fact two distinct factorizations through different projections would put the image field in $\C(X_i)\cap\C(X_j)=\C$ inside $F$. For the equality, restrict two equal rational functions pulled back from the two factors to a general fibre of one projection. One is constant there and the other ranges over the values of the function on the other factor. Dominance and $n>0$ exclude this case.

Once $i$ is fixed the pullback on $\C(X_i)$ along $\pr_i$ is
injective, so the embedding of each target function field
into its selected source field is unique. This proves
uniqueness of the maps as well as the injection.
\label{idx:en1}\end{proof}

For $n=1$ the addition map $E\times E\to E$ of an elliptic curve depends on both coordinates. Contractions then take values in the same one-dimensional space of scalars.

\begin{cor}\label{cor:stable}
Let $n\ge2$ and let $(X_i)_{i=1}^a,(Z_j)_{j=1}^b$ be smooth
connected projective complex $n$-folds. Assume that every member
$U$ of both families satisfies
\[
 H^0(U,K_U)\ne0,\qquad H^0(U,\Omega_U^p)=0\quad(0<p<n).
\]
Let $R,S$ be smooth connected projective with
$H^0(R,\Omega_R^n)=H^0(S,\Omega_S^n)=0$. Writing $\sim_{\rm bir}$
for birational equivalence, one has
\[
 R\times\prod_iX_i\sim_{\rm bir}S\times\prod_jZ_j
 \quad\Longleftrightarrow\quad
 \begin{cases}
 R\sim_{\rm bir} S,\ a=b,\\
 X_{\sigma(j)}\sim_{\rm bir}Z_j\ \text{for all }j
      \text{ for some }\sigma\in\mathfrak S_a .
 \end{cases}
\]
In particular stabilizations by $\PP^r,\PP^s$ force $r=s$.
For pairwise nonbirational $X_1,\ldots,X_k$ satisfying these
hypotheses and $u_i\in\Z_{>0}$, one has
\[
 \Bir\!\left(\prod_{i=1}^k X_i^{u_i}\right)
 \simeq\prod_{i=1}^k
          \left(\Bir(X_i)^{u_i}\rtimes\mathfrak S_{u_i}\right),
\]
with permutations acting on the copies of each fixed factor.
\end{cor}
\begin{proof}\label{proof:loc2}\phantomsection\label{idx:st2}
Write $X=\prod_{i=1}^aX_i$ and $Z=\prod_{j=1}^bZ_j$. We treat directly the general case, in which the first factors are smooth connected projective varieties $R,S$ with $H^0(R,\Omega^n)=H^0(S,\Omega^n)=0$. Let $\varphi\colon R\times X\dashrightarrow S\times Z$ be birational with inverse $\psi$.

\smallskip\noindent\emph{Step 1. The pairing.} Theorem~\ref{A}, applied to the dominant maps $\pr_Z\circ\varphi$ and $\pr_X\circ\psi$, gives injections
\[
 \sigma\colon\{1,\ldots,b\}\hookrightarrow\{1,\ldots,a\},\qquad
 \tau\colon\{1,\ldots,a\}\hookrightarrow\{1,\ldots,b\},
\]
and dominant maps $h_j\colon X_{\sigma(j)}\dashrightarrow Z_j$ and $k_i\colon Z_{\tau(i)}\dashrightarrow X_i$ such that
\[
 \pr_{Z_j}\circ\varphi=h_j\circ\pr_{X_{\sigma(j)}},\qquad
 \pr_{X_i}\circ\psi=k_i\circ\pr_{Z_{\tau(i)}} .
\]
Hence $b\le a\le b$, so $a=b$ and $\sigma,\tau$ are bijections. Composing the two displays,
\[
 \pr_{X_i}=\pr_{X_i}\circ\psi\circ\varphi
 =k_i\circ\pr_{Z_{\tau(i)}}\circ\varphi
 =(k_i\circ h_{\tau(i)})\circ\pr_{X_{\sigma\tau(i)}} .
\]
If $\sigma\tau(i)\ne i$, the right side is constant on a general fibre of $\pr_{X_{\sigma\tau(i)}}$, whereas $\pr_{X_i}$ maps that fibre onto $X_i$, which has dimension $n>0$. Thus $\sigma\tau(i)=i$, and then $k_i\circ h_{\tau(i)}=\mathrm{id}_{X_i}$ because $\pr_{X_i}$ is dominant. The identity $\varphi\circ\psi=\mathrm{id}$ gives in the same way $\tau\sigma(j)=j$ and $h_j\circ k_{\sigma(j)}=\mathrm{id}_{Z_j}$. Therefore
\[
 \tau=\sigma^{-1},\qquad h_j\colon X_{\sigma(j)}\dashrightarrow Z_j\ \text{is birational with inverse }k_{\sigma(j)} .
\]
For $R=\PP^r$ and $S=\PP^s$ the equality of dimensions $r+an=s+bn$ now gives $r=s$.
These auxiliary factors satisfy the hypotheses for all $r,s$
because the exterior powers of the cotangent Euler sequence give
$\Omega^n_{\PP^r}\hookrightarrow
\mathcal O_{\PP^r}(-n)^{\oplus\binom{r+1}{n}}$ when $n\le r$,
and $\Omega^n_{\PP^r}=0$ for $n>r$.

\smallskip\noindent\emph{Step 2. The group.} Let $Y=\prod_{i=1}^kX_i^{u_i}$ and index its factors by $I=\{(i,c):1\le i\le k,\ 1\le c\le u_i\}$. By Step~1 with $R=S$ a point, every $\varphi\in\Bir(Y)$ satisfies
\[
 \pr_\alpha\circ\varphi=h_\alpha\circ\pr_{\sigma(\alpha)}\quad(\alpha\in I),\qquad
 \sigma\in\mathfrak S_I,\qquad h_\alpha\colon X_{\sigma(\alpha)}\dashrightarrow X_\alpha\ \text{birational}.
\]
Distinct $X_i$ are not birational, so $\sigma$ preserves each block $\{i\}\times\{1,\ldots,u_i\}$. Thus $\sigma\in\prod_i\mathfrak S_{u_i}$ and $h_{(i,c)}\in\Bir(X_i)$. Conversely every such pair $(\sigma,(h_\alpha)_\alpha)$ defines an element of $\Bir(Y)$. If $\varphi'$ has data $(\sigma',(h'_\alpha)_\alpha)$, then
\[
 \pr_\alpha\circ\varphi\circ\varphi'
 =h_\alpha\circ\pr_{\sigma(\alpha)}\circ\varphi'
 =(h_\alpha\circ h'_{\sigma(\alpha)})\circ\pr_{\sigma'\sigma(\alpha)} .
\]
Hence $\varphi\mapsto\sigma_\varphi^{-1}$ is a group homomorphism $\Bir(Y)\to\prod_i\mathfrak S_{u_i}$. It is split by the permutations of equal factors, and its kernel, consisting of the maps with $\sigma=1$, is $\prod_i\Bir(X_i)^{u_i}$ acting coordinatewise. This is the displayed semidirect product.

\smallskip\noindent\emph{Step 3. The first factors.} In the notation of Step~1 let $\Theta\colon X\dashrightarrow Z$ be the birational map with $\pr_{Z_j}\circ\Theta=h_j\circ\pr_{X_{\sigma(j)}}$ for all $j$. Then $\pr_Z\circ\varphi=\Theta\circ\pr_X$, so
\[
 \Phi=(\mathrm{id}_S\times\Theta^{-1})\circ\varphi\colon R\times X\dashrightarrow S\times X,
 \qquad \pr_X\circ\Phi=\pr_X ,
\]
is birational. Choose nonempty opens $U\subset R\times X$ and $V\subset S\times X$ such that $\Phi\colon U\to V$ is an isomorphism. The projections to $X$ are open maps, and $\pr_X(U)=\pr_X(V)$ because $\Phi$ commutes with them. Indeed
these projections are smooth, being base changes of smooth
structure morphisms. Equality over $X$ holds on all of $U$,
since the two regular maps $U\to X$ agree on a dense open and
$X$ is separated. In particular
\[
 \begin{aligned}
 U\times_X\operatorname{Spec}\kappa(x)&\simeq
             V\times_X\operatorname{Spec}\kappa(x)
                 &&\big(x\in\pr_X(U)\big),\\
 \kappa(x)&=\C &&\big(x\text{ a closed point}\big).
 \end{aligned}
\]
This restriction avoids any descent of a birational
isomorphism over a nonclosed function field. For a closed point $x$ of this nonempty open subset of $X$, the fibres $U_x\subset R$ and $V_x\subset S$ are nonempty opens and $\Phi$ restricts to an isomorphism $U_x\simeq V_x$. Hence $R$ and $S$ are birational. Conversely, a product of birational maps is birational.
\label{idx:en2}\end{proof}

\subsection*{Comparing two members of the pencil}
For the original quintics we now need an invariant of a single variety that can be read directly from its equation. Picard rank one first turns any birational map into a projectivity. We then recover the coordinate directions from the locus where a second directional derivative is a pure power. This works at the Fermat member as well, where the group of diagonal symmetries grows.

\begin{prop}\label{prop:original}
For $s,t\in\C$ with $s^5,t^5\ne1$ one has
\[
 D_t\sim_{\rm bir} D_s
 \iff D_t\simeq D_s
 \iff D_t\ \text{and }D_s\ \text{are projectively equivalent}
 \iff s^5=t^5 .
\]
Every birational map $D_t\dashrightarrow D_s$ is the restriction
of a projectivity
\[
 (x_i)_{i=0}^4\longmapsto(c_i x_{\pi(i)})_{i=0}^4,\qquad
 \pi\in\mathfrak S_5,\quad c_i\in\mu_5,\quad s\prod_i c_i=t .
\]
With $A=(\mu_5)^5/\mu_5$ modulo simultaneous scaling this gives
\[
 \Bir(D_t)=\Aut(D_t)\simeq
 \begin{cases}A\rtimes\mathfrak S_5&t=0,\\
 H\rtimes\mathfrak S_5&t\ne0 .
 \end{cases}
\]
\end{prop}
\begin{proof}\label{proof:loc3}\phantomsection\label{idx:st3}
Fix smooth members $D_t,D_s$ and a birational map $\varphi\colon D_t\dashrightarrow D_s$ with inverse $\psi$. By adjunction $K_{D_t}\simeq\mathcal O_{D_t}(5-5)$ is trivial. Let $\omega_t$ be a generator of $H^0(D_t,K_{D_t})$. It vanishes nowhere.

\smallskip\noindent\emph{Step 1. $\varphi$ is an isomorphism in codimension one.} Let $U_t\subset D_t$ and $U_s\subset D_s$ be the domains of definition of $\varphi$ and $\psi$. Their complements $I_t$ and $I_s$ have codimension at least two. The form $\varphi^*\omega_s$ is regular on $U_t$ and extends to $D_t$, so
\[
 \varphi^*\omega_s=c\,\omega_t,\qquad c\in\C^\times ,
\]
where $c\ne0$ because $\varphi$ is dominant. Neither form has zeros. Hence $\det(d\varphi)\ne0$ at every point of $U_t$, that is, $\varphi|_{U_t}$ is \'etale. In particular it has finite fibres, so $U_t\cap\varphi^{-1}(I_s)$ has codimension at least two in $U_t$. Put
\[
 U_t^\circ=U_t\setminus\varphi^{-1}(I_s),\qquad
 U_s^\circ=U_s\setminus\psi^{-1}(I_t),
\]
the second set being defined symmetrically. For $x\in U_t^\circ$ the composite $\psi\circ\varphi$ is a morphism near $x$ which agrees with the identity on a dense open, hence $\psi(\varphi(x))=x$ because $D_t$ is separated. Thus $\varphi(x)\in U_s$ and $\psi(\varphi(x))=x\notin I_t$, that is, $\varphi(U_t^\circ)\subset U_s^\circ$. By symmetry $\psi(U_s^\circ)\subset U_t^\circ$ and $\varphi\circ\psi=\mathrm{id}$ on $U_s^\circ$. Consequently
\[
 \varphi\colon U_t^\circ\xrightarrow{\ \sim\ }U_s^\circ,\qquad
 \operatorname{codim}(D_t\setminus U_t^\circ)\ge2,\qquad \operatorname{codim}(D_s\setminus U_s^\circ)\ge2 .
\]

\smallskip\noindent\emph{Step 2. $\varphi$ is the restriction of a projectivity.} By the Lefschetz hyperplane theorem, $H^1(D_t,\Z)=0$ and $H^2(D_t,\Z)=\Z h$ with $h=c_1(\mathcal O_{D_t}(1))$. The Hodge decomposition gives $H^1(D_t,\mathcal O)=H^2(D_t,\mathcal O)=0$, and the exponential sequence gives $\operatorname{Pic}(D_t)=\Z\,\mathcal O_{D_t}(1)$. Since $D_t$ is smooth and $D_t\setminus U_t^\circ$ has codimension at least two, restriction induces isomorphisms
\[
 \operatorname{Pic}(D_t)\xrightarrow{\sim}\operatorname{Pic}(U_t^\circ),\qquad
 H^0(D_t,\mathcal O(k))\xrightarrow{\sim}H^0(U_t^\circ,\mathcal O(k))\quad(k\in\Z),
\]
and the same holds for $D_s$. For clarity, the Picard assertion follows by computing
Weil divisors on either side of the open immersion. Both
spaces are regular, and their codimension-one points, discrete
valuations and common function field agree. Thus
\[
 \frac{\bigoplus_{x\in D_t^{(1)}}\Z[x]}
      {\operatorname{div}\C(D_t)^\times}
   =
 \frac{\bigoplus_{x\in (U_t^\circ)^{(1)}}\Z[x]}
      {\operatorname{div}\C(U_t^\circ)^\times}.
\]
Both sides identify with the corresponding Picard groups.
The section assertion follows by the same argument using
the inequalities $\operatorname{ord}_x(f)+D_x\ge0$ for a
divisor representing the line bundle.
Therefore $\varphi^*\mathcal O_{U_s^\circ}(1)\simeq\mathcal O_{U_t^\circ}(\epsilon)$ with $\epsilon=\pm1$. The left side has nonzero sections, whereas $H^0(D_t,\mathcal O(-1))=0$. Hence $\epsilon=1$. The exact sequence
\[
 0\to\mathcal O_{\PP^4}(-4)\to\mathcal O_{\PP^4}(1)\to\mathcal O_{D_t}(1)\to0,\qquad
 H^0(\PP^4,\mathcal O(-4))=H^1(\PP^4,\mathcal O(-4))=0,
\]
identifies $H^0(D_t,\mathcal O(1))$ with the five-dimensional space of linear forms. An isomorphism $\varphi^*\mathcal O(1)\simeq\mathcal O(1)$ on $U_t^\circ$ is unique up to an element of $H^0(U_t^\circ,\mathcal O^\times)=H^0(D_t,\mathcal O^\times)=\C^\times$. It yields a linear isomorphism, well defined up to a scalar,
\[
 \varphi^\sharp\colon H^0(D_s,\mathcal O(1))\xrightarrow{\ \sim\ }H^0(D_t,\mathcal O(1)) .
\]
Let $B\in\mathrm{GL}_5(\C)$ be the matrix whose $i$th row is the linear form $\varphi^\sharp(x_i)$. Then $\varphi(x)=[Bx]$ for $x\in U_t^\circ$. Thus $\varphi$ is the restriction of the projectivity $[B]$, which maps $D_t$ onto $D_s$. In particular birational maps, isomorphisms and projective equivalences between smooth members coincide, and $\Bir(D_t)=\Aut(D_t)$.

\smallskip\noindent\emph{Step 3. The matrix $B$ is monomial.} Let $F_t=\sum_ix_i^5-5t\prod_ix_i$. For $v\in\C^5$ the second directional derivative is
\[
 \partial_v^2F_t=
 20\sum_iv_i^2x_i^3-10t\sum_{i<j}v_iv_j\prod_{k\ne i,j}x_k .
\]
We claim that, for $v\ne0$, this cubic form is the cube of a linear form if and only if $v$ is a multiple of a coordinate vector. If $v=\lambda e_i$, it equals $20\lambda^2x_i^3$. Conversely, suppose $\partial_v^2F_t=(\sum_ia_ix_i)^3$. For $i\ne j$ the coefficient of $x_i^2x_j$ is $3a_i^2a_j$ on the right and $0$ on the left. Hence at most one $a_i$ is nonzero, and the coefficients of $x_j^3$ give $20v_j^2=a_j^3=0$ for $j\ne i$.

The homogeneous ideals of $D_t$ and $D_s$ are generated by $F_t$ and $F_s$, so $F_s(Bx)=\lambda F_t(x)$ for some $\lambda\in\C^\times$. Differentiating twice in the direction $v$ gives
\[
 (\partial^2_{Bv}F_s)(Bx)=\lambda\,(\partial_v^2F_t)(x).
\]
The substitution $x\mapsto Bx$ preserves cubes of linear forms. By the claim, $Bv$ is a multiple of a coordinate vector exactly when $v$ is. Hence $B$ permutes the five coordinate lines. Consequently there are $\pi\in\mathfrak S_5$ and $b_i\in\C^\times$ with
\[
 (Bx)_i=b_i\,x_{\pi(i)}\qquad(0\le i\le4).
\]

\smallskip\noindent\emph{Step 4. The equations for $(\pi,b)$.} Substituting in $F_s(Bx)=\lambda F_t(x)$ and comparing the six monomials,
\[
 \sum_ib_i^5x_{\pi(i)}^5-5s\Big(\prod_ib_i\Big)\prod_ix_i
 =\lambda\Big(\sum_ix_i^5-5t\prod_ix_i\Big)
 \iff
 b_i^5=\lambda\ \ (0\le i\le4),\quad s\prod_ib_i=\lambda t .
\]
Choose $u$ with $u^5=\lambda$ and put $c_i=b_i/u$. Then
\[
 c_i\in\mu_5\quad(0\le i\le4),\qquad s\prod_ic_i=t .
\]
Consequently $s^5=t^5$. Conversely, if $s^5=t^5$ and $s\ne0$, the choice $\pi=1$, $c_0=t/s$, $c_i=1$ for $i>0$ defines an isomorphism $D_t\to D_s$, and for $s=t=0$ one may take the identity. This proves the first assertion.

For $s=t$ the solutions are the pairs $(\pi,c)$ with $c\in\mu_5^5$, subject to $\prod_ic_i=1$ if $t\ne0$ and to no further condition if $t=0$. Two solutions define the same projectivity exactly when they have the same $\pi$ and the tuples $c$ differ by a diagonal element of $\mu_5$, which corresponds to the choice of $u$. Therefore
\[
 \Aut(D_0)\simeq\big(\mu_5^5/\mu_5\big)\rtimes\mathfrak S_5=A\rtimes\mathfrak S_5,\qquad
 \Aut(D_t)\simeq H\rtimes\mathfrak S_5\quad(t\ne0).
\]
The projective action on $D_t$ is faithful. If a projectivity
fixes $D_t$ pointwise then $D_t$ lies in the union of the
projectivized eigenspaces of a representing matrix. Since
$D_t$ is irreducible it lies in one of them. Its ideal has
zero degree-one part, so that eigenspace is all of $\C^5$.
The projection to the ordinary permutation group is split
by coordinate permutations, acting on the diagonal subgroup
by permutation of the entries.
For generic $t$ the second isomorphism is \cite[Proposition~3.2]{BG}. The argument above applies to every smooth member.
\label{idx:en3}\end{proof}

\begin{proof}[Completion of Theorem~\ref{A}]\label{proof:loc4}\phantomsection\label{idx:st4}
For the source, weak Lefschetz gives $H^1(D_t)=0$ and $H^2(D_t)=\Q h$ with $h$ of type $(1,1)$. Thus $H^0(D_t,\Omega^1)=H^0(D_t,\Omega^2)=0$. For the target, adjunction gives $H^0(D_t,K_{D_t})=\C$. Corollary~\ref{cor:stable} now pairs the factors in any stable birational equivalence. If $s_j$ are the target labels and $t_i$ the source labels, Proposition~\ref{prop:original} yields
\[
 \#\{j:s_j^5=\lambda\}=\#\{i:t_i^5=\lambda\}\quad
 (\lambda\in\C\setminus\{1\}).
\]
Conversely those identities give a bijection on each set of labels, and the coordinate scalings of Proposition~\ref{prop:original} realize it by an isomorphism. This includes the empty product by the two inequalities in the proof of Corollary~\ref{cor:stable}.

To make the last equivalence explicit, set
$I_\lambda=\{i:t_i^5=\lambda\}$ and
$J_\lambda=\{j:s_j^5=\lambda\}$. Choose bijections
$J_\lambda\to I_\lambda$ at every occurring $\lambda$ and
write $\sigma$ for their union. On the $j$th target, scale
the first coordinate of the $\sigma(j)$th source by
$t_{\sigma(j)}/s_j$ when $s_j\ne0$, and use the identity
when $s_j=0$. These are isomorphisms in both cases and
their product is an isomorphism $X\to Y$. An isomorphism
gives stable birationality with both stabilizations trivial.
\label{idx:en4}\end{proof}
In particular, Larsen--Lunts \cite[Theorem~2.3 and Proposition~2.7]{LL} gives algebraic independence modulo $\Lef$ for the originals at \emph{all} smooth labels. This follows by applying its free abelian basis of stable birational classes to the distinct monomials.

\subsection*{Degrees and dimensions may vary}
The argument has a useful consequence outside dimension three. Put
\[
 D_{d,t}=\left\{\sum_{i=0}^{d-1}x_i^d=dt\prod_{i=0}^{d-1}x_i\right\}
 \subset\PP^{d-1},\qquad d\ge5,\quad t^d\ne1.
\]
Among finite products of these hypersurfaces, \emph{stable birational classes are exactly multisets of pairs $(d,t^d)$}. In particular the classes of one representative per pair are algebraically independent over $\Z$ in $\Kvar/(\Lef)$ and hence also in $\Kvar$. The conclusion here about the full ring concerns just the hypersurfaces, without adjoining $\Lef$.

To prove this, first take any two finite products of smooth connected projective factors of dimensions at least two, each admitting a top form and no intermediate holomorphic forms. Suppose the products are stably birational. Include the stabilizing projective spaces and let $n$ be the least dimension among the original factors on either side. If no factors remain there is nothing to match. In each product put all factors of dimension greater than $n$ together with its stabilizing space into an auxiliary product. K\"unneth shows that the auxiliary product has no holomorphic $n$-forms. A contribution of total degree $n$ would require a positive degree at most $n$ from some factor, and all such spaces vanish there.

Apply Corollary~\ref{cor:stable} with these two auxiliary products. The smallest factors must occur on both sides, pair birationally, and leave birational auxiliary products. The last implication uses the restriction to a common closed fibre established in that corollary, so the subsequent comparison takes place over $\C$. Repeating in order of increasing dimension gives matched birational factors in every dimension. Conversely their product is birational. This argument is specific to maps with an inverse. It does not extend the assertion about all dominant maps to unequal factor dimensions.

For $D_{d,t}$, adjunction and weak Lefschetz give precisely these vanishings and the Picard generator used in Proposition~\ref{prop:original}, since $d-2\ge3$. Smoothness follows from the partial derivatives. A singular point cannot have a zero coordinate, and otherwise the equations force $x_i^d=t\prod_j x_j$ for all $i$, whence $t^d=1$. The volume and linear-system argument in that proposition applies unchanged, using
$H^i(\PP^{d-1},\mathcal O(1-d))=0$ for $i=0,1$. For its defining polynomial $F_{d,t}$ we have
\[
 \partial_v^2 F_{d,t}
 =d(d-1)\sum_i v_i^2x_i^{d-2}
 -2dt\sum_{i<j}v_i v_j\prod_{k\ne i,j}x_k .
\]
For $i\ne j$ every coefficient of $x_i^{d-3}x_j$ vanishes because $d-3\ge2$. In a pure power $(\sum_i c_i x_i)^{d-2}$ it would be $(d-2)c_i^{d-3}c_j$. Therefore a pure power has a single variable, and the pure coefficients in the display force $v$ to have a single nonzero entry. Coordinate directions work conversely. Comparing the resulting monomial matrices gives $b_i^d=\lambda$ and $s\prod_i b_i=\lambda t$, so $s^d=t^d$. The converse follows by changing one coordinate by a $d$th root of unity. This proves the asserted classification. For a finite product of these hypersurfaces define
$m_{d,\lambda}$ to count the factors of degree $d$ with
$t^d=\lambda$. Since the dimension determines $d$, the
preceding induction proves, for all degrees $d\ge5$,
\[
 X\sim_{\rm sb}Y\quad\Longleftrightarrow\quad
 m_{d,\lambda}(X)=m_{d,\lambda}(Y)
         \quad\text{for all }d\text{ and }\lambda\ne1 .
\]
A polynomial relation in the classes modulo $\Lef$ involves
only finitely many degree-label pairs. Its distinct monomials
have distinct multiplicity arrays, hence distinct images in
the Larsen--Lunts basis. Every coefficient is therefore zero.

\section{The cohomology and the independent actions}\label{sec:blocks}

We return to threefolds. The quotient changes the even Betti numbers and removes all but four dimensions of the middle cohomology. We will need two different features of this calculation. The rank of an invariant subspace is constant along the smooth pencil. The action of a Galois group on the fibre at a specified label can change, so it needs a separate hypothesis.

\subsection*{The two models}
On the torus let $y_i=x_i^5/\prod_jx_j$. Their product is one and their sum is $5t$. To lift a general point, choose fifth roots of all the $y_i$ with product one, and divide by diagonal fifth roots. This gives an $H$-torsor and $\deg q_t=125$. Eliminating one $y_i$ gives the reflexive simplex
\[
 \Delta=\operatorname{conv}(e_1,e_2,e_3,e_4,-\mathbf 1).
\]
For $W_t$ take the closure of the torus hypersurface in a fixed maximal projective crepant partial desingularization of its toric ambient space. The proper face polynomials are sums of monomials with affinely independent exponents, hence nondegenerate. On the torus the critical equations force all five $y_i$ equal, excluded by $t^5\ne1$. Thus the construction is smooth in hypersurface dimension three \cite[Corollary~4.2.3]{Bat}. The same projective subdivision works over the entire open base $U=\mathbb A^1\setminus\mu_5$. In particular the resulting morphism is smooth. Locally the family is a relative Cartier divisor in the constant ambient toric variety with no entire ambient fibre in the divisor. Flatness over the base curve follows, and the geometric fibres are smooth. The normal fan describes the quotient ambient variety. Indeed on the projective torus an exponent vector $b$ has $\sum b_i=0$. It is trivial on $H$ exactly when all $b_i$ are congruent modulo $5$. Writing $b_i=5a_i+c$ then gives $c=-\sum a_i$, so its monomial is $\prod_i y_i^{a_i}$. The diagonal quotient changes the character lattice accordingly and leaves the cones unchanged over $\mathbb R$. In the new coordinates the inward primitive facet normals of the simplex are the images of the coordinate rays. On each toric chart passage to the finite quotient selects the invariant monomials. The image of the invariant hypersurface is its quotient, since averaging makes invariants exact. This identifies the proper transform with the announced model of $D_t/H$.

The simplex $\Delta$ has only its five vertices and the origin as lattice points. For example, writing the barycentric coefficient at $-\mathbf1$ as $a$, all coordinates of a point are at least $-a$. For $0<a<1$ an integral point has nonnegative coordinates and their sum is $1-5a<1$. In barycentric notation the polar has lattice points given by five nonnegative integers summing to five, hence $126$ points, with four interior to each facet. Indeed in
dual coordinates $y\in\Z^4$ the polar inequalities are
$y_i\ge-1$ and $\sum_i y_i\le1$. Sending $y$ to
\[
 \big(y_1+1,\ldots,y_4+1,1-\textstyle\sum_i y_i\big)
\]
gives the stated five entries. Their sum is five, so there
are $\binom{9}{4}=126$ solutions. A relative interior point
of a facet has exactly one prescribed zero entry and four
positive entries, giving $\binom43=4$ solutions. All correction terms involving interior lattice points of proper positive-dimensional faces of $\Delta$ vanish. The formulas of \cite[Theorems~4.3.7 and 4.4.3]{Bat} give
\[
 h^{2,1}(W_t)=6-5=1,\qquad h^{1,1}(W_t)=126-5-5\cdot4=101.
\]
Both threefolds have trivial canonical bundle and no intermediate holomorphic forms, by the toric Calabi--Yau construction for $W_t$ and weak Lefschetz for $D_t$. For $D_t$, $c(TD_t)=(1+h)^5/(1+5h)$ gives $\int c_3=-200$ and $h^{1,1}=1$. In particular $H^1=H^5=0$ on both. Hodge decomposition then gives $b_3(D_t)=2+2h^{2,1}=204$. In degree two every rational class is of type $(1,1)$ and is a rational divisor class by the Lefschetz theorem on $(1,1)$-classes. Multiplication by an ample class is an isomorphism $H^2\to H^4$ by hard Lefschetz. In degrees zero and six use the fundamental class and a point. This explains all even traces used below.

Use rational Betti cohomology unless coefficients are specified. Define
\[
 V_t=H^3(W_t),\quad e=125^{-1}\sum_{h\in H}h,\quad
 S_t=eH^3(D_t),\quad M_t=(1-e)H^3(D_t).
\]
The volume form on $D_t$ is $H$-invariant, by the residue formula or the nonzero pullback of a top form along $q_t$. The graph and its transpose induce adjoint maps $q_t^*,q_{t*}$ on middle cohomology. Since $q_t h=q_t$, $q_t^*$ takes values in $S_t$ and $q_{t*}$ kills $M_t$.

\begin{lem}\label{lem:characters}
For each $t\in\C$ with $t^5\ne1$, rational Betti cohomology satisfies
\[
 \dim V_t=\dim S_t=4,\qquad
 H^3(D_t,\Q)=S_t\oplus M_t,\qquad\dim M_t=200 .
\]
Over $\Q(\zeta_5)$ exactly $100$ nontrivial characters of $H$
occur in $M_t$, each with multiplicity two. At $t=0$ the full
diagonal group $A$ gives the eigenspace decomposition
\[
 H^3(D_0,\Q(\zeta_5))=
 \bigoplus_{\substack{a\in(\F_5^\times)^5\\\sum_i a_i=0}}
              L_a,\qquad \dim L_a=1 .
\]
The four constant tuples span $S_0$ after scalar extension.
The graph pullback $q_0^*:V_0\to S_0$ is a rational isomorphism.
\end{lem}
\begin{proof}\label{proof:loc5}\phantomsection\label{idx:st5}
\emph{Step 1. The characters of the full diagonal group at $t=0$.}
The $H$-character ranks are constant by smooth proper transport
through the connected smooth pencil, so it suffices to compute at
$t=0$. There the Fermat description \cite[Corollary~2.2]{Loo} gives
the group ring of $A$ modulo the five norm elements
$\nu_i=\sum_{j=0}^4u_i^j$ for the coordinate scalings $u_i$. Over
$\Q(\zeta_5)$ a character of $A$ is
\[
 \chi_a(u_i)=\zeta_5^{a_i},\qquad a=(a_0,\ldots,a_4)\in\F_5^5,\quad
 \textstyle\sum_ia_i=0,
\]
by the diagonal relation, and its component in the group ring has
dimension one. On that component
\[
 \chi_a(\nu_i)=\begin{cases}5,&a_i=0,\\0,&a_i\ne0.\end{cases}
\]
Dualization negates all entries and preserves the list. Hence the
characters occurring in $H^3(D_0)$ are exactly the $\chi_a$ with
every $a_i\in\F_5^\times$, each once. Their number is
\[
 \frac15\sum_{b\in\F_5}\Big(\sum_{a\ne0}\zeta_5^{ba}\Big)^5
 =\frac{4^5+4(-1)^5}{5}=204.
\]

\emph{Step 2. Restriction to $H$.}
The kernel on characters of restriction to $H$ is the dual of
$A/H$, generated by the product character. Thus $\chi_a$ and
$\chi_{a'}$ agree on $H$ exactly when $a'=a+c\mathbf 1$ for some
$c\in\F_5$. Let $\nu(a)$ be the number of distinct entries of an
occurring tuple $a$.
\begin{itemize}[leftmargin=7mm]
\item $\nu(a)=1$ gives the four constant tuples. They restrict to the
trivial character and give $S_0$, of rank four.
\item Suppose $\nu(a)=2$. If the entries are $x\ne y$ with
multiplicities $m$ and $5-m$, $0<m<5$, then
$\sum_ia_i=m(x-y)\ne0$.
\item Suppose $\nu(a)=4$. If $x$ is the repeated entry and $y$
the missing residue, then $\sum_ia_i=(0+1+2+3+4)-y+x=x-y\ne0$.
\item $\nu(a)=5$ is impossible, since only four nonzero residues are
available.
\end{itemize}
Hence a nonconstant occurring tuple has exactly three distinct
entries, and exactly $5-3=2$ of its translates $a+c\mathbf 1$ avoid
the entry zero. Every nontrivial character of $H$ which occurs has
therefore multiplicity two.

More explicitly, if $a$ represents an occurring nontrivial
$H$-character $\chi$, its eigenspace on $D_0$ is
\[
 \bigoplus_{c\in\F_5\setminus\{-a_0,\ldots,-a_4\}}
                L_{a+c\mathbf 1}.
\]
The excluded set has size three. To transfer this dimension
to $D_t$, take the local system of middle cohomology of the
pencil over $\mathbb A^1(\C)\setminus\mu_5$. Its endomorphism
$|H|^{-1}\sum_{h\in H}\chi(h)^{-1}h^*$ commutes with parallel
transport because $H$ acts on the whole family. Its image has
the same dimension along any path from $0$ to $t$. The full
group $A$ is needed only at the initial fibre.

\emph{Step 3. Counting the classes.}
Translate the entry occurring three times to zero, or, in a pattern
with two pairs, the singleton to zero. The sum condition makes the
two remaining values opposite, so the classes modulo translation are
represented by
\[
 (0,0,0,y,-y)\qquad\text{and}\qquad(0,w,w,-w,-w),\qquad y,w\in\F_5^\times,
\]
up to permutation of the positions. For the first pattern there are
$\binom53\cdot4=40$ classes. For the second there are
$5\cdot3\cdot4=60$, by choosing the singleton, partitioning the other
indices into two pairs, and assigning the nonzero value on the pair
containing the first remaining index. Altogether
\[
 2\,(40+60)=200=204-4 ,
\]
which proves the ranks $4,4,200$ and the decomposition of $M_t$ into
one hundred character planes.

\emph{Step 4. Rational packets.}
A scalar $c\in\F_5^\times$, $c\ne1$, fixing a translation class
would give $(c-1)(a_i-a_j)=0$ for all $i,j$, forcing a constant
tuple. Thus the coefficient Galois action by nonzero scalars on the
nontrivial characters is free, with orbits of size four. This gives
$40/4=10$ and $60/4=15$ rational packets, each of dimension
$4\cdot2=8$.

\emph{Step 5. The image of $q_0^*$.}
The rational image of $q_0^*$ contains the holomorphic line after
complexification. This is one of the four constant-tuple lines, as
seen from the residue form. All four lines are conjugate over $\Q$
in the representation of the abstract finite group on rational Betti
cohomology. A rational subspace containing one contains all its
conjugates, so $q_0^*V_0\supseteq S_0$, and equality follows by
dimension.

Here rationality of the image applies without assuming that $q_0$ is
equivariant for $A$. Indeed the line is defined over $\Q(\zeta_5)$ by
the eigenvalue equations. Its projection to the rational cokernel of
$q_0^*$ is zero after extending scalars to $\C$, hence already over
that number field. Applying each coefficient embedding gives the same
vanishing for every conjugate line.
\label{idx:en5}\end{proof}

\subsection*{Choice of realization}

Maps and kernels in this paper are defined over $\C$. To apply a Galois action we descend only finitely many coefficients at a time. The identity component of the monodromy group is exactly what remains unchanged by the algebraic part of this descent.
Fix $\ell$ and a finitely generated field $k\subset\C$ generated over $\Q$ by the labels and fifth roots of unity, enlarging by a finite extension for the models if necessary. The even classes may also be treated by the descent argument below. Take the identity component $G=G_{T,\ell}$ of the Zariski closure of the Galois action, over $\overline{\Q}_\ell$, on the étale realization of
\[
 \mathcal H=\Q(-1)\oplus\bigoplus_{t\in T\cup\{0\}}(V_t\oplus H^3(D_t)).
\]
Write $m$ for its character on $\Q_\ell(-1)$. It is nonconstant because the constants of $k$ form a number field. The symplectic multiplier on each middle space is $m^3$ by the cup pairing into $\Q_\ell(-3)$. Put
\[
 v_t(g)=\tr(g\mid V_t),\qquad w_t(g)=\tr(g\mid M_t).
\]
All Zariski closures and all function independence tests on groups below are over $\overline\Q_\ell$.

\begin{hyp}\label{hyp:sep}
For the finite set $T\subset\{t\in\C:t\ne0,\ t^5\ne1\}$ of
distinct labels and the specified prime $\ell$, require
\[
 \pr_{(V_t)_{t\in T}}(G_{T,\ell})
 \ \supseteq\ \prod_{t\in T}\Sp(V_t)
 \quad\text{inside }\prod_{t\in T}\mathrm{GL}(V_t)
                 \text{ over }\overline\Q_\ell .
\]
Here $\Sp(V_t)$ uses the middle cup pairing. The condition is
vacuous when $T=\varnothing$. It concerns only the projection and
places no independent requirement on the actions on $M_t$ or
on the two summands at zero.
\end{hyp}

\begin{lem}\label{lem:spread}
Let $X,Y,X_1,\ldots,X_s$ be products of the fixed models with
labels in $T\cup\{0\}$. For every
$\Gamma\in\CH^c(X\times Y)_\Q$ defined over $\C$ and
$j=c-\dim X$, its action after comparison is $G$-equivariant in each degree
\[
 \Gamma_*:H^i_{\rm \acute et}(X,\overline\Q_\ell)
      \longrightarrow H^{i+2j}_{\rm \acute et}(Y,\overline\Q_\ell)(j).
\]
For every product $Z$ under consideration, define
\[
       F_Z(g)=\sum_{i=0}^{2\dim Z}(-1)^i
                          \tr(g\mid H^i_{\rm \acute et}(Z)).
\]
Then for every $P\in\Z[x_1,\ldots,x_s,L]$,
\[
 P([X_1],\ldots,[X_s],\Lef)=0\text{ in }\Kvar
 \quad\Longrightarrow\quad
 P(F_{X_1},\ldots,F_{X_s},m)=0\text{ in }\overline\Q_\ell[G].
\]
Both conclusions hold for any coefficient prime, independently
of Hypothesis~\ref{hyp:sep}.
\end{lem}
\begin{proof}\label{proof:loc6}\phantomsection\label{idx:st6}
Any finite list of cycles, or a finite expression of a relation using scissor and isomorphism relations, descends to a finitely generated extension $F/k$ in $\C$. The relative algebraic closure of $k$ in $F$ is finite over $k$ and $F$ is regular over that closure. In characteristic zero regularity means that $F$ and an algebraic closure of the relative constant field are linearly disjoint over that field. Thus restriction maps the absolute Galois group of $F$ onto the subgroup fixing those constants. This subgroup has finite index. Its closure has the same identity component because finitely many translates of its closure cover the original group. Also projection of a connected image to any chosen subsum gives the entire connected image on that subsum. Indeed the image of a morphism of algebraic groups is closed, and finitely many translates still cover the projected group. For instance if $k'$ is the relative algebraic closure and $\overline k$ is taken inside $\overline F$, then
\[
 \Gal(\overline F/F)\longrightarrow
 \Gal(F\overline k/F)\simeq\Gal(\overline k/k')
 \ \subset\ \Gal(\overline k/k)
\]
is surjective onto the intermediate group. The first arrow extends automorphisms of a normal algebraic subextension. For a
finite-index subgroup $\Gamma'$ of an image $\Gamma$ write
$H'$ and $H$ for the respective Zariski closures. Choosing
coset representatives $\gamma_i$ gives
\[
 H=\bigcup_{i=1}^m\gamma_i H',\qquad
 H^\circ\subseteq H',\qquad (H')^\circ=H^\circ.
\]
Indeed the distinct translates in this finite union are
disjoint and closed, hence also open in $H$. For a morphism
of algebraic groups $\pi$, the image of $H^\circ$ is closed
and connected and has finite index in $\pi(H)$. Thus
$\pi(H^\circ)=\pi(H)^\circ$. Connectedness is used only after taking Zariski closure, so it is harmless that some of the cycles may require a further field of definition.

Use base change and Betti--étale comparison for the actions of the cycles \cite[\S\S17--21]{Mil}. Concretely, the cycle class of a codimension $c$ correspondence is Galois invariant in degree $2c$ with twist $c$. Pullback, cup product and proper pushforward along an $n$-dimensional factor are equivariant, the last operation subtracting $2n$ from degree and $n$ from twist. A codimension $c$ class from an $n$-dimensional source sends $H^i$ to $H^{i+2(c-n)}(c-n)$. Explicitly, writing $p_X,p_Y$ for the projections, the
identity on a class $\alpha$ is
\[
 \begin{aligned}
 \Gamma_*(\alpha)&=(p_Y)_*(p_X^*\alpha\cup[\Gamma]),\\
 \Gamma_*(g\alpha)&=m(g)^{-j}g\big(\Gamma_*(\alpha)\big),
                 \qquad j=c-\dim X .
 \end{aligned}
\]
In the second line the action on the right of the scalar is
on untwisted cohomology. The matrix coefficients of the two
sides are regular functions on the joint algebraic group.
Indeed K\"unneth expresses each realization as a direct sum of tensor
products of the indicated summands and Tate lines after descent
of the even generators. Equality on a finite-index image
therefore gives the equality on its connected closure.

For the ring relation, compactly supported étale cohomology gives a virtual representation by the exact sequence of a closed subset and the K\"unneth formula. In detail, the alternating compact support class is additive on the generators $[X]=[X\setminus Z]+[Z]$, multiplicative on products, and takes $\Lef$ to $\Q_\ell(-1)$ in even parity. These assertions apply also to the possibly singular auxiliary varieties in a scissor relation. For the smooth projective endpoints ordinary cohomology suffices. Taking traces gives an identity on the Galois image. Regularity extends it to $G$.

To spell out the last extension, let $e_c(Z)=\sum_j(-1)^j[H^j_c(Z_{\overline F},\Q_\ell)]$. If $P$ is the proposed polynomial, then
\[
 P(e_c(X_1),\ldots,e_c(X_s),[\Q_\ell(-1)])=0
\]
in the Grothendieck ring of finite-dimensional continuous representations of $\Gal(\overline F/F)$. The trace of a fixed element factors through this ring, even on nonsemisimple modules, by block triangularity. At the endpoints every even group is generated by algebraic cycles after twist. Descend finitely many such generators at the same time, enlarging $F$ if necessary. The endpoint traces are then polynomials in the traces on the displayed joint representation, by K\"unneth. Only these polynomials need to extend to $G$. No algebraic action of $G$ on the cohomology of the auxiliary scissor pieces is required.
\label{idx:en6}\end{proof}

The projection in Hypothesis~\ref{hyp:sep} allows arbitrary action on the omitted summands. In applications we need to move one invariant summand while fixing all complementary ones pointwise. The dimensions of the diagonal character spaces provide the necessary separation.

\begin{lem}\label{lem:groups}
Assume Hypothesis~\ref{hyp:sep} for $T$ at $\ell$. For each
$t\in T$ the map $j_t=q_t^*:V_t\to S_t$ is an isomorphism, and
$G$ contains the embedded product of symplectic groups given by
\[
 \begin{aligned}
 \prod_{t\in T}\Sp(V_t)&\lhook\joinrel\longrightarrow G,\\
 (s_t)_t&\longmapsto
      \bigoplus_{t\in T}(s_t\oplus j_t s_t j_t^{-1})
       \ \oplus\ \mathrm{id}_{\mathcal R},\\
 \mathcal R&=\Q_\ell(-1)\oplus V_0\oplus H^3(D_0)
                          \oplus\bigoplus_{s\in T}M_s
 \end{aligned}
\]
after scalar extension to $\overline\Q_\ell$. In particular
$\End_G(V_t)=\overline\Q_\ell$ and $V_t$ admits no nonzero
$G$-intertwiner in either direction with $\mathcal R$ or
with $V_u$ for $u\ne t$.

At each prime the hypothesis holds for a finite family
algebraically independent over $\overline\Q$. One may adjoin
a finite set of smooth nonzero rational labels whose joint
projection contains the corresponding product of symplectic
groups, as asserted for such labels in \cite[Theorem~A]{PMmon}.
\end{lem}
\begin{proof}\label{proof:loc7}\phantomsection\label{idx:st7}
Extend scalars to $\overline\Q_\ell$ throughout. Write $\mathfrak g=\operatorname{Lie}G\subset\mathfrak{gl}(\mathcal H)$ and let
\[
 \pi=(\pi_t)_{t\in T}\colon\mathfrak g\longrightarrow\bigoplus_{t\in T}\mathfrak{gl}(V_t)
\]
be the projection.

\smallskip\noindent\emph{Step 1. $q_t^*\colon V_t\to S_t$ is an isomorphism for $t\in T$.} The map is $G$-equivariant by Lemma~\ref{lem:spread} and nonzero, because it is nonzero on the class of a top form. By Hypothesis~\ref{hyp:sep} the image of $G$ in $\mathrm{GL}(V_t)$ contains $\Sp(V_t)$, so $V_t$ is an irreducible $G$-module and $q_t^*$ is injective. Both spaces have dimension four by Lemma~\ref{lem:characters}.

\smallskip\noindent\emph{Step 2. Block form.} The field $k$ contains $\mu_5$, so the automorphisms in $H$, and at $t=0$ those in $A$, are defined over $k$ and their actions on cohomology commute with the Galois action. Hence $G$ commutes with them and preserves their isotypic components. By Lemma~\ref{lem:characters} these components are
\[
 M_s=\bigoplus_{\chi}M_{s,\chi}\quad\text{with}\quad\dim M_{s,\chi}=2\quad(s\in T),\qquad
 H^3(D_0)=\bigoplus_{a}\overline\Q_\ell\,x_a ,
\]
where $\chi$ runs over one hundred characters of $H$ and $a$ over the $204$ characters of $A$ occurring at the Fermat fibre. Under the isomorphism $q_0^*\colon V_0\simeq S_0$ of Lemma~\ref{lem:characters} the group $G$ also preserves four lines spanning $V_0$. Thus every summand of $\mathcal H$ other than the $V_t$ and $S_t$ with $t\in T$ is a direct sum of $G$-stable subspaces of dimension at most two.

\smallskip\noindent\emph{Step 3. One simple ideal for each label.} The group $G$ preserves the cup product on $V_t$ up to the multiplier $m^3$, and its image contains $\Sp(V_t)$. Hence
\[
 \bigoplus_{t}\mathfrak{sp}(V_t)\ \subset\ \pi(\mathfrak g)\ \subset\
 \bigoplus_{t}\big(\mathfrak{sp}(V_t)\oplus\overline\Q_\ell\,\mathrm{id}_{V_t}\big),
 \qquad [\pi(\mathfrak g),\pi(\mathfrak g)]=\bigoplus_{t}\mathfrak{sp}(V_t).
\]
In particular $\pi(\mathfrak g)$ is reductive with centre $\mathfrak z=\pi(\mathfrak g)\cap\bigoplus_t\overline\Q_\ell\,\mathrm{id}_{V_t}$. Let $\mathfrak g=\mathfrak r\rtimes\mathfrak l$ be a Levi decomposition, with $\mathfrak r$ the solvable radical and $\mathfrak l=\bigoplus_a\mathfrak l_a$ a direct sum of simple ideals. The image $\pi(\mathfrak r)$ is a solvable ideal of $\pi(\mathfrak g)$, so $\pi(\mathfrak r)\subset\mathfrak z$ and
\[
 \pi(\mathfrak l)=[\pi(\mathfrak l),\pi(\mathfrak l)]=[\pi(\mathfrak g),\pi(\mathfrak g)]=\bigoplus_{t}\mathfrak{sp}(V_t).
\]
Each $\pi(\mathfrak l_a)$ is an ideal of $\pi(\mathfrak l)$ and is zero or simple. Hence it is zero or equal to a single summand $\mathfrak{sp}(V_t)$. In detail,
if an ideal $J$ in the direct sum has nonzero projection to
the $t$th summand, then
\[
 [\mathfrak{sp}(V_t),J]\subseteq J\cap\mathfrak{sp}(V_t)
\]
is nonzero because $\mathfrak{sp}(V_t)$ has trivial centre.
The intersection is an ideal in the simple summand, so contains
that whole summand. A simple $J$ can contain just one such
nonzero ideal. This rules out a diagonal copy of the simple
algebra even for labels with the same rank. If $\pi(\mathfrak l_a)=\pi(\mathfrak l_b)=\mathfrak{sp}(V_t)$ with $a\ne b$, then
\[
 \mathfrak{sp}(V_t)=[\pi(\mathfrak l_a),\pi(\mathfrak l_b)]=\pi([\mathfrak l_a,\mathfrak l_b])=0,
\]
which is absurd. Since $\sum_a\pi(\mathfrak l_a)=\pi(\mathfrak l)$, for every $t\in T$ there is exactly one index $a(t)$ with $\pi(\mathfrak l_{a(t)})=\mathfrak{sp}(V_t)$. Put $\mathfrak s_t=\mathfrak l_{a(t)}$. Then
\[
 \pi_t\colon\mathfrak s_t\xrightarrow{\ \sim\ }\mathfrak{sp}(V_t),\qquad
 \pi_u(\mathfrak s_t)=0\quad(u\in T,\ u\ne t).
\]

\smallskip\noindent\emph{Step 4. $\mathfrak s_t$ acts trivially on the other summands.} Let $R\subset\mathcal H$ be the Tate line or one of the $G$-stable subspaces of Step~2, and put $d=\dim R\le2$. The kernel of $\mathfrak s_t\to\mathfrak{gl}(R)$ is an ideal of dimension at least $10-d^2>0$ in a simple Lie algebra, so it is all of $\mathfrak s_t$. By Step~1 the action of $\mathfrak g$ on $S_u$ is conjugate by $q_u^*$ to its action on $V_u$. Therefore $\mathfrak s_t$ acts through $\pi_t$ on $V_t$, through $q_t^*\pi_t(\,\cdot\,)(q_t^*)^{-1}$ on $S_t$, and by zero on every other summand of $\mathcal H$.

\smallskip\noindent\emph{Step 5. The subgroup.} Let $\Sigma\subset\mathrm{GL}(\mathcal H)$ be the image of the homomorphism
\[
 \prod_{t\in T}\Sp(V_t)\longrightarrow\mathrm{GL}(\mathcal H),\qquad
 (g_t)_t\longmapsto\bigoplus_{t\in T}\big(g_t\oplus q_t^*g_t(q_t^*)^{-1}\big)\oplus\mathrm{id},
\]
where $g_t$ acts on $V_t$, its conjugate on $S_t$, and the identity on all remaining summands. It is a closed connected subgroup and $\operatorname{Lie}\Sigma=\bigoplus_t\mathfrak s_t\subset\mathfrak g$ by Step~4. In characteristic zero $\operatorname{Lie}(\Sigma\cap G)=\operatorname{Lie}\Sigma\cap\mathfrak g=\operatorname{Lie}\Sigma$, so $(\Sigma\cap G)^\circ=\Sigma$ and $\Sigma\subset G$. More precisely
both algebraic groups and their scheme-theoretic intersection
are smooth in characteristic zero. The equality of tangent
spaces gives
$\dim(\Sigma\cap G)^\circ=\dim\Sigma$, and a proper closed
subset of the irreducible variety $\Sigma$ has smaller
dimension. This argument only uses a Levi decomposition of
the Lie algebra. It does not require reductivity of the
joint action on the complementary character spaces. This is the subgroup of the statement.

\smallskip\noindent\emph{Step 6. Algebraically independent labels.} Let $T=\{t_1,\ldots,t_r\}$ be algebraically independent over $\overline\Q$ and $U=\mathbb A^1\setminus\mu_5$. Up to a finite extension, $k$ is the function field of $U^r_{\Q(\mu_5)}$, and $\bigoplus_iV_{t_i}$ is the generic fibre of $\bigoplus_i\pr_i^*\mathbb V$, where $\mathbb V$ is the lisse sheaf of middle cohomology of the mirror family on $U$. The Galois group of the function field maps onto the fundamental group of $U^r$, because a connected finite \'etale cover of a normal integral scheme remains connected at the generic point. The geometric fundamental group of $U^r$ maps onto $\prod_i\pi_1(U_{\overline\Q})$, and its $i$th factor acts on $\pr_i^*\mathbb V$ alone and trivially on the Tate line. To see
this surjectivity directly, fix geometric points in all
coordinates but one. The inclusion $i_j:U\to U^r$ varying
the $j$th coordinate induces
\[
       (\pr_i)_*(i_j)_*
        =\begin{cases}\mathrm{id}&i=j,\\
                    1\ \text{(the trivial map)}&i\ne j
         \end{cases}
\]
on geometric fundamental groups, using the corresponding
base points. The images in the product give each direct
factor separately. Katz \cite[Theorem~8.6]{Katz} computes the Zariski closure of the complex monodromy of the invariant primitive summand $S_t$ of the pencil. Here the ambient $H^3(\PP^4)$ is zero, the rank is four and the middle degree is odd, so the closure is $\Sp_4$. The topological monodromy is defined over $\Q$, and the polynomial relations of fixed degree among its matrix entries are the solutions of a linear system over $\Q$, so its Zariski closure commutes with extension of scalars. By comparison \cite[\S21, including Theorem~21.3]{Mil} the \'etale monodromy contains the topological one and is contained in the symplectic group. Hence its closure on $S_t$ is $\Sp_4$. The image of $q_t^*$ is a nonzero stable subspace of $S_t$, so it is $S_t$, and the same holds on $V_t$. Therefore
\[
 \prod_{i=1}^r\Sp(V_{t_i})\ \subset\ \text{image of the connected geometric monodromy group in }\prod_i\mathrm{GL}(V_{t_i}),
\]
and Hypothesis~\ref{hyp:sep} holds. Finite extensions of $k$ do not change the connected groups.

\smallskip\noindent\emph{Step 7. Adjoining rational labels.} Let $T=T_c\sqcup T_v$ with $T_c\subset\Q\setminus\{0,1\}$ finite and $T_v$ algebraically independent, and let $k_0$ be the algebraic closure of $\Q$ in $k$, a number field. Let $G_c$ be the connected monodromy group of $\Q_\ell(-1)\oplus\bigoplus_{t\in T_c}V_t$ over $k_0$. The projection $G\to G_c$ is surjective by the finite-index argument of Lemma~\ref{lem:spread}, and the arithmetic assertion of \cite[Theorem~A]{PMmon} states that the image of $G_c$ in $\prod_{t\in T_c}\mathrm{GL}(V_t)$ contains $\prod_{t\in T_c}\Sp(V_t)$. By Step~6 the image of $G$ contains $\prod_{u\in T_v}\Sp(V_u)$ acting trivially on the constant summands. Let $(s_t)_{t\in T_c}$ be a symplectic tuple and choose $g\in G$ with $g|_{V_t}=s_t$ for $t\in T_c$. If $T_c\ne\varnothing$, the multiplier gives $m(g)^3=1$, so that
\[
 g|_{V_u}\in\Sp(V_u)\qquad(u\in T_v).
\]
Multiplying $g$ by an element of $G$ which acts by $(g|_{V_u})^{-1}$ on $V_u$ for $u\in T_v$ and trivially on $V_t$ for $t\in T_c$ gives an element of $G$ with image $((s_t)_{t\in T_c},(1)_{u\in T_v})$. Hence the projection of $G$ contains $\prod_{t\in T}\Sp(V_t)$.

\smallskip\noindent\emph{Step 8. Intertwiners.} Let $R$ be any of $M_s$, $V_0$, $S_0$, or $V_u,S_u$ with $u\ne t$. The element $-1\in\Sp(V_t)\subset\Sigma$ acts by $-1$ on $V_t$ and by $+1$ on $R$. A $G$-equivariant map between $V_t$ and $R$ commutes with it, so
\[
 \operatorname{Hom}_G(V_t,R)=\operatorname{Hom}_G(R,V_t)=0,\qquad
 \End_G(V_t)=\overline\Q_\ell ,
\]
the last equality by absolute irreducibility of the standard representation of $\Sp(V_t)$. No semisimplicity of $M_s$ is used. If such a scalar is induced by a rational Betti correspondence between identified copies, it is rational, being the ratio of two matching nonzero matrix entries over $\Q$.
\label{idx:en7}\end{proof}
In particular a rational correspondence of middle degree acts between the indicated rank-four spaces of distinct nonzero labels by zero, and on matched copies by rational scalars once identified by $q_t^*$. Rationality follows from comparison with rational Betti matrices. No map in either direction connects these spaces with any $M_s$ or Fermat space. These conclusions use no determination of the complete group on the two-dimensional spaces.

\section{The normalization of the graph}\label{sec:integral}

The graph is now determined over $\Q$ up to the choice of a generator of a line of intertwiners. Clearing denominators in a chosen generator would give only a rational square in a degree formula. We compute the integral image of the actual quotient graph. The relevant distinction is between the invariant lattice and the generally larger projection of the whole lattice by averaging.

Let $L_t=H^3(D_t,\Z)/\mathrm{tors}$, $P_t=L_t^H$, and $B_t=H^3(W_t,\Z)/\mathrm{tors}$. The intersection pairings on $L_t,B_t$ are unimodular by Poincaré duality. The next lemma applies to every smooth label, including zero, independently of Hypothesis~\ref{hyp:sep}.

\begin{lem}\label{lem:index}
For every $t\in\C$ with $t^5\ne1$, let $q_t^*:B_t\to L_t$ and
$q_{t*}:L_t\to B_t$ be the integral graph operators modulo
torsion. In rational cohomology and in the indicated lattices
one has
\[
 \begin{aligned}
 q_{t*}q_t^*&=125\,\mathrm{id}_{B_t},&
 q_t^*q_{t*}&=125e\quad\text{on }L_t,\\
 eL_t&=P_t^\vee=\tfrac1{25}P_t,&
 [P_t:q_t^*B_t]&=25,
 \end{aligned}
\]
where the dual uses the restricted cup pairing on $S_t$.
The two operators between the full free lattices have the
same nonzero Smith invariants $1,1,5,5$. They are primitive
as integral matrices and
\[
 P_t/q_t^*B_t\simeq B_t/q_{t*}L_t\simeq(\Z/5)^2.
\]
The restriction $q_{t*}|_{P_t}$ has Smith invariants
$25,25,125,125$.
\end{lem}
\begin{proof}\label{proof:loc8}\phantomsection\label{idx:st8}
\emph{Step 1. $q_{t*}q_t^*=125$ on $V_t$ for one transcendental $t$.} Put $q=q_t$. For a single transcendental label Hypothesis~\ref{hyp:sep} holds by Step~6 of the proof of Lemma~\ref{lem:groups}, which uses no arithmetic input. By Lemmas~\ref{lem:spread} and~\ref{lem:groups}, $q_*q^*=\lambda\,\mathrm{id}_{V_t}$ with $\lambda\in\Q$. To compute $\lambda$ let $D_t\xleftarrow{\,p\,}Z\xrightarrow{\,r\,}W_t$ be a smooth resolution of the graph, so that $q^*=p_*r^*$ and $q_*=r_*p^*$, and let $\omega\ne0$ be a holomorphic $3$-form on $W_t$. The rational pullback of $\omega$ extends to a holomorphic form $\alpha$ on $D_t$ by the codimension argument of Section~\ref{sec:fact}. The holomorphic forms $p^*\alpha$ and $r^*\omega$ agree on a dense open, hence $p^*\alpha=r^*\omega$. As $p_*p^*=\mathrm{id}$, we get $q^*\omega=p_*r^*\omega=\alpha$ and, by the projection formula,
\[
 \lambda\int_{W_t}i^9\,\omega\wedge\overline\omega
 =\int_{W_t}i^9\,(r_*p^*\alpha)\wedge\overline\omega
 =\int_Zi^9\,p^*\alpha\wedge r^*\overline\omega
 =\int_Zi^9\,r^*\omega\wedge r^*\overline\omega
 =125\int_{W_t}i^9\,\omega\wedge\overline\omega ,
\]
because $\deg r=\deg q=125$. The integral $\int_{W_t}i^9\,\omega\wedge\overline\omega$ is positive. Hence $\lambda=125$.

\smallskip\noindent\emph{Step 2. Extension to every smooth label.} Let $\mathcal D,\mathcal W\to U$ be the two smooth projective families and let $\Gamma$ be the closure of the relative graph on the torus in $\mathcal D\times_{\mathcal D/H}\mathcal W$. It is finite over $\mathcal W$, being closed in the base change of the finite quotient map, and it is integral and dominates the smooth curve $U$. Its local rings are therefore torsion-free, hence flat, over the local rings of $U$. Indeed the
local ring of the smooth base at a closed point is a discrete
valuation ring, its nonzero elements remain nonzero in the
function field of $\Gamma$, and any torsion-free module over
such a ring is flat. If $z$ is a local parameter at $t$, the
cycle-theoretic fibre is the Cartier divisor $(z)$ on $\Gamma$. In the fibre over $t\in U$ the part of $\Gamma_t$ over the complement of the torus of $W_t$ has dimension at most two by finiteness, and over the torus $\Gamma_t$ is the reduced graph of the quotient. Thus the three-dimensional cycle of $\Gamma_t$ is the closure of the graph of $q_t$ with multiplicity one. By flatness the refined pullback of $[\Gamma]$ to the fibre is this cycle, and cycle classes are compatible with this pullback \cite[Chapters~6 and~19]{Ful}. Hence
\[
 [\overline{\Gamma_{q_t}}]=[\Gamma]\big|_{D_t\times W_t}\in H^6(D_t\times W_t,\Z)\qquad(t\in U),
\]
and these classes form a flat section of the local system of sixth cohomology groups of $\mathcal D\times_U\mathcal W$. Pullback, cup product and integration along the fibres commute with parallel transport. Therefore $q_t^*$ and $q_{t*}$ are morphisms of local systems on the connected base $U$, and transporting the identity of Step~1 gives
\[
 q_{t*}q_t^*=125\,\mathrm{id}_{V_t}\qquad(t\in U).
\]

\smallskip\noindent\emph{Step 3. $q_t^*V_t=S_t$ and $q_t^*q_{t*}=125e$.} By Step~2 the map $q_t^*$ is injective. Its image lies in $S_t$ because $q_th=q_t$ for $h\in H$, and $\dim V_t=\dim S_t=4$ by Lemma~\ref{lem:characters}. Hence $q_t^*V_t=S_t$. On $S_t=q_t^*V_t$ we have $q_t^*q_{t*}q_t^*=125q_t^*$, so $q_t^*q_{t*}=125$ there. On $M_t$ the relation $q_{t*}h^*=q_{t*}$ gives $q_{t*}=q_{t*}e=0$. Together, $q_t^*q_{t*}=125e$. Both identities hold on the free parts $B_t$, $L_t$ of integral cohomology, since these inject into rational cohomology, the graph class is integral, and $125e=\sum_{h\in H}h^*$ is integral.

\smallskip\noindent\emph{Step 4. $eL_t=P_t^\vee$.} The lattice $P_t=L_t^H$ is primitive. Indeed if $nx\in P_t$ with $n\ne0$, then $n(h^*x-x)=0$ in a free group for every $h\in H$, hence $x\in P_t$. The operator $e$ is self-adjoint for the cup product, since the product is $H$-invariant and $H$ is closed under inversion. Its image $S_t$ and kernel $M_t$ are therefore orthogonal and the pairing on $S_t$ is nondegenerate. Let $P_t^\vee=\{y\in S_t:\langle y,P_t\rangle\subset\Z\}$. For $x\in L_t$ and $y\in P_t$,
\[
 \langle ex,y\rangle=\langle x,ey\rangle=\langle x,y\rangle\in\Z ,
\]
so $eL_t\subset P_t^\vee$. Conversely, an integral functional on the primitive sublattice $P_t$ extends to $L_t$ and, $L_t$ being unimodular, is of the form $\langle x,\cdot\rangle$ with $x\in L_t$. On $P_t$ it equals $\langle ex,\cdot\rangle$. Hence $eL_t=P_t^\vee$.

\smallskip\noindent\emph{Step 5. The Gram matrix of $eL_t$.} The lattices $L_t$ with their pairings and $H$-actions form a local system on $U$, which contains $0$, so it suffices to compute at $t=0$. By \cite[Corollary~2.2]{Loo}, and the duality between middle homology and cohomology, $L_0=\Z[A]\,a$ is a cyclic $\Z[A]$-module and, for $x,y\in\Z[A]$,
\[
 \langle xa,ya\rangle=\pm\,\Big[\,x\,\overline y\,\prod_{i=0}^4(1-u_i)\Big]_1 ,
\]
where $u_i\in A$ multiplies the $i$th coordinate by a fixed primitive fifth root of unity, the bar inverts group elements and $[\,\cdot\,]_1$ is the coefficient of the identity. All $u_i$ have the same image $u$ in $A/H\simeq\Z/5$. For $b\in\Z[A]$ let $\overline b\in\Z[u]/(u^5-1)$ denote its image. Then $[eb]_1=125^{-1}\sum_{h\in H}[b]_h=125^{-1}[\overline b]_1$, and since $e\overline e=e$,
\[
 \langle e\,u^ja,\,e\,u^ka\rangle=\pm\frac1{125}\big[u^{j-k}(1-u)^5\big]_1=\pm\frac{c_{k-j}}{125},
 \qquad (1-u)^5\equiv\sum_{n=0}^4c_nu^n\pmod{u^5-1},
\]
with $(c_0,\ldots,c_4)=(0,-5,10,-10,5)$ and indices modulo five. The elements $e\,u^ja$, $0\le j\le4$, generate $eL_0$ and their sum is $125^{-1}\sum_{g\in A}ga=0$, because no trivial character of $A$ occurs in $H^3(D_0)$ (Lemma~\ref{lem:characters}). As $eL_0$ has rank four, $e\,u^ja$ with $0\le j\le3$ is a basis, with Gram matrix $\pm J/25$, where
\[
 J=\big(c_{k-j}/5\big)_{0\le j,k\le3}=
 \begin{pmatrix}
 0&-1&2&-2\\
 1&0&-1&2\\
 -2&1&0&-1\\
 2&-2&1&0
 \end{pmatrix},\qquad
 \operatorname{Pf}(J)=(-1)(-1)-2\cdot2+(-2)(-1)=-1 .
\]
For example the entries in the first row arise from
the coefficients of $1,u,u^2,u^3$ after the terms $1-u^5$
cancel. The remaining coefficient is fixed by skew-symmetry.
For a $4\times4$ alternating matrix the determinant is
$(J_{12}J_{34}-J_{13}J_{24}+J_{14}J_{23})^2$ with indices
numbered from one.
Thus $\det J=1$.

\smallskip\noindent\emph{Step 6. $P_t=25\,eL_t$ and the index.} For the form $J/25$ on $\Z^4$ the dual lattice is $25J^{-1}\Z^4=25\Z^4$. With Step~4 this gives
\[
 P_t=(P_t^\vee)^\vee=(eL_t)^\vee=25\,eL_t ,
\]
and in the basis $25\,e\,u^ja$ the pairing on $P_t$ is $\pm25J$. Write $J_P=\pm J$ for the Gram matrix of $P_t$ divided by $25$ and $J_B$ for that of $B_t$. Both are unimodular. By Step~2, $\langle q_t^*x,q_t^*y\rangle=\langle x,q_{t*}q_t^*y\rangle=125\langle x,y\rangle$. If $C\in M_4(\Z)$ is the matrix of $q_t^*\colon B_t\to P_t$ in these bases, then
\[
 C^{\mathsf T}(25J_P)C=125J_B,\qquad\text{that is,}\qquad C^{\mathsf T}J_PC=5J_B .
\]
Taking determinants, $(\det C)^2=5^4$, so
\[
 [P_t:q_t^*B_t]=|\det C|=25 .
\]

\smallskip\noindent\emph{Step 7. Smith forms.} The last identity also gives
\[
 5\,C^{-1}=J_B^{-1}C^{\mathsf T}J_P\in M_4(\Z),\qquad\text{hence}\qquad 5P_t\subset q_t^*B_t .
\]
The quotient $P_t/q_t^*B_t$ has order $25$, is killed by $5$ and is generated by four elements. Therefore
\[
 P_t/q_t^*B_t\simeq(\Z/5)^2,
\]
and the Smith form of $C$ is $\operatorname{diag}(1,1,5,5)$. Since $P_t$ is primitive in $L_t$, a basis of $P_t$ extends to a basis of $L_t$, so $q_t^*\colon B_t\to L_t$ has the same four nonzero Smith entries. In particular the greatest common divisor of its entries is one. The matrix of $q_{t*}\colon L_t\to B_t$ is the transpose of that of $q_t^*$ multiplied on both sides by the unimodular Gram matrices of $L_t$ and $B_t$. It has the same Smith entries, is primitive, and
\[
 B_t/q_{t*}L_t\simeq(\Z/5)^2 .
\]
To see the effect of the restriction, identify $q_t^*B_t$
with the column span of $C$ in $P_t$. Write $C=UDV$ with
$U,V$ unimodular over $\Z$ and $D=\operatorname{diag}(1,1,5,5)$.
The identity $q_{t*}q_t^*=125$ gives
\[
   (q_{t*}|_{P_t})\,U=V^{-1}
                \operatorname{diag}(125,125,25,25).
\]
Reversing the order of the basis vectors gives the claimed
Smith entries $25,25,125,125$.
\label{idx:en8}\end{proof}

\section{Degrees and the possible reverse direction}\label{sec:degrees}

For a dominant map $h\colon X\dashrightarrow Y$ between smooth projective threefolds, write $h^*=p_*r^*$ using a resolution $X\xleftarrow{p}Z\xrightarrow{r}Y$. Its transpose is $h_*=r_*p^*$. In general $p^*p_*$ on $Z$ loses exceptional classes. For example, let $Y$ be the blow-up of $\PP^3$ along a smooth curve $C$ of positive genus and $h$ the inverse birational map. The exceptional summand $H^1(C)(-1)$ of $H^3(Y)$ maps to zero in $H^3(\PP^3)$. Thus a dimension comparison on $H^3$ alone cannot exclude rational maps in the reverse direction. The integration argument on holomorphic top forms is always valid.

\begin{prop}\label{prop:one}
Fix $s,t\in T$ and assume Hypothesis~\ref{hyp:sep} at one
prime. Let $X_s\in\{D_s,W_s\}$ and $Y_t\in\{D_t,W_t\}$.
For any dominant rational map $h:X_s\dashrightarrow Y_t$
one has $s=t$. Set $R(D_t)=S_t$ and $R(W_t)=V_t$. The
graph pullback sends $R(Y_t)$ into $R(X_t)$, with the action
and degree given in the corresponding row for some
$c\in\Z\setminus\{0\}$.
\[
 \begin{array}{c|c|c}
 X_t\dashrightarrow Y_t & h^*|_{R(Y_t)}&\deg h\\ \hline
 D_t\dashrightarrow D_t,\ W_t\dashrightarrow W_t
   &c\,\mathrm{id}&c^2\\
 D_t\dashrightarrow W_t & c\,q_t^*&125c^2\\
 W_t\dashrightarrow D_t & c\,q_{t*}|_{S_t}&125c^2
 \end{array}
\]
In the last row $h^*$ also vanishes on $M_t$. This row asserts
only a necessary condition for existence.
\end{prop}
\begin{proof}\label{proof:loc9}\phantomsection\label{idx:st9}
Put $j_{D_t}=q_t^*$ and $j_{W_t}=1$. These maps identify $V_t$ with $R$ over $\Q$. For a source $X_s$ and target $Y_t$, project the pullback to $R(X_s)$ by $e$ or the identity and denote the projection by $\pi_X$. The composite
\[
 V_t\xrightarrow{j_{Y_t}}H^3(Y_t)\xrightarrow{h^*}H^3(X_s)
 \xrightarrow{j_{X_s}^{-1}\pi_X}V_s
\]
is a morphism of the connected Galois representations after comparison. Its projection before applying $\pi_X$ to any complementary summand is zero by the sign argument of Lemma~\ref{lem:groups}. For $s=t$ the intertwiner is scalar, and $q_{t*}|_{S_t}=125j_{D_t}^{-1}$ by Lemma~\ref{lem:index}. In the reverse row of the table we absorb this factor into the definition of the initially rational $c$.

By Lemmas~\ref{lem:spread} and~\ref{lem:groups} the pullback of the target rank-four space lands in the source rank-four space and is zero for different labels. The nonzero pullback on top forms excludes the latter case. For matching labels the action is a rational multiple of the indicated map. Indeed the
two endomorphisms being compared have rational Betti matrices.
If $B=\lambda A$ after scalar extension with $A_{ij}\ne0$, then
$\lambda=B_{ij}/A_{ij}\in\Q$. For the reverse row the
possible map $M_t\to V_t$ is zero by Step~8 of
Lemma~\ref{lem:groups}, so the multiple of $q_{t*}$ extends
to the full lattice before testing its denominators. In the first row the rational scalar preserves the corresponding integral lattice, either $P_t=L_t\cap S_t$ or $B_t$. Indeed graph pullback is the composite of integral pullback and integral Gysin pushforward on a resolution, hence integral modulo torsion. No equivariance of a self-map of $D_t$ for the finite group $H$ is needed. A rational scalar preserving a nonzero free lattice is an integer. In the other rows the whole map on $H^3$ is given by the indicated multiple, since $M_t$ cannot contribute on either side. If $c=a/b$ in lowest terms and $c$ times an integral matrix is integral, then $b$ divides every entry. Lemma~\ref{lem:index} thus gives $b=1$. In the reverse row restriction to $P_t$ would only imply $25c\in\Z$, by Lemma~\ref{lem:index}. Testing the integral graph on $L_t$ is what gives $c\in\Z$.

More explicitly, in integral bases giving the Smith form
of either mixed operator, multiplying by $c$ produces a
nonzero block $\operatorname{diag}(c,c,5c,5c)$. The change
of bases preserves the integrality of the graph operator,
so its first entry alone forces $c\in\Z$.

Choose top forms $\omega$ on $W_t$ and $q_t^*\omega$ on $D_t$. Their squared norms have ratio $1:125$ in that order. Pullback on these forms has coefficient $c,c,125c$, respectively, in the three rows. For a target volume form $\eta$,
\[
 \deg h=\|h^*\eta\|^2/\|\eta\|^2
\]
by integration on a resolution as in Lemma~\ref{lem:index}. The two mixed ratios are respectively $125c^2$ and $(125c)^2/125$, both equal to $125c^2$. In the last ratio we used $q_{t*}q_t^*\omega=125\omega$.
\label{idx:en9}\end{proof}

\subsection*{Degrees at the Fermat label}\label{sec:fermatdegrees}

The separation between zero and a nonzero label in $T$ holds
in both directions. By Step~8 of Lemma~\ref{lem:groups} a
correspondence induces zero between their rank-four parts in
either direction. The pullback of a nonzero holomorphic top form
would have a nonzero component in precisely that part. Thus
a dominant map cannot make this change of label.

For two factors at zero put $K=\Q(\zeta_5)$ and let $u$ be
the action on $S_0$ of scaling one coordinate by $\zeta_5$.
The four constant-tuple lines of Lemma~\ref{lem:characters}
are its four distinct primitive eigenspaces. They are Hodge
lines, since $u$ respects Hodge type. Each type
$(3,0),(2,1),(1,2),(0,3)$ occurs once. Indeed $S_0$ contains
the top form and its conjugate, both with multiplicity one, and
the other two dimensions are exchanged by complex conjugation.
A rational Hodge map $S_0\to M_0$ kills the $(3,0)$ line, so
it kills all four lines by conjugating the eigenvectors over
$K/\Q$. Transposing by the two nondegenerate restricted
pairings gives the same vanishing for $M_0\to S_0$.
Every Hodge endomorphism of $S_0$ preserves each eigenspace,
hence commutes with $u$. Conversely $\Q[u]$ consists of Hodge
endomorphisms. Since $u$ has minimal polynomial
$\Phi_5$ of degree four, $S_0$ has dimension one over $\Q[u]$.
Consequently
\[
 \End_{\rm Hdg}(S_0)=\End_{\Q[u]}(S_0)=\Q[u]\simeq K,
 \qquad u^\dagger=u^{-1}.
\]
The adjoint on this field is complex conjugation by invariance
of cup product under $u$. Transport this description to $V_0$
by $q_0^*$, which multiplies pairings by $125$.

Consider a dominant map $h$ of degree $d$ between factors at
zero. When the types agree, let $\alpha\in K$ represent the
pullback on the rank-four space. When the types differ, define
a map $C:V_0\to S_0$ in a common direction by
\[
 C=\begin{cases}
   h^*, & h:D_0\dashrightarrow W_0,\\
   h_*, & h:W_0\dashrightarrow D_0.
 \end{cases}
 \qquad C=\alpha q_0^*,\quad \alpha\in K.
\]
Both choices map $B_0$ into $P_0$ integrally, by the graph
and the vanishing just proved. For a reverse map the pullback
is $C^\dagger=q_{0*}\bar\alpha e$, extending $\bar\alpha$
from $S_0$ by the displayed projection. Choose the embedding
$\sigma:K\hookrightarrow\C$ acting on the holomorphic line.
For $0\ne\omega\in H^0(W_0,K_{W_0})$ the two forms $\omega$
and $q_0^*\omega$ have squared norms in the ratio $1:125$.
In the mixed cases the images of the target forms are
$\sigma(\alpha)q_0^*\omega$ and $125\sigma(\bar\alpha)\omega$,
respectively. Integration as in Proposition~\ref{prop:one}
therefore gives
\[
 d=\begin{cases}
     \alpha\bar\alpha,&\text{equal types},\\
     125\alpha\bar\alpha,&\text{different types}.
    \end{cases}
\]
These are field identities, since they hold after the injective
embedding $\sigma$ and $d$ is rational.

In the mixed cases multiplication by $\alpha$ on the underlying
rational space has determinant $N_{K/\Q}(\alpha)
=(\alpha\bar\alpha)^2$. Lemma~\ref{lem:index} now yields
\[
 [P_0:CB_0]
 = [P_0:q_0^*B_0]\,|N_{K/\Q}(\alpha)|
 =25(d/125)^2=(d/25)^2 .
\]
A rational number whose square is integral is an integer.
Thus $25\mid d$. This index calculation uses the full
integral graph in the reverse case by transposing it.

There is a further restriction for all four choices of types.
For a prime $l\equiv2,3,4\bmod5$ choose an integer $a$ so
$\beta=l^{-a}\alpha\in\Z_{(l)}[u]$ has nonzero reduction
modulo $l$, by using its four coordinates in the power basis.
The ring $\F_l[u]/(\Phi_5)$ is a product of fields, since
$l\ne5$. The involution $u\mapsto u^{-1}$ preserves every
field factor. In fact $l^j\equiv-1\bmod5$ for some $j$, so
this involution on the reduction is a power of Frobenius.
On a factor where $\beta$ is nonzero, $\beta\bar\beta$ is
also nonzero. This product is rational and $l$-integral,
so its $l$-adic valuation is zero. Since $l\nmid125$, we get
\[
                   v_l(d)=2a .
\]
This proves the parity assertion without imposing any symplectic
hypothesis at zero. It gives necessary degree conditions only.

There are two separate consequences of this computation. The label constraint becomes a matching problem for products. In the opposite direction to the quotient, the missing middle cohomology has to appear on a resolution. We keep the integral pairing throughout the second argument, since a rank bound alone discards its discriminant.

\begin{proof}[Proof of the degree and lattice assertions in Theorem~\ref{B}]\label{proof:loc10}\phantomsection\label{idx:st10}
Theorem~\ref{A} and Proposition~\ref{prop:one} give the injection respecting labels. When both sets of inequalities hold, first assign $d_t(Y)$ distinct original sources to the original targets of label $t$. The number of unused sources of this label is
\[
 m_t(X)-d_t(Y)\ \ge\ m_t(Y)-d_t(Y)=b_t(Y),
\]
and either type maps to a mirror of that label. This accounts for all targets. Use identities, quotient maps and projection. In equal dimension the injection is bijective. At label $t$ let $u_t$ count original-to-mirror changes and $v_t'$ count the reverse. Then
\[
 d_t(X)-d_t(Y)=u_t-v_t',\qquad
 \nu-\sum_t|d_t(X)-d_t(Y)|=2\sum_t\min(u_t,v_t').
\]
The separable degree of a product is the product of the individual degrees, by counting points over a common open of finite étale fibres. Thus $a$ is the product of the absolute scalar coefficients and $b=a\,125^{\sum_t\min(u_t,v_t')}$.

If zero is also present, the same injection respects the
enlarged label set by Section~\ref{sec:fermatdegrees}. For
any label where $d_t(X)<d_t(Y)$, at least $d_t(Y)-d_t(X)$
original targets must use mirror sources. Conversely, if a
reverse map exists there, assign all original sources first
to original targets. The remaining $b_t(X)$ mirror sources
suffice, since
\[
 b_t(X)-\big(d_t(Y)-d_t(X)\big)=m_t(X)-d_t(Y)\ge b_t(Y).
\]
Combining the two cases proves the exact criterion subject to
the individual reverse-map problem. In equal dimension with
zero allowed, the bound taking both scalar fields into account is
\[
 \deg f =
 125^{\sum_{t\in T}|d_t(X)-d_t(Y)|}\,
 25^{|d_0(X)-d_0(Y)|}\,c,
 \quad c\in\Z_{>0},\qquad
 v_l(c)\in2\Z\quad(l\equiv2,3,4\bmod5).
\]
Indeed the number of changes at zero is at least the absolute
difference there, and all the extracted factors are powers of
five. The stronger square formula in Theorem~\ref{B} assumes
all labels belong to $T$.

For any smooth $t$ and a proposed reverse map, resolve the indeterminacy by smooth blow-ups $W_t\xleftarrow{p}Z\xrightarrow{r}D_t$ by principalization in characteristic zero \cite{Hir}. Blow-ups along smooth divisors are isomorphisms. Disconnected centres can be separated into their disjoint connected components, leaving points and smooth curves. The morphism $r$ is generically finite and $r_*r^*=(\deg r)\mathrm{id}$ by the projection formula. Thus
\[
 204\le b_3(Z)=4+2\sum_i g(C_i)
\]
by the blow-up formula, with no contribution from point centres.

To see the exact summand used here, let $\pi\colon\widetilde X\to X$ be one such blow-up with centre $C$, exceptional divisor $j\colon E\hookrightarrow\widetilde X$ and projection $\rho\colon E\to C$. For integral cohomology the relative groups of $(X,C)$ and $(\widetilde X,E)$ are isomorphic by excision, since both compute compact support on the common complement. Pullback on absolute cohomology is injective by $\pi_*\pi^*=\mathrm{id}$ and on the centres by the projective bundle formula. The diagram of the long exact sequences then gives
\[
 H^3(\widetilde X)/\pi^*H^3(X)
 \ \simeq\ H^3(E)/\rho^*H^3(C).
\]
Indeed if a restriction lies in the lower pullback, its boundary downstairs vanishes by the relative isomorphism. Subtract a lift downstairs and use the relative isomorphism once more. For surjectivity, the boundary of a class on $E$ comes from a relative class downstairs mapping to zero in $H^4(X)$ by injectivity of $\pi^*$. It is thus the boundary of a class on $C$, which may be subtracted. For a point the quotient is zero. For a curve it is $\xi\rho^*H^1(C)$, $\xi=c_1(\mathcal O_E(1))$. The map $j_*\rho^*$ realizes this summand up to sign by $j^*j_*=-\xi$, and $\pi_*j_*\rho^*=0$ since integration along the projective-line fibres kills pullbacks. Thus $j_*\rho^*$ gives an integral direct complement, since its restriction followed by projection onto $\xi\rho^*H^1(C)$ is minus the identity on that summand. This identifies $\ker\pi_*$ with $H^1(C,\Z)(-1)$ compatibly with the Hodge structures on free parts. Iterating, using pullbacks to the final space, identifies $\ker p_*$ with the direct sum of all such terms. This proves the genus bound. For a nonzero $t$ with
Hypothesis~\ref{hyp:sep} on $\{t\}$, Proposition~\ref{prop:one}
gives $p_*r^*M_t=0$. At $t=0$ this follows from the Hodge
calculation above. In either case $r^*M_t$ lies in the sum
of the exceptional $H^1(C_i)(-1)$ by the same decomposition.

\smallskip
\noindent\emph{Pairing and image of the exceptional part.}
The sign in the blow-up formula is important here. For $\alpha,\beta\in H^1(C,\Z)$,
\[
 \int_{\widetilde X}j_*\rho^*\alpha\cup j_*\rho^*\beta
 =-\int_E \xi\cup\rho^*(\alpha\cup\beta)
 =-\int_C\alpha\cup\beta .
\]
The pullback from $X$ is orthogonal to this summand by $\pi_*j_*\rho^*=0$. Each subsequent pullback is an isometry, so, modulo torsion, the decomposition is orthogonal over $\Z$,
\[
 H^3(Z,\Z)_{\rm free}=p^*B_t\ \perp\ E_p,\qquad
 E_p=\bigoplus_i H^1(C_i,\Z)(-1).
\]
Here $E_p$ is unimodular for the negative of the sum of the curve pairings.

For the integral embedding assume the extra hypothesis in
Theorem~\ref{B}\textup{(iii)}.
If $t\ne0$ take $T=\{t\}$ for this calculation. Put $d=\deg r$ and $A=p_*r^*$.
For $t\in T$ we have $d=125c^2$ and $A=cq_{t*}$, hence
$A^\dagger A=de$. At zero the preceding computation gives
$A^\dagger=\alpha q_0^*$ and
\[
 A^\dagger A=\alpha q_0^*q_{0*}\bar\alpha e
             =125\alpha\bar\alpha e=de.
\]
In either case $A$ kills $M_t$. Define
\[
 T_p=(1-p^*p_*)r^*=r^*-p^*A\colon L_t\longrightarrow E_p.
\]
Write $\dagger$ for adjunction with respect to these alternating pairings. The projection $p^*p_*$ is self-adjoint and idempotent. Hence on rational cohomology
\[
 \begin{aligned}
 T_p^\dagger T_p
 &=r_*(1-p^*p_*)r^*=d\,\mathrm{id}-A^\dagger A\\
 &=d\,\mathrm{id}-de=d(1-e).
 \end{aligned}
\]
One must still rule out a nonzero isotropic image of $S_t$. All maps in the definition of $T_p$ respect rational Hodge structures. Thus $T_p(S_t)$ is a sub-Hodge structure of $E_p\otimes\Q$ on which the pairing vanishes identically. After shifting both indices down by one, a nonzero such substructure would contain a nonzero $(1,0)$-vector $\eta=(\eta_i)$ and its conjugate. But then $i\sum_i\int_{C_i}\eta_i\wedge\bar\eta_i>0$ by positivity on each curve. This contradiction proves $T_p e=0$. On $M_t$, $T_p=r^*$ is injective and its pairing is the middle pairing multiplied by $d$. In particular $d^{-1}T_p^\dagger$ retracts the rational image onto $M_t$.

\smallskip
\noindent\emph{Integral source of the embedding.}
Let $N=L_t\cap M_t=P_t^\perp$ and write $N^\vee$ for its pairing dual inside $M_t$. As for $P_t$ in Lemma~\ref{lem:index}, $N$ is primitive, and unimodularity gives $(1-e)L_t=N^\vee$. Thus the map on $N^\vee$ defined by
\[
 (1-e)x\longmapsto T_p x,\qquad x\in L_t,
\]
is well defined, integral and injective, with image $T_pL_t$. Explicitly,
if $(1-e)x=(1-e)y$ then $x-y\in S_t$ and $T_p(x-y)=0$.
If $T_p x=0$ then $d(1-e)x=T_p^\dagger T_p x=0$, forcing
$(1-e)x=0$ over $\Q$. The integral image lies in $E_p$
because $p_*T_p=0$ and both graph operations are integral
on the free lattices. For $x,y\in L_t$ we have
\[
 \begin{aligned}
 \langle T_p x,T_p y\rangle_{E_p}
 &=\langle x,T_p^\dagger T_p y\rangle_{L_t}\\
 &=d\langle x,(1-e)y\rangle_{L_t}
  =d\langle(1-e)x,(1-e)y\rangle_{M_t}.
 \end{aligned}
\] In particular one has to use the dual lattice, even though $r^*$ on its own is only known a priori to be integral on $L_t$.

For completeness the maps induced by $e,1-e$ give isomorphisms
\[
 P_t^\vee/P_t\ \longleftarrow\
 L_t/(P_t\oplus N)\ \longrightarrow\ N^\vee/N.
\]
Surjectivity follows from the dual descriptions. If $ex\in P_t$, then $x-ex\in N$ and conversely, giving both kernels. In particular $N^\vee/N\simeq(\Z/25)^4$ by Lemma~\ref{lem:index}. Taking absolute determinants of the pairing matrices gives
\[
 |\det N|=25^4,\qquad
 |\det(T_pL_t)|=d^{200}|\det N^\vee|=d^{200}/25^4.
\]
When $\sum_i g(C_i)=100$, both $T_pL_t$ and $E_p$ have rank $200$. The latter is unimodular, so the indicated determinant equals $[E_p:T_pL_t]^2$. This proves the index formula. Indeed with a
basis of $E_p$ and integral inclusion matrix $U$ for the image,
\[
  |\det(U^{\mathsf T}J_{E_p}U)|=|\det U|^2,\qquad
  |\det U|=[E_p:T_pL_t]=d^{100}/25^2 .
\]
If the genus inequality is strict, the image has smaller rank
than $E_p$ and the determinant calculation is a discriminant
statement. The index in that ambient lattice is then infinite.
\label{idx:en10}\end{proof}

In the forward direction $D_t\dashrightarrow W_t$ with $t\in T$, the same construction on a resolution gives $A=cq_t^*$ and $A^\dagger A=125c^2\,\mathrm{id}=d\,\mathrm{id}$ on $V_t$. The positivity argument applied to the entire image of $T_p$ now gives $r^*=p^*c q_t^*$ on $V_t$. In the reverse direction at equality in the genus bound, the argument instead gives an isomorphism
\[
 M_t(1)\ \simeq\ \bigoplus_i H^1(C_i,\Q)
\]
of rational Hodge structures. Section~\ref{sec:shared} identifies the required abelian factor for rational parameters. We prepare the argument by showing that a reverse map would already give a splitting over $\Q$ at every smooth label, independently of the symplectic assumption.

\subsection*{Cancellation by rational correspondences}\label{sec:cancel}
Assume only that a reverse map exists and keep the resolution above. Let $L=H^3(Z,\Q)$, $B=V_t$, $E=E_p\otimes\Q$ and let
\[
 i=p^*:B\longrightarrow L,\qquad
 j=r^*q_t^*:B\longrightarrow L,\qquad
 k=r^*|_{M_t}:M_t\longrightarrow L .
\]
The identities
\[
 i^\dagger i=1,\qquad j^\dagger j=125d,\qquad
 k^\dagger k=d,\qquad j^\dagger k=0,\qquad E=\ker i^\dagger
\]
follow from the projection formula and Lemma~\ref{lem:index}. For $k^\dagger$ one uses $(1-e)r_*$. In the absence of the group hypothesis $i^\dagger k$ is not known to vanish. To compensate we choose a rational left projection which is invertible on both copies of $B$.

Set $\beta=i^\dagger+u j^\dagger$ with $u\in\Q$. Then
\[
 \beta i=1+u j^\dagger i,\qquad
 \beta j=i^\dagger j+125du\,\mathrm{id}_B .
\]
As polynomials in $u$ these determinants satisfy
\[
 \det(\beta i)(0)=1,\qquad
 [u^4]\det(\beta j)=(125d)^4\ne0 .
\]
Choose $u\in\Q$ outside the finite union of their zero sets.
Then $\beta$ is surjective onto $B$ and the restrictions
to $iB$ and $jB$ are isomorphisms. Put
\[
 \Pi=1-ii^\dagger,\qquad
 Q_i=1-i(\beta i)^{-1}\beta,\qquad Q_j=1-j(\beta j)^{-1}\beta .
\]
The last two operators project to $\ker\beta$ along $iB$ and $jB$ respectively. For instance,
\[
 \beta Q_i=\beta-\beta i(\beta i)^{-1}\beta=0,\qquad
 Q_i i=i-i(\beta i)^{-1}\beta i=0,\qquad
 Q_i|_{\ker\beta}=1 .
\]
This proves $Q_i^2=Q_i$, and replacing $i$ by $j$ proves
the same three identities for $Q_j$. The projector $\Pi$
has image $E=\ker i^\dagger$. All these maps are induced on the indicated groups by rational algebraic correspondences. For the inverses this follows from the characteristic polynomial of an invertible rational endomorphism of $B$, expressing the inverse as a polynomial in the endomorphism. For the exceptional summands the inclusion is the pullback to the final blow-up of $j_*\rho^*$ at the relevant step, and the inverse on that summand is given by undoing later pullbacks by pushforward and then applying $-\rho_*j^*$, in the notation of the blow-up calculation.

Define
\[
 T=\Pi Q_j k:M_t\longrightarrow E,\qquad
 R=d^{-1}k^\dagger Q_i|_E:E\longrightarrow M_t .
\]
Since $Q_i i=0$, we have $Q_i\Pi=Q_i$, while $Q_iQ_j=Q_j$
because $\operatorname{im}Q_j=\ker\beta$. Substituting gives
\[
 \begin{aligned}
 RT&=d^{-1}k^\dagger Q_i\Pi Q_jk
      =d^{-1}k^\dagger Q_jk\\
   &=d^{-1}\big(k^\dagger k-k^\dagger j(\beta j)^{-1}\beta k\big)
      =\mathrm{id}_{M_t}.
 \end{aligned}
\]
Here $k^\dagger j=0$ is the adjoint of $j^\dagger k=0$.
Consequently $(TR)^2=T(RT)R=TR$ with image $T(M_t)$
and kernel $\ker R$.
We have proved that $M_t(1)$ is a direct summand of $\bigoplus_iH^1(C_i,\Q)$ by explicit algebraic maps on cohomology. This is a statement about a proposed resolution. The chosen projection involves rational inverses, so it does not give the integral index calculation without the stronger hypothesis. Idempotence here is an equality of cohomological actions.

\subsection*{Consequences for products}
Let $U_-$ consist of the labels for which a dominant $W_t\dashrightarrow D_t$ exists. Put $T^+=T\cup\{0\}$. For labels in $T^+$ the exact matching criterion is
\[
 m_t(X)\ge m_t(Y)\ \ (t\in T^+),\qquad
 d_t(X)\ge d_t(Y)\ \ (t\in T^+\setminus U_-).
\]
Necessity follows from the injection. At labels in $U_-$ both directions are available, so no second inequality is needed there. Determining $U_-$ is a separate problem. For instance, $D_t^2\dashrightarrow W_t^2$ realizes $125^2$ by $q_t\times q_t$. Any reverse map between the squares would supply a reverse map on a single factor. A dominant morphism $W_t\to D_t$ is excluded even without the hypothesis by the genus bound with no blow-ups.

For self-maps of a product with labels in $T$ the degree is a square since $\nu$ is even. The bound with $b=1$ in Theorem~\ref{B} is attained whenever all changes can be taken in the forward direction. Even for one factor the classification of possible larger degrees requires additional geometry. Birational self-maps permute equal factors and act by signs on the matched rank-four summands at nonzero labels by Corollary~\ref{cor:stable} and Proposition~\ref{prop:one}.

\subsection*{Everywhere defined maps}
For dominant \emph{morphisms} the matching problem has a complete answer. Even with arbitrary smooth labels, a dominant morphism of products is a projection to distinct factors followed by isomorphisms on those factors. Indeed the rational separation in Theorem~\ref{A} gives a morphism on each selected factor by restricting to a section of its projection obtained by fixing the other coordinates. On the dense open where the single-factor rational map is defined its pullback and the given morphism agree everywhere by separatedness. Thus any such section provides the claimed extension.

Each resulting dominant morphism $h\colon X_s\to Y_t$ between threefolds is generically finite. Its Jacobian determinant is a nonzero section of $K_{X_s}\otimes h^*K_{Y_t}^{-1}\simeq\mathcal O_{X_s}$ and hence nowhere vanishing. Thus $h$ is étale and, being proper and quasi-finite, finite. For the associated finite covering of compact complex manifolds each cell of the base lifts with multiplicity $\deg h$. Consequently
\[
 \chi_{\rm top}(X_s)=(\deg h)\chi_{\rm top}(Y_t),\qquad
 \chi_{\rm top}(D_s)=-200,\quad \chi_{\rm top}(W_s)=200.
\]
Opposite types are excluded by the signs, and equal types force degree one, hence an isomorphism. In particular a dominant morphism from a product to itself is an automorphism. For the fixed models in Theorem~\ref{C} the exact existence test is therefore
$d_t(X)\ge d_t(Y)$ and $b_t(X)\ge b_t(Y)$ at every label, including zero. Sufficiency uses the indicated projections, and necessity follows from the single-factor isomorphism classification proved next.

\section{Derived and stable birational classification}\label{sec:derived}

The quotient of the two families is visible in two different ways. On the kernel of the Tate character, varying the symplectic trace changes both types of threefold at the same rate, with distinct constant terms. At the Fermat label the same symplectic variation is unavailable. The grading by the difference of Hodge indices then separates the two remaining multiplicities. We first explain why an equivalence preserves precisely the two data used in this argument.

\begin{lem}\label{lem:trace}
For products $X,Y$ of the fixed models in Theorem~\ref{C},
suppose there is a $\C$-linear exact equivalence
$D^b(\operatorname{Coh}X)\simeq D^b(\operatorname{Coh}Y)$ or
a graded algebraic isomorphism as in Theorem~\ref{C}\textup{(ix)}.
For any coefficient prime, with $G$ and $m$ as above,
\[
 \begin{aligned}
 F_X(g)&=F_Y(g)&&\big(g\in G,\ m(g)=1\big),\\
 P_X(z)&=P_Y(z)&&\text{in }\Z[z,z^{-1}],\\
 P_Z(z)&=\sum_{p,q}h^{p,q}(Z)z^{p-q}&& (Z=X,Y).
 \end{aligned}
\]
The trace identity uses the alternating trace on total
cohomology of Lemma~\ref{lem:spread}.
\end{lem}
\begin{proof}\label{proof:loc11}\phantomsection\label{idx:st11}
By Orlov \cite[Theorem~2.18]{Orl} the equivalence and its inverse are Fourier--Mukai transforms. If $\mathcal P$ is a kernel on $X\times Y$, the rational algebraic class
\[
 v(\mathcal P)=\operatorname{ch}(\mathcal P)\sqrt{\operatorname{td}(X\times Y)}
\]
acts by cup product after pullback and then pushforward. All square roots are the binomial series with constant term one, finite in positive codimension. For an inverse kernel $\mathcal Q$ on $Y\times X$ write $p_{ij}$ and $p_i$ for projections of $X\times Y\times X$. The projection formula and flat base change for kernels give the composite kernel
\[
 \mathcal R=\mathbf Rp_{13*}
 \big(p_{12}^*\mathcal P\otimes^{\mathbf L}p_{23}^*\mathcal Q\big).
\]
Both kernels are perfect by smoothness, and both relevant squares of projections are cartesian with flat base change. The transform with kernel $\mathcal R$ sends $F$ to
\[
 \mathbf Rp_{3*}\big(p_1^*F\otimes^{\mathbf L}p_{12}^*\mathcal P
                           \otimes^{\mathbf L}p_{23}^*\mathcal Q\big),
\]
which one also obtains by pulling the first pushforward on $Y$ back to $Y\times X$ and applying the projection formula there. The relative tangent bundle of $p_{13}$ is $p_2^*T_Y$, so Grothendieck--Riemann--Roch for $p_{13}$ \cite[Chapter~15]{Ful} gives
\[
 \operatorname{ch}(\mathcal R)=
 p_{13*}\big(p_{12}^*\operatorname{ch}(\mathcal P)
 \,p_{23}^*\operatorname{ch}(\mathcal Q)\,p_2^*\operatorname{td}(Y)\big).
\]
Multiplying by $\sqrt{\operatorname{td}(X\times X)}$ and using the projection formula yields
\[
 v(\mathcal R)=p_{13*}\big(p_{12}^*v(\mathcal P)\,p_{23}^*v(\mathcal Q)\big).
\]
This is precisely composition of the cohomological maps by Fubini and the projection formula. In fact, on
$\alpha\in H^*(X,\Q)$ both composites are given by
\[
 (p_3)_*\!\left(p_1^*\alpha\cup
              p_{12}^*v(\mathcal P)\cup p_{23}^*v(\mathcal Q)\right).
\]
For the transform with kernel $\mathcal R$ this follows by
first pushing along $p_{13}$, and for the iterated transform
it follows by first integrating the first copy of $X$. The
classes $v(\mathcal P),v(\mathcal Q)$ have even total degree,
so these formulas introduce no graded permutation sign. For the diagonal $i\colon X\to X\times X$ the same theorem gives
\[
 v(i_*\mathcal O_X)
 =i_*\left(\operatorname{td}(X)\big/i^*\sqrt{\operatorname{td}(X\times X)}\right)
 =i_*1.
\]
Uniqueness in Orlov's theorem applies to the identity equivalence, so the composite kernel is the diagonal kernel, and similarly for the reverse composition. The transforms are inverse on total rational cohomology. Each component shifts degree by an even integer, with equal shifts of the two Hodge indices. Hence both parity and $p-q$ survive. On $\ker m$ the twists disappear by Lemma~\ref{lem:spread}, giving the alternating trace identity. The same componentwise reasoning applies directly to a graded isomorphism as in the statement.

In particular if $n=\dim X$, $v_c$ is the component of codimension $c$ of $v(\mathcal P)$, and $j=c-n$, the two grading conventions are
\[
 (v_c)_* H^{p,q}(X)\subset H^{p+j,q+j}(Y),\qquad
 (v_c)_*\colon H^i_{\rm \acute et}(X)\to
 H^{i+2j}_{\rm \acute et}(Y)(j).
\]
A twist by $j$ has character $m^{-j}$. Thus for $g\in\ker m$ the sums of these maps separately intertwine even cohomology and odd cohomology. Their inverses do also. Taking traces and subtracting gives the claimed equality. The formula does not require the transform to preserve $H^3$ on a product.

For a graded correspondence as in Theorem~\ref{C}\textup{(ix)},
all shifts $j$ vanish. The map is an isomorphism over the
coefficient field in each degree by comparison, so its inverse
as a linear map is automatically equivariant. Thus in this
case the trace identity actually holds on all of $G$. The
argument requires no choice of an algebraic representative
for the inverse before the classification is proved.
\label{idx:en11}\end{proof}

\begin{proof}[Proof of Theorem~\ref{C}]\label{proof:loc12}\phantomsection\label{idx:st12}
We first derive \textup{(i)} from either \textup{(v)} or
\textup{(ix)}. The two polynomial invariants in
Lemma~\ref{lem:trace} separate different parts of the problem.
The alternating trace detects each nonzero label, while the
Hodge grading detects multiplicities at zero. For any two
smooth projective varieties $U,V$, K\"unneth gives
\[
 \begin{aligned}
 F_{U\times V}(g)
 &=\sum_{i,j}(-1)^{i+j}
       \tr(g\mid H^i(U))\tr(g\mid H^j(V))
   =F_U(g)F_V(g),\\
 P_{U\times V}(z)
 &=\sum_{p,q,r,s}h^{p,q}(U)h^{r,s}(V)
                            z^{p+r-q-s}=P_U(z)P_V(z).
 \end{aligned}
\]
Here the first equality is used whenever the given group acts
on both realizations.

Suppose first that the trace and polynomial identities of Lemma~\ref{lem:trace} hold. On $\ker m$ write $v_t=\tr(\,\cdot\mid V_t)$ and $w_t=\tr(\,\cdot\mid M_t)$. The alternating traces for nonzero labels are
\[
 F_{W_t}=204-v_t,\qquad F_{D_t}=4-v_t-w_t .
\]
Fix a nonzero $t$ and restrict to its individual $\Sp(V_t)$ from Lemma~\ref{lem:groups}. Every other factor, including a Fermat factor, has constant alternating trace $200$ for a mirror and $-200$ for an original. The factors at $t$ give $204-v_t$ and $-196-v_t$. For example $\operatorname{diag}(a,1,a^{-1},1)$ in a symplectic basis gives $v_t=a+a^{-1}+2$, which takes infinitely many values. K\"unneth gives multiplicativity of the alternating trace. Consequently the trace on this subgroup is the value at $v_t$ of the polynomial
\[
 C_t(204-v_t)^{b_t}(-196-v_t)^{d_t},\qquad C_t\in\Z\setminus\{0\}.
\]
Equality on infinitely many values gives polynomial equality. Orders at $204$ and $-196$ recover $b_t$ and $d_t$ separately, with order zero permitted. Explicitly, writing $z$ for the trace coordinate and $Q_{X,t}$ for this polynomial, one obtains
\[
 \begin{aligned}
 C_t&=200^{\sum_{s\ne t} b_s(X)}(-200)^{\sum_{s\ne t}d_s(X)},\\
 \operatorname{ord}_{z=204} Q_{X,t}&=b_t(X),\qquad
 \operatorname{ord}_{z=-196} Q_{X,t}=d_t(X).
 \end{aligned}
\]
The difference between the two roots is $400$, nonzero in the characteristic-zero coefficient field, even if $\ell=2$ or $5$. Thus all nonzero multiplicities agree.

Cancel the corresponding nonzero Laurent polynomials in $P_X=P_Y$. The two remaining factor polynomials at zero are
\[
 P_{D_0}=4+101(z+z^{-1})+z^3+z^{-3},\qquad
 P_{W_0}=204+z+z^{-1}+z^3+z^{-3}.
\]
Let $P$ be the common Laurent polynomial after cancellation.
Each remaining factor has largest term $z^3$ and has zero
coefficient of $z^2$. If the number of remaining factors
is positive, lowering the largest exponent by two requires
replacing $z^3$ by $z$ in exactly one factor. Thus
\[
 \begin{aligned}
 r&=\tfrac13\deg_z P=d_0+b_0,\\
 A&=[z^{3r-2}]P=101d_0+b_0,\\
 d_0&=\frac{A-r}{100},\qquad
 b_0=\frac{101r-A}{100}.
 \end{aligned}
\]
If $P=1$ then $r=0$ and both multiplicities vanish. The
argument takes place in the integral domain $\Z[z,z^{-1}]$
and uses no cancellation in $\Kvar$. This proves the required implications from equivalence and from graded correspondences.

Stable birationality pairs birational factors by Corollary~\ref{cor:stable}. Birational smooth projective Calabi--Yau threefolds have equivalent derived categories by the consequence stated immediately after \cite[Theorem~1.1]{Bri}. Here one uses the smooth minimal threefold statement, without requiring terminal singularities of the full diagonal quotient. Applying the preceding argument to each pair gives equal types and labels. Alternatively, for nonzero labels Theorem~\ref{B} already gives the conclusion on birational factors of degree one.

Let $\mathrm{SB}$ denote the monoid of stable birational classes of irreducible smooth projective varieties. The map of \cite[Theorem~2.3 and Proposition~2.7]{LL} is
\[
 \Kvar/(\Lef)\xrightarrow{\sim}\Z[\mathrm{SB}],\quad
 [X]\longmapsto e_{\mathrm{sb}(X)}
\]
on smooth projective irreducible $X$. Every product here is smooth projective and irreducible. The symbols $e_\gamma$ for $\gamma\in\mathrm{SB}$ form an additive basis, including the class of a point. Thus equality of the images of two products is equivalent to stable birationality. This use of the quotient involves no cancellation of $\Lef$. Equality of classes implies equality modulo $\Lef$. An isomorphism is a piecewise isomorphism with one stratum, and a piecewise isomorphism gives equality of classes by additivity on locally closed partitions. Equal multiplicities give an isomorphism for the fixed models. Its graph
gives the correspondence in \textup{(ix)} and pullback by
its inverse gives the equivalence in \textup{(v)}. In the
other direction \textup{(iii)} implies \textup{(iv)} by
taking both stabilizing factors to be points, and the argument
above shows \textup{(iv)} implies \textup{(i)}. This accounts
for every direction of the equivalence. This proves the assertions for those models.

\smallskip
\noindent\emph{Independence of the chosen resolutions.}
Let $W'_t$ be any smooth projective crepant resolution of the same quotient. It is birational to $W_t$ with trivial canonical bundle by crepancy. Holomorphic forms on the two smooth projective varieties agree by rational pullback and its inverse, as in Section~\ref{sec:fact}. Thus both are Calabi--Yau threefolds. The theorem of Ivorra and Sebag \cite[Corollary~5.6(1)]{IS} over an algebraically closed field of characteristic zero applies in dimension three. It gives a piecewise isomorphism $W'_t\simeq_{\rm pw}W_t$ and therefore
\[
 [W'_t]=[W_t]\quad\text{in }\Kvar .
\]
Taking products of the finite locally closed partitions proves the same for any number of factors. We invoke the dimension bound before taking products, without a dimension bound on the resulting products.

Bridgeland's theorem gives an equivalence for these two resolutions. Exterior products of its kernel and the other kernels give equivalences on products. Indeed convolution with the exterior product of the inverses is the exterior product of the individual convolutions, by the derived K\"unneth formula for the proper projections over $\C$. For two factors,
using $\boxtimes$ for exterior product and $\star$ for
convolution, the identity is
\[
 (\mathcal Q_1\boxtimes\mathcal Q_2)\star
       (\mathcal P_1\boxtimes\mathcal P_2)
 \simeq(\mathcal Q_1\star\mathcal P_1)\boxtimes
       (\mathcal Q_2\star\mathcal P_2)
 \simeq\mathcal O_{\Delta_{X_1\times X_2}} .
\]
The other order gives the diagonal of $Y_1\times Y_2$,
and induction proves the assertion for any finite product. Birationality and stable birationality also pass through the change of models.

For the assertion on graded algebraic correspondences, $H^1$ and $H^5$ vanish on both models by the vanishing of holomorphic one-forms and duality. Hence the only odd group is $H^3$. Taking the codimension-three part of the Fourier--Mukai class in Lemma~\ref{lem:trace} gives an algebraic isomorphism on that group, since the only possible odd output is again in degree three. The dimension of $H^2$ is $h^{1,1}$ and is the same on the two sides, by the coefficient $2+2h^{1,1}$ of $z^0$ in the equal Laurent polynomials. In each even degree $2i$ both sides have algebraic rational bases by the divisor theorem and hard Lefschetz as in Section~\ref{sec:blocks}. For such bases $(a_j)$ on $W_t$ and $(b_j)$ on $W'_t$, take classes $a_j^\vee$ in degree $6-2i$ dual to $a_j$ under integration. These too are algebraic. The correspondence
\[
 \sum_j\pr_1^* a_j^\vee\cup\pr_2^* b_j
\]
maps $a_j$ to $b_j$ and kills all other degrees. Indeed the action on
$x\in H^k(W_t,\Q)$ is zero for $k\ne2i$, and for $k=2i$
it is
\[
     x\longmapsto\sum_j\left(\int_{W_t}x\cup a_j^\vee\right)b_j .
\]
All signs are positive because the classes displayed in
the correspondence have even degree.
The codimension-three Fourier--Mukai class can be restricted to degree three by precomposing with the diagonal minus the four even projectors obtained by the same basis construction with $b_j=a_j$. Adding the four even isomorphisms now gives one graded algebraic isomorphism. The inverse is obtained by the same construction using the inverse kernel and reversed bases. Exterior products and K\"unneth treat all factors. This transports every asserted test except isomorphism to arbitrary choices of smooth projective crepant resolutions and finishes the proof.
\label{idx:en12}\end{proof}

In particular $D_s$ and $W_t$ are never birational for arbitrary smooth labels. Their Laurent polynomials differ independently of the parameters, and birationality would imply derived equivalence by \cite[Theorem~1.1 and its consequence]{Bri}. The equality in the full ring for different crepant models also lets us use any such models in all subsequent independence assertions.

\section{Polynomial relations and the affine line}\label{sec:ring}

For exponent vectors $\mathbf a,\mathbf b$ on $T\cup\{0\}$,
the image modulo $\Lef$ of the monomial $x^{\mathbf a}y^{\mathbf b}$
corresponds under \cite{LL} to the basis vector of
\[
             \prod_t D_t^{a_t}\times W_t^{b_t}.
\]
By Theorem~\ref{C} different exponent pairs yield different
stable birational classes. In the free abelian group on those
classes, a finite linear combination of distinct basis vectors
vanishes only if every coefficient vanishes. This proves the
first assertion of Theorem~\ref{D}, including the constant
monomial. The remainder works on $G$ with $T$ as in that theorem. The traces on all of $G$ are
\begin{align}
 F_{D_t}&=1+m+m^2+m^3-v_t-w_t,\label{eq:fd}\\
 F_{W_t}&=1+101m+101m^2+m^3-v_t.\label{eq:fw}
\end{align}
Here the algebraic even classes become copies of Tate representations on the connected group. In fact one may choose a finite algebraic basis of cycles after a finitely generated extension and apply Lemma~\ref{lem:spread}.

\begin{lem}\label{lem:fibres}
Assume Hypothesis~\ref{hyp:sep} for $T$. Fix $I,J\subseteq T$
and set $S=I\cap J$. If
\[
 \overline{\{(m(g),(w_t(g))_{t\in S}):g\in G\}}
                    =\mathbb A^{1+|S|}_{\overline\Q_\ell},
\]
where the bar denotes Zariski closure, then the trace map
\[
 g\longmapsto\big(m(g),(F_{D_t}(g))_{t\in I},(F_{W_t}(g))_{t\in J}\big)
\]
has dense image in $\mathbb A^{1+|I|+|J|}_{\overline\Q_\ell}$.
Consequently $\rho_{I,J}$ of Theorem~\ref{D} is injective.
\end{lem}
\begin{proof}\label{proof:loc13}\phantomsection\label{idx:st13}
By Lemma~\ref{lem:spread} any proposed polynomial relation vanishes on the traces. Multiply $g\in G$ on the right by independent $s_t\in\Sp(V_t)$ as in Lemma~\ref{lem:groups}. The values $m,w_t$ stay fixed. Each $\tr(g|_{V_t}s_t)$ is nonconstant in its own variable. Indeed a constant would be zero by $s_t\mapsto-s_t$, and the linear span of $\Sp(V_t)$ is the full endomorphism algebra. Indeed this span is closed under multiplication and contains $u\otimes\phi_u$, where $\phi_u(v)=\langle u,v\rangle$, by subtracting the identity from a symplectic transvection. In our sign
convention the transvection is $T_u(x)=x+\langle u,x\rangle u$.
The two mixed terms in $\langle T_ux,T_uy\rangle$ cancel,
and the quadratic term vanishes because $\langle u,u\rangle=0$.
Consequently
\[
 T_u-1=u\otimes\phi_u,\qquad
 (T_u-1)(T_v-1)=\langle u,v\rangle\,u\otimes\phi_v .
\] For fixed $u\ne0$ the vectors $v$ with $\langle u,v\rangle\ne0$ span the space, so all tensors $u\otimes\phi_v$ occur in the span. Nondegeneracy finishes the claim. In coordinates $\tr(AE_{ij})=A_{ji}$ for the matrix units $E_{ij}$. Vanishing on the span would therefore force $A=g|_{V_t}=0$, whereas $g$ acts by invertible matrices.

Thus the individual coordinates for unshared labels and one coordinate per shared label vary densely and independently. For the latter pairs the only remaining constraint at a fixed $g$ is
\[
 F_{W_t}-F_{D_t}=100m+100m^2+w_t.
\]
Replace the second coordinate of each pair by its difference from the first minus $100m+100m^2$. This polynomial coordinate change has a polynomial inverse. Indeed the inverse recovers $F_{W_t}$ by adding the recorded difference and $100m+100m^2$ to $F_{D_t}$. More explicitly, retain $U_t=F_{D_t}$ for $t\in I$ and $U_t=F_{W_t}$ for $t\in J\setminus I$, and put $Z_t=F_{W_t}-F_{D_t}-100m-100m^2$ for $t\in S$. In the new coordinates a proposed relation reads
\[
 \sum_\alpha A_\alpha\big(m,(Z_t)_{t\in S}\big)
    \prod_{t\in I\cup J} U_t^{\alpha_t}=0,
 \qquad Z_t=w_t .
\]
For fixed $g$ the coordinates $U_t$ range over a Cartesian
product of infinite subsets of the affine line while
$(m,(Z_t)_{t\in S})$ is fixed. This product is Zariski dense.
Indeed, as a polynomial in the last variable a vanishing
polynomial has infinitely many roots after any permitted
specialization of the others. Each coefficient vanishes on
the remaining product, so induction gives the result. Hence
\[
             A_\alpha\big(m(g),(w_t(g))_{t\in S}\big)=0
                          \quad(g\in G,\ \text{all }\alpha).
\]
The assumed density forces each $A_\alpha$ to be zero. We
have proved dominance of the trace map over $\overline\Q_\ell$.
Since its coordinate change has a polynomial inverse and
$\Z$ injects into $\overline\Q_\ell$, Lemma~\ref{lem:spread}
gives the asserted injectivity over $\Z$.
\label{idx:en13}\end{proof}

\begin{lem}\label{lem:onew}
For any smooth complex label $t\ne0$ and any prime $\ell$, let
$G_t$ be the connected algebraic monodromy group on
$\Q_\ell(-1)\oplus M_t$ over a finitely generated field of
definition. Then
\[
 G_t\longrightarrow\mathbb A^2_{\overline\Q_\ell},\qquad
            g\longmapsto\big(m(g),\tr(g\mid M_t)\big)
\]
has Zariski dense image. The same holds on the connected group
for any finite list of labels containing $t$.
\end{lem}
\begin{proof}\label{proof:loc14}\phantomsection\label{idx:st14}
We first work over $\Q(\mu_5,t)$. Indeed every finitely
generated field containing this field has the same connected
image by Lemma~\ref{lem:spread}. For an arbitrary finitely generated field of
definition one may also pass to the common compositum of
these finitely generated fields. The projection $G\to G_t$ is surjective by the finite-index argument of Lemma~\ref{lem:spread}, so it suffices to prove that $(m,w_t)\colon G_t\to\mathbb A^2$ is dominant. If the image were not dense, there would be a nonzero polynomial
\[
 P(x,y)=\sum_jP_j(x)\,y^j\in\overline\Q_\ell[x,y]\qquad\text{with}\qquad P(m,w_t)=0\ \text{on }G_t .
\]

\smallskip\noindent\emph{Case 1. Algebraic $t$.} Work over a number field $K$ containing $\mu_5$ and $t$.
After finite extension the image lies in the connected
component of the joint group for $D_t,W_t$ and the Tate
line, since its group of components is finite. On this
component each $g$ acts on $H^{2i}$ by
$m(g)^i\,\mathrm{id}$. Indeed the
even-cycle descent in Lemma~\ref{lem:spread} proves the
scalar identity on the connected group without requiring
a number field of definition for the chosen Betti basis.
The image on the Tate line and $M_t$ therefore lies in $G_t$. Let $B\subset G_t$ be a maximal torus and $B_1=(\ker m|_B)^\circ$. The character $m|_B$ is nontrivial.
Indeed $m$ is surjective on $G_t$ because the cyclotomic
image is infinite, and any unipotent element maps to one.
Every semisimple element of the connected group is conjugate
into $B$, so $m(B)=m(G_t)$.

\smallskip\noindent\emph{Step 1. $w_t$ is constant on the cosets of $B_1$.} Let $b\in B$ with $P_j(m(b))\ne0$ for some $j$. This excludes finitely many values of $m(b)$. On the coset $bB_1$ the function $m$ is constant, so $w_t$ takes values among the finitely many roots of $P(m(b),y)$. Irreducibility of the coset forces the identity
\[
 w_t(bh)=w_t(b)\qquad(h\in B_1).
\]
For fixed $h$ this is an identity of regular functions on a dense open subset of $B$, hence on $B$.

\smallskip\noindent\emph{Step 2. Every weight is a rational power of $m$.} Write $w_t|_B=\sum_\chi n_\chi\chi$, the sum over the distinct weights of $B$ on $M_t$, with $n_\chi>0$. By Step~1,
\[
 0=w_t(bh)-w_t(b)=\sum_\chi n_\chi\big(\chi(h)-1\big)\chi(b)\qquad(b\in B,\ h\in B_1).
\]
Distinct characters are linearly independent, so $\chi(h)=1$ for all $h\in B_1$ and all weights $\chi$. To identify
the kernel on characters write $m=\eta^d$ with $d\ge1$
and $\eta$ primitive in the free abelian character lattice
$X^*(B)$. Completing $\eta$ to a basis identifies
$B\simeq\Gm^{\dim B}$ with $m(b)=b_1^d$. In these coordinates
\[
        B_1=\{b:b_1=1\},\qquad
        \ker\big(X^*(B)\to X^*(B_1)\big)=\Z\eta .
\]
It follows that the characters trivial on $B_1$ form the
saturation of $\Z m$ in the character lattice. Hence for each weight there are integers $a_\chi>0$ and $b_\chi$ with
\[
 \chi^{a_\chi}=m^{b_\chi} .
\]
Only the diagonalization on the torus is used here, so no semisimplicity of $M_t$ is needed.

\smallskip\noindent\emph{Step 3. A Frobenius element.} Apply Chebotarev to the identity
class in the Galois closure of $K/\Q$, removing $\ell$ and
the finitely many primes below places of bad reduction.
Choose one resulting rational prime $p$. It splits completely
in $K$, so the relevant weight calculation uses residue
cardinality $p$ itself. This choice is essential, since
$p^{3f/2}$ is rational for even residue degree $f$. Let $F\in G_t(\overline\Q_\ell)$ be a geometric Frobenius at a place of $K$ above $p$. Its semisimple part $F_{\rm ss}$ is conjugate to an element $b_0\in B$, and $m(b_0)=p$. By purity \cite[Th\'eor\`eme~1.6]{Del} every eigenvalue $\chi(b_0)$ of $F$ on $M_t$ is an algebraic number all of whose complex absolute values are $p^{3/2}$. Taking absolute values in $\chi(b_0)^{a_\chi}=p^{b_\chi}$ gives $2b_\chi=3a_\chi$, whence
\[
 (\chi^2m^{-3})^{a_\chi}=1,\qquad\text{so}\qquad\chi^2=m^3,
\]
because the character lattice is torsion-free. For two weights $\chi,\chi'$ this gives $(\chi/\chi')^2=1$, so $\chi=\chi'$. Thus $B$ has a single weight $\chi_0$ on $M_t$, of multiplicity $200$, and
\[
 w_t(F)=w_t(F_{\rm ss})=200\,\chi_0(b_0),\qquad\chi_0(b_0)^2=p^3 ,
\]
that is, $w_t(F)=\pm200\,p^{3/2}\notin\Q$.

\smallskip\noindent\emph{Step 4. The trace is an integer.} By the choice of $K$ the element $F$ acts on $H^{2i}$ by $p^i$. The residue field at the chosen place is $\F_p$, and the Lefschetz trace formula for the smooth proper reductions gives
\[
 \#D_t(\F_p)=1+p+p^2+p^3-\tr(F\mid S_t)-w_t(F),\qquad
 \#W_t(\F_p)=1+101p+101p^2+p^3-\tr(F\mid V_t).
\]
The isomorphism $q_t^*\colon V_t\simeq S_t$ of Lemma~\ref{lem:index} is Galois equivariant, so the two rank-four traces agree and
\[
 w_t(F)=\#W_t(\F_p)-\#D_t(\F_p)-100(p+p^2)\in\Z .
\]
This contradicts Step~3 and proves the lemma for algebraic $t$.

\smallskip\noindent\emph{Case 2. Transcendental $t$.} Here $G_t$ is defined over a finite extension of $\Q(\mu_5,t)$. Let $\Gamma\subset\ker m$ be the connected geometric monodromy group of the pencil acting on $M_t$. On the character space $M_{t,\chi}$ of $H$ indexed by the tuple $(0,0,0,1,4)$ its image is $\mathrm{SL}_2$. Indeed, in \cite[Lemmas~10.1 and~10.3(2)]{Katz} take $n=d=5$, $W=(1,1,1,1,1)$ and this representative. Its unique repeated residue occurs $3=2+1$ times, its negative is a permutation of it, and $n-2=3$ is odd, so the geometric group of that space is $\Sp_2=\mathrm{SL}_2$. In particular
some element has a semisimple part whose image on that plane
has eigenvalues $u,u^{-1}$ with $u\ne1$, by lifting a
diagonal element and using compatibility of the Jordan
decomposition with homomorphisms. A maximal torus containing
this semisimple part therefore has a nontrivial weight on
$M_t$. Since maximal tori of the connected group are conjugate,
the same holds for any maximal torus.
On a maximal torus of $\Gamma$ the function $w_t$ is a sum of characters with positive multiplicities, at least one of which is nontrivial. Hence $w_t$ is not constant on $\Gamma$. Choose $\gamma_1,\gamma_2\in\Gamma$ with $w_t(\gamma_1)\ne w_t(\gamma_2)$ and put
\[
 \Omega=\{g\in G_t:\ w_t(g\gamma_1)\ne w_t(g\gamma_2)\},
\]
a nonempty open, hence dense, subset of $G_t$. For $g\in\Omega$ the function $\gamma\mapsto w_t(g\gamma)$ is a nonconstant regular function on the irreducible variety $\Gamma$, so it takes infinitely many values, while $m(g\gamma)=m(g)$. The restriction of $m$ to $\Omega$ is dominant. For a nonzero $P$ as above choose $g\in\Omega$ with $P_j(m(g))\ne0$ for some $j$. Then $P(m(g),y)$ has infinitely many roots, a contradiction.
\label{idx:en14}\end{proof}

\begin{proof}[Trace assertions of Theorem~\ref{D}]\label{proof:loc15}\phantomsection\label{idx:st15}
The assertion modulo $\Lef$ was proved at the beginning of
this section. The conditional trace criterion is
Lemma~\ref{lem:fibres}. To verify its hypothesis in
\textup{(a)}, if $S=\varnothing$ use the nonconstant Tate
character, and if $S=\{s\}$ apply Lemma~\ref{lem:onew} at
$s$. We now prove \textup{(b)}.

\smallskip
\noindent\emph{Step 1. Independent geometric actions.}
Put $S_v=S\cap T_v$, $S_c=S\cap T_c$ and
$y=(m,(w_s)_{s\in S_c})$. The image of $y$ is dense by
\textup{(a)}. For every $t\in S_v$ take the connected
geometric group $K_t$ of the $t$th coordinate of the
product of pencils. The geometric inclusions in Step~6 of
Lemma~\ref{lem:groups} allow us to view $K_t$ inside $G$
acting trivially on all constants and all other coordinates.
Finite extensions of the ground field preserve these
connected groups. In particular the groups commute. By the
transcendental case of Lemma~\ref{lem:onew} choose
$k_t,k'_t\in K_t$ with $w_t(k_t)\ne w_t(k'_t)$.

\smallskip
\noindent\emph{Step 2. Simultaneous variation.}
The common open set
\[
 \Omega=\bigcap_{t\in S_v}
          \{g\in G:w_t(g k_t)\ne w_t(g k'_t)\}
\]
contains the identity, hence is dense in the connected
algebraic group $G$. For $g\in\Omega$ and $h_t\in K_t$,
\[
 \begin{aligned}
 y\left(g\prod_{t\in S_v}h_t\right)&=y(g),\\
 w_s\left(g\prod_{t\in S_v}h_t\right)&=w_s(gh_s)
                                     &&(s\in S_v).
 \end{aligned}
\]
Each entry on the second line varies through an infinite set as $h_s$
varies, since the function is nonconstant on an irreducible
variety. Thus over $y(g)$ the arguments of the moving traces
fill a dense subset of the entire affine fibre.

\smallskip
\noindent\emph{Step 3. Polynomial identities.}
For any relation
$\sum_\beta c_\beta(y)\prod_{t\in S_v}w_t^{\beta_t}=0$,
the preceding fibre calculation gives
$c_\beta(y(g))=0$ for every $g\in\Omega$. These regular
functions vanish on all of $G$, hence $c_\beta=0$ by
dominance of $y$. This proves joint density, and
Lemma~\ref{lem:fibres} finishes the proof. The same argument
works with any dominant list of constant coordinates fixed
by all the $K_t$.
\label{idx:en15}\end{proof}

\section{Many shared rational labels}\label{sec:shared}

We give the surface inputs precisely, to distinguish their role from the symplectic hypothesis. For a nonzero smooth rational $t$, put $s=t^5$. For $v=3,4$ let $C_{v,t}$ be the smooth projective model of
\[
 y^5=x^2(1-x)^v(1-x/s)^{5-v},\qquad
 \iota_v(x,y)=\left(s/x,-t^{v+2}\frac{(1-x)(1-x/s)}{xy}\right),
\]
and put $P_{v,t}=\operatorname{Jac}(C_{v,t}/\langle\iota_v\rangle)$. We first check the quotient construction, since the factors of two in the point count depend on it. Write $f_v(x)$ for the polynomial on the right and set
\[
 b_v(x)=-t^{v+2}(1-x)(1-x/s)/x.
\]
A direct multiplication gives
\[
 f_v(x)f_v(s/x)=-s^{v+2}(1-x)^5(1-x/s)^5/x^5=b_v(x)^5,
 \qquad b_v(s/x)=b_v(x).
\]
Thus $(x,y)\mapsto(s/x,b_v(x)/y)$ is an involution of the function field and hence of the smooth projective curve. The orders of $f_v$ at $0,1,s,\infty$ are $2,v,5-v,-7$. None is divisible by five and these four points are distinct. The cover is connected, since $f_v$ is not a fifth power, and totally ramified at precisely these four points. Riemann--Hurwitz gives $2g-2=-10+4\cdot4=6$. The only possible fixed sheets lie over $x^2=s$, where neither root is a branch point. On each fibre the map acts on the exponents of the five sheets by $i\mapsto a-i$ modulo five, with a unique fixed point. For the quotient genus $g'$ we obtain $6=2(2g'-2)+2$, hence $g'=2$. In particular
we have a double cover
\[
 \pi_{v,t}:C_{v,t}\to B_{v,t}=C_{v,t}/\langle\iota_v\rangle,
 \qquad (g(C_{v,t}),g(B_{v,t}))=(4,2).
\]
Here the quotient and the degree-five map to the projective
line use different group actions.

For $d\colon y\mapsto\zeta_5 y$ we have $\iota_v d\iota_v=d^{-1}$. There are no $d$-invariants in $H^1$ because the quotient is a projective line. Thus $d^*-(d^{-1})^*$ is invertible, as all its eigenvalues are differences $\zeta_5^a-\zeta_5^{-a}$ with $a\ne0$. It anticommutes with $\iota_v^*$, so identifies its plus and minus spaces over any field of definition containing $\mu_5$. Pullback and the trace identities for a degree two quotient identify the plus space with $H^1(P_{v,t})$. Writing
$\pi=\pi_{v,t}$ and $U=d^*-(d^{-1})^*$, the identities are
\[
 \pi_*\pi^*=2,\qquad \pi^*\pi_*=1+\iota_v^*,\qquad
 \iota_v^*U=-U\iota_v^*.
\]
The first two follow from the two generic sheets of $\pi$,
or from the identities on pullback and norm of divisors.
Thus $(x,y)\mapsto\pi^*x+U\pi^*y$ is an isomorphism from
two copies of $H^1(B_{v,t})$ onto $H^1(C_{v,t})$. It commutes
with Galois over the field containing the deck transformations. In particular the full $H^1$ consists of two isomorphic copies there. The operator $d^*+(d^{-1})^*$ commutes with the involution and comes from a rational endomorphism of the quotient Jacobian by composing pullback, this sum and half the norm. Its eigenvalues satisfy $z^2+z-1=0$. This polynomial is irreducible over $\Q$, and the operator realizes an action of $E=\Q(\sqrt5)$.

\subsection*{The trace input}
Write $u_{v,t}=\tr(\,\cdot\mid H^1(P_{v,t}))$. We may enlarge the joint representation defining $G$ by these first cohomologies. This gives a connected group projecting onto the former group, and density can be tested on the enlarged group. On it one has
\begin{equation}\label{eq:surface}
 w_t=m\big(20u_{3,t}+30u_{4,t}\big).
\end{equation}
The prefactor $m$ records a twist by $-1$. The coefficients have two origins. The point count contributes multiplicities $10$ and $15$, while passage from the genus-four covers to their quotients doubles both multiplicities. The following argument takes place entirely in the ring of regular class functions.

At good primes over a number field containing $\mu_5$ omit the finitely many primes with residue characteristic $5,\ell$ or $s$ reducing to $0,1,\infty$. The residue cardinality $q$ is $1$ modulo $5$. For $Y_t=D_t/H$, the point-count formula of Goutet \cite[\S4.4 and Example~6.1]{Gou} gives
\begin{align*}
 \#D_t(\F_q)-\#Y_t(\F_q)
 &=10q\big(\#C_{3,t}(\F_q)-q-1\big)\\
 &\quad+15q\big(\#C_{4,t}(\F_q)-q-1\big).
\end{align*}
Here Goutet's two affine equations have exponents $(2,3,2)$ and $(2,4,1)$ and parameter $1/t^5$. The substitution is valid over the indicated residue field. Each indicated affine curve gains exactly one rational point at infinity on normalization and each finite branch point has one rational lift. Indeed there is only one geometric point over each such point by total ramification, hence it is fixed by Frobenius. Away from the branch locus the affine model is already smooth. Thus the correction to the affine count minus $q$ is the projective count minus $q+1$. The quotient has the invariant rational cohomology of $D_t$ by finite direct image and exact averaging. On geometric stalks this takes invariants of a permutation module on a single orbit. As all the even cohomology is invariant, the left side is minus the Frobenius trace on $M_t$. The parentheses are minus the traces on the first cohomology of the curves. In particular,
if $F$ is geometric Frobenius at the indicated place,
\[
 \begin{aligned}
 -w_t(F)
    &=10q\big(-2u_{3,t}(F)\big)
                  +15q\big(-2u_{4,t}(F)\big),\\
 \tr(F\mid M_t(1))&=q^{-1}w_t(F)
                         =20u_{3,t}(F)+30u_{4,t}(F).
 \end{aligned}
\] Thus $m(\mathrm{Frob}_q)=q$ gives \eqref{eq:surface} on geometric Frobenius elements. Chebotarev gives density of Frobenius conjugacy classes outside the omitted finite set in the Galois group. Both sides are continuous class functions, so agree on the Galois image and hence by regularity on the connected algebraic group. This remains true after adjoining other labels by projection. This argument requires equality of characters only.

\subsection*{The Jacobians forced by a reverse map}
We now complete Theorem~\ref{B}. An equality of traces by itself does not furnish a Hodge isomorphism. A reverse map would supply the additional geometric input needed to use \eqref{eq:surface} in the category of abelian varieties.

Let $J=\prod_i\operatorname{Jac}(C_i)$ for the centres of the resolution, with the convention that a zero-dimensional Jacobian may be omitted. The projector $TR$ just constructed, twisted by one, acts on $H^1(J,\Q)$ under the usual identification with the sum of the first cohomologies of the curves. This identification comes from Abel maps after choices of base points. On a complex curve the Abel map induces an isomorphism on $H_1$ because the lattice of its Jacobian is the period lattice of those very cycles. In particular $TR$ defines a rational Hodge idempotent on $H^1(J,\Q)$ of rank $200$.

We spell out why it is realized by an abelian subvariety. Dualize the idempotent to rational homology. Its real extension commutes with the complex structure since it preserves the Hodge decomposition. Multiplication by a positive integer $b$ sends the integral period lattice into itself, so the scaled linear transformation descends to a holomorphic group endomorphism of $J$. Its graph is a closed analytic subset of a projective variety and is algebraic by Chow's theorem. Applying the same construction to the complementary projector, with the same $b$, gives two images $B_*,B'$ in $J$. Their tangent spaces are complementary and their sum is $J$ because the sum of the endomorphisms is multiplication by $b$. Thus addition is an isogeny, $\dim B_*=100$, and the pullback projector on $H^1$ has image identified with $H^1(B_*,\Q)$ by restriction. Indeed in the rational decomposition given by this isogeny it acts as identity on the first summand and zero on the second.

Descend the resolution, all curves, base points, projectors, images and isogenies to one finitely generated field $F\subset\C$ containing $\Q(\mu_5)$. Enlarge its algebraic constants to include the field used for \eqref{eq:surface}. Comparison for algebraic maps transfers the cohomological identities above, so on $\Gal(\overline F/F)$ we have
\[
 H^1_{\rm \acute et}(B_{*,\overline F},\Q_\ell)\simeq M_{t,\ell}(1),\qquad
 \tr(\,\cdot\mid M_{t,\ell}(1))=20u_{3,t}+30u_{4,t}.
\]
Here $M_{t,\ell}$ denotes the étale realization of $M_t$. The second equality follows on the whole Galois image by restriction of the Frobenius trace identity over the number field, as proved above. In particular no descent of the original rational map to a number field has been assumed. More explicitly
$T(1)$ and $R(1)$ identify $M_{t,\ell}(1)$ with the image
of the algebraic idempotent on $H^1_{\rm\acute et}(J)$.
The two images of rational homology idempotents constructed
above descend with the scaled endomorphisms and the addition
map. The identities after comparison therefore hold in the
category of representations of $\Gal(\overline F/F)$,
before passing to characters.

Put $A_t=P_{3,t}^{20}\times P_{4,t}^{30}$. The characteristic-zero theorem of Faltings \cite{Fal} in its finitely generated field form, as used in \cite[proof of Theorem~1.1 and Theorem~4.3]{Zar}, gives semisimplicity on $H^1$ and full faithfulness on Tate modules after tensoring homomorphisms with $\Q_\ell$. For the latter apply the endomorphism assertion to $A_t\times B_*$ and take its off-diagonal blocks. The displayed equality of traces gives
$H^1(B_*)\simeq H^1(A_t)$ over $\Q_\ell$. Indeed the algebra spanned by the joint action in the endomorphisms of the direct sum is finite dimensional and semisimple, since its faithful module is semisimple. Equality of traces on group elements extends by linearity to that algebra. On each central primitive idempotent it gives equality of the dimensions of the corresponding summands, hence of the multiplicities of the unique simple module for that simple algebra.

Dualizing to Tate modules, we obtain an invertible map in $\operatorname{Hom}_F(B_*,A_t)\otimes\Q_\ell$. In a finite rational basis the nonvanishing of its determinant persists for sufficiently close rational coefficients by $\ell$-adic continuity. Clearing denominators produces an actual homomorphism with invertible rational Tate map. Its image has full dimension because the Tate module of the image has rank twice the dimension of that image. The two dimensions agree, hence it is an isogeny. This proves the isogeny assertion of Theorem~\ref{B} and also identifies $M_t(1)$ with $H^1(A_t,\Q)$ as Hodge structures under the assumed existence of the reverse map.

Finally, a polarization splits an abelian subvariety up to isogeny by taking the connected kernel of the dual inclusion composed with the polarization. Iteration gives a product of simple factors. For any simple factor $S$ its multiplicity is the dimension of $\operatorname{Hom}^0(S,J)$ over the division algebra $\End^0(S)$, since nonzero homomorphisms between simple abelian varieties are isogenies. If both prescribed surfaces are simple, their required copies account for $100$ dimensions in even-dimensional simple factors, even when the surfaces are mutually isogenous. Each odd-dimensional centre Jacobian needs at least one odd-dimensional simple factor. These contributions add with multiplicity over the product, and all must come from $B'$. To write the
count explicitly, let $\mathcal A$ be the finite set of
simple isogeny classes of odd dimension in $J$, and write
$n_{i,U}$ for the multiplicity of $U$ in $\operatorname{Jac}(C_i)$.
Then
\[
 \sum_i g(C_i)-100=\dim B'
   \ \ge\ \sum_i\sum_{U\in\mathcal A} n_{i,U}\dim U
   \ \ge\ \sum_i{\bf1}_{\{g(C_i)\ {\rm odd}\}} .
\]
The last inequality holds for each $i$ separately by parity. This yields the asserted bound. In particular at total genus $100$ every centre has even genus under this simplicity condition.

\subsection*{Toric reduction at a rational label}

If two surfaces are geometrically isogenous, after a finite extension their semistable toric ranks must agree at every place. We can therefore disprove some isogenies by recording just the places of maximal toric rank. A second use of the same calculation will be to control the endomorphisms of the simple factors, even when a surface splits. All places in this paragraph lie away from $5$, and $t\in\Q\setminus\{0,1\}$. Write $\mathcal P_t=\{p\ne5:\operatorname{ord}_p(t)<0\}$. The sets of potentially totally toric reduction for $P_{3,t}$ and $P_{4,t}$ are respectively
\[
 \mathcal C_t\cup\mathcal P_t,\qquad \mathcal C_t .
\]
At every other place under consideration the corresponding surface has potentially good reduction.

Work with the degree-five cover, whose group has order prime to the residue characteristic even at $2$. The two copies of $H^1(P_{v,t})$ above come from an isogeny $\operatorname{Jac}(C_{v,t})\sim P_{v,t}^2$ after finite extension. Indeed use the pullback of the quotient Jacobian and its composite with $d^*-(d^{-1})^*$ on the Jacobian of the cover. Their rational homology images are complementary by the plus and minus calculation. The induced homomorphism from the product has full rank between varieties of equal dimension, hence is an isogeny.

The orders of the Kummer equation at $(0,1,s,\infty)$ modulo $5$ are $(2,v,5-v,3)$. After adjoining the fifth roots of unity, splitting the branch points and making a sufficiently ramified extension, use the normalization of the stable four-pointed line as in \cite[Theorem~3.4, Remark~3.5, Corollary~3.6 and Proposition~4.5]{BW}. The hypotheses apply because this is a cyclic cover of degree five with four distinct generic branch points and residue characteristic prime to five. The extension can be chosen to make the vertical orders of the equation divisible by five. Disjoint sections then give smooth reduction. If two sections collide, the stable marked line has two components and one node. For instance at $s\to0$ the two coordinates are $x$ and $x/s$. Translation at $1$ and inversion at infinity give the other two cases. On each component there are two separated branch sections, so the component cover is connected. The order at its node is minus the sum of the orders at those two marks modulo five, since a rational function has divisor of degree zero. In particular
the three possible pairs of colliding sections have sums
\[
 \begin{array}{c|c|c}
 \text{limit of }s&\text{colliding marks}&
                 \text{sum of exponents modulo }5\\ \hline
 0&(0,s)&2+(5-v)=7-v\\
 1&(1,s)&v+(5-v)=5\\
 \infty&(s,\infty)&(5-v)+3=8-v .
 \end{array}
\]
Both components see opposite residues at the node. Thus
they agree on whether or not the node is ramified.

In a strictly henselian chart $ab=\pi^m$ the cover near the node is given, modulo fifth powers, by $Y^5=a^e$, with $e$ the collision sum up to sign. Indeed the two colliding factors after translation are $a$ and $a-\pi^m=a(1-b)$ up to units. Units admit fifth roots and the vertical power is removable. If $e=0$ modulo five the normalization has five nodes over this node. Otherwise it has one, as replacing the generator by a suitable power times an integral power of $a$ gives $A^5=a$ in the function field. After making $5\mid m$ put $B=\pi^{m/5}/A$. The resulting finite birational chart $AB=\pi^{m/5}$ with $B^5=b$ is normal by the hypersurface criterion and regularity in codimension one. Resolving thickness only subdivides graph edges.

With two vertices and $k$ edges the toric rank of the Jacobian is $k-1$. Indeed the normalization sequence gives one gluing parameter in $\Gm$ per node, modulo the two component scalars with their diagonal kernel. The multidegree-zero Picard group gives the identity component of the N\'eron model on a regular semistable model \cite[\S\S9.2 and 9.5]{BLR}. Thus $k=5$ gives toric rank four and $k=1$ gives rank zero. Isogenies preserve the ranks, since a quasi-inverse extends after clearing denominators and induces an inverse up to multiplication on the torus. Products add ranks. Passing to $P_{v,t}$ halves them. More precisely
let $\tau(B)$ denote the dimension of the torus in the
identity component of the semistable N\'eron model of $B$.
For the two-component reduction above, the exact sequence of
tori for the gluing parameters has the form
\[
 1\longrightarrow\Gm\longrightarrow\Gm^2
    \longrightarrow\Gm^k\longrightarrow
                    T_{\operatorname{Jac}(C_{v,t})}\longrightarrow1 .
\]
The first map is diagonal and the second sends the two scalars
to their ratio at each node. Hence
$2\tau(P_{v,t})=k-2+1=k-1$. The complete calculation at collisions is
\[
\begin{array}{c|c|cc}
 \text{limit of }s &\text{collision sum}&
 \text{toric rank of }P_{3,t}&\text{toric rank of }P_{4,t}\\ \hline
 0&7-v&0&0\\
 1&5&2&2\\
 \infty&8-v&2&0
\end{array}
\]
after semistable extension. In particular distinct sets of these places exclude geometric isogeny.

In fact $\mathcal C_t\ne\varnothing$ for \emph{every} such rational label. Write $t=a/b$ in lowest terms with $b>0$ and put
\[
 R=\frac{a^5-b^5}{a-b}=a^4+a^3b+a^2b^2+ab^3+b^4 .
\]
No prime dividing $R$ divides $b$. Modulo five we have $R\equiv(a-b)^4$. If $5\mid a-b$, expansion at $a=b$ gives $R\equiv5b^4\bmod25$, so $\operatorname{ord}_5R=1$. A prime factor away from five therefore exists whenever $R>5$. This is immediate for $a>0$ with $a\ne b$. For $a<0$ put $m_0=\max(|a|,b)$. Then
\[
 R=(|a|^5+b^5)/(|a|+b)\ \ge\ m_0^4/2 .
\]
This exceeds five for $m_0\ge2$. The remaining case $t=-1$ has $2\in\mathcal C_t$, directly from $t^5-1=-2$.

\subsection*{Simple factors of the surfaces}
Each geometric isogeny class occurring at these labels is of one of the two forms
\[
 \begin{array}{c|c|c}
 B&\text{simple factor }A_B&\End^0(A_B)\\\hline
 \text{simple surface}&B&E\\
 \text{elliptic square up to isogeny}&A_B&\Q .
 \end{array}
\]
Here endomorphisms are geometric. Indeed let $i\colon F\hookrightarrow B$ be an elliptic subvariety of a nonsimple surface and $\lambda$ a polarization. The map $i^\vee\lambda i\colon F\to F^\vee$ is an isogeny since it is the polarization of the restricted ample line bundle. The connected kernel $F'$ of $i^\vee\lambda$ is elliptic and meets $F$ in a finite group, so addition gives an isogeny $F\times F'\to B$. Nonisogenous elliptic factors would give a product of two endomorphism algebras, each $\Q$ or an imaginary quadratic field. The unital action of $E$ cannot project to either. One way to see the latter list is to let the elliptic endomorphisms act by complex scalar multiplication on the universal cover. Their rational algebra has dimension dividing the rational homology dimension two. A real scalar preserving the rational lattice has to be rational by writing it in a real basis of the lattice.

Choose a contact prime and pass to a finite extension defining all the endomorphisms of the simple factor and giving semistable reduction. The factor is totally toric there by the rank calculation. Its rational endomorphism division algebra acts on the rational cocharacter space of the special torus, by extension of homomorphisms to N\'eron models \cite[\S1.2]{BLR}. The action is unital, hence faithful. In fact the
kernel is a two-sided ideal of the division algebra
$D=\End^0(A_B)$, and the unit induces the identity on the
nonzero torus. If $V$ is its rational cocharacter space,
\[
       \dim_\Q V=(\dim_D V)\,\dim_\Q D=\dim A_B
\]
by total toric reduction. This equality excludes any larger
division algebra in either of the two dimensions under
consideration. The dimension of that space over $\Q$ is the dimension of the simple factor, and is divisible by the rational dimension of its division algebra. In dimension two the action of $E$ forces equality with $E$, and in dimension one the algebra must be $\Q$. This proves the list. In particular two distinct surface isogeny classes have nonisogenous simple factors, even if a surface is a square.

\subsection*{A concrete test for the parity restriction}
The simplicity condition in Theorem~\ref{B} holds if $\operatorname{ord}_p(t)>0$ for some prime $p\equiv1\bmod 5$. For example it holds at every nonzero integral multiple of eleven. We explain why the collision at zero, where the toric rank vanishes, gives useful information here.

At $s\to0$ the node is ramified for both covers by the table above. Each of the two component covers has three fully ramified points, the two marks and the node. Riemann--Hurwitz gives $2g-2=-10+12=2$. The graph is a tree, so the reduction of the Jacobian of the cover after extension is the product of the two genus-two Jacobians. On each component the deck transformation has order five and no invariant first cohomology since the quotient is rational. Thus its action on the Jacobian satisfies the cyclotomic polynomial $\Phi_5$, by the norm relation for the quotient. Indeed for
the quotient map $\nu$ and a deck generator $\delta$ the
endomorphism on the Jacobian is
\[
       1+\delta+\delta^2+\delta^3+\delta^4
                =\nu^*\nu_*=0,
\]
since $\operatorname{Jac}(\PP^1)=0$. Evaluation at $\delta$
therefore defines a unital homomorphism from
$\Q[x]/(\Phi_5)$ into the endomorphism algebra. The source
is a field, so the homomorphism is injective. This gives an embedding of $K=\Q(\zeta_5)$ into its geometric rational endomorphism algebra.

A decomposition up to isogeny into two nonisogenous elliptic curves is impossible. Projection would embed $K$ into each elliptic endomorphism algebra. By Deuring's classification \cite{Deu} over an algebraic closure of a finite field the latter is an imaginary quadratic field or a quaternion division algebra ramified at $p$ and infinity. A degree-four field cannot embed into the latter since equality of dimensions would force commutativity. In the case of a square of an ordinary elliptic curve with endomorphism field $I$, the inclusion $K\subset M_2(I)$ would extend to $K\otimes_\Q I\to M_2(I)$ by the central action of $I$. The source is a field since $K$ has a unique quadratic subfield and it is real. Injectivity and equality of dimensions over $I$ again contradict noncommutativity. For a supersingular square the local algebra at $p$ is $M_2(D)$ for a quaternion division algebra $D/\Q_p$. The splitting $K\otimes\Q_p=\Q_p^4$ would give four nonzero pairwise orthogonal idempotents with sum one, hence four nonzero summands of the two-dimensional right $D$-space $D^2$. This too is impossible.

It follows that both component Jacobians are geometrically simple. If $P_{v,t}$ had an elliptic factor, so would the Jacobian of the degree-five cover by its isogeny to $P_{v,t}^2$. After finite extension a rational projector to this factor extends, after clearing denominators, on the good reduction model by the N\'eron mapping property. Smooth proper base change at a coefficient prime different from $p$ preserves the rank two of the projector on first cohomology. Its special-fibre image would therefore be elliptic. No elliptic curve can be a subvariety of a product of simple surfaces, since one projection would be nonzero. This proves the test.

\subsection*{Projection to the shared surfaces}
Let $R$ be any finite set of smooth nonzero rational labels.
In the application to Theorem~\ref{D} and
Corollary~\ref{E} we take $R=I\cap J\cap\Q$. Let $B_j$ represent the distinct geometric isogeny classes of surfaces, realizing the isogenies over a common finite extension. Write $A_j=A_{B_j}$, $E_j=\End^0(A_j)$, $n_j=2/\dim A_j$ and $k'=\sum_j [E_j:\Q]$. Thus $B_j\sim A_j^{n_j}$. Define
\[
 a_{tj}=20\,\mathbf1_{\{P_{3,t}\sim B_j\}}+
         30\,\mathbf1_{\{P_{4,t}\sim B_j\}},\qquad t\in R,
\]
where $\sim$ denotes geometric isogeny. We will show that full row rank of $(a_{tj})$ suffices.

Here the independent surface actions follow directly from Faltings. We give the argument to specify exactly which simplicity hypotheses matter. Work over a number field on which all the endomorphisms, isogenies and polarizations in question are defined. Replace it by a further finite extension making the joint algebraic image on the Tate line and the $H^1(A_j)$ connected. Both operations are possible since a finite basis of endomorphisms and the chosen isogenies descend to finite extensions and the component group is finite.

Put $k=\#\{B_j\}$ in this paragraph and let $R_B$ be this connected image over $\overline\Q_\ell$. Faltings's semisimplicity and endomorphism theorems for $\prod A_j$ \cite{Fal}, in the formulation of \cite[Theorem~3.1(i),(ii)]{LP}, imply semisimplicity on $\bigoplus_j H^1(A_j)$ and identify the commutant with
\[
 \left(\prod_{j=1}^k E_j\right)\otimes_\Q\overline\Q_\ell
 \simeq \overline\Q_\ell^{\,k'}.
\]
Indeed homomorphisms between distinct representatives are zero, since a nonzero map between simple factors would be an isogeny. Dualizing the Tate modules takes the opposite algebra, which here is commutative. The commutant is unchanged by Zariski closure, and extension of scalars commutes with the linear equations for the commutant. Semisimplicity persists over the algebraic closure in characteristic zero. Together with the Tate character this gives a faithful semisimple representation, so $R_B$ is reductive. For instance its connected unipotent radical fixes a nonzero vector in each irreducible summand and normality makes the fixed subspace the entire summand.

The Rosati involution acts trivially on $\Q$ and restricts to the identity on $E$ in the surface case. Its only alternative would send $\sqrt5$ to $-\sqrt5$, contradicting positivity since the resulting product would be $-5$. Equivalently, on the first homology of a complex fibre Rosati is adjoint for the positive metric supplied by the polarization, and a nonzero operator times its adjoint has positive trace. The primitive idempotents of each split $E_j$ therefore cut out orthogonal nondegenerate spaces. Each has dimension two, as the rational Betti space has dimension two over $E_j$. The commutant description shows that these $k'$ planes are irreducible and pairwise nonisomorphic as $R_B$-modules. A proper summand of a plane would give a nonscalar commuting projector on it, while an isomorphism between different planes would give an off-diagonal element in the commutant.

On every plane the multiplier is $m$, so the derived Lie algebra acts through $\mathfrak{sl}_2$. Its projection is onto. Otherwise it is solvable, since a proper subalgebra of $\mathfrak{sl}_2$ has dimension at most two. Adding the scalar action of the centre still gives a solvable Lie algebra, contradicting irreducibility by triangularization. Here Lie-invariant subspaces are group-invariant by connectedness. For each plane exactly one simple ideal maps onto its $\mathfrak{sl}_2$, since the ideals commute, and this map is an isomorphism. If two planes shared that ideal they would be isomorphic for the derived Lie algebra, by uniqueness of the irreducible two-dimensional representation of $\mathfrak{sl}_2$. The Lie centre acts by the same scalar on every plane, namely one half of the logarithmic derivative of $m$, because each plane has determinant $m$. Such an intertwiner would therefore commute with the full Lie algebra and hence the connected group, a contradiction. We conclude that the derived group induces the full product of the $k'$ special linear groups with trivial Tate character, by equality of Lie algebras in the product. Explicitly, for
$U_{j,\sigma}$ the plane belonging to an embedding
$\sigma:E_j\hookrightarrow\overline\Q_\ell$, the projected
derived algebra and group are respectively
\[
       \bigoplus_{j,\sigma}\mathfrak{sl}(U_{j,\sigma}),
          \qquad
       \prod_{j,\sigma}\mathrm{SL}(U_{j,\sigma}).
\]
For the group assertion its image is closed and its Lie
algebra is that of the whole connected target, so the two
algebraic groups have equal dimension and coincide. If $k=0$ only the Tate line is needed. This proof does not require a Mumford--Tate comparison for products.

Project the enlarged group to the Tate line and the $H^1(A_j)$ for \emph{shared rational labels only}. This projection gives the full connected group on these spaces by Lemma~\ref{lem:spread} applied to the extension of the constant field. In particular no separation is needed from a surface at a label outside $R$. Write $u_j=n_j\tr(\,\cdot\mid H^1(A_j))$ for the trace on $H^1(B_j)$. In this projection the functions
\[
 m,\ u_1,\ldots,u_k
\]
vary densely in $\mathbb A^{k+1}$. Indeed $m$ is nonconstant, and at a fixed group element we may right multiply on one plane per representative by an independent matrix in $\mathrm{SL}_2$. The element preserves each plane since the endomorphisms are defined over the finite extension. The trace on that plane varies nontrivially by the same span argument as in Lemma~\ref{lem:fibres}, with all remaining planes fixed. The factor $n_j$ is nonzero. Equation~\eqref{eq:surface} now gives the vector of shared rational traces as $m(a_{tj})(u_j)_j$. Since $m\ne0$, full row rank implies density together with $m$.

\begin{proof}[Proof of Corollary~\ref{E}]\label{proof:loc16}\phantomsection\label{idx:st16}
Set $A=(a_{tj})$ for the shared rational labels $R$.
For any fixed $m_0\in\overline\Q_\ell^\times$, the linear map
$u\mapsto m_0Au$ is surjective onto $\mathbb A^{|R|}$ if
$A$ has full row rank. In fact a right inverse $B$ of $A$
gives the preimage $m_0^{-1}Bw$ of each target $w$. Thus
\[
       (m,u)\longmapsto(m,mAu)
\]
is surjective on $\Gm\times\mathbb A^{|R|}$ as target, and
the dense input established above yields a dense output.
Here surjectivity refers to this map of coordinate spaces,
while only dominance is required of the trace morphism.

In case \textup{(i)} each row has entries $20,30$ with
supports disjoint from those of every other row. The minor
on the columns corresponding to the $P_{4,t}$ has determinant
$30^{|R|}$, so $A$ has full row rank. Variable shared labels can be added as in the proof of Theorem~\ref{D}, since the geometric groups of their individual coordinates act trivially on all these constant surfaces. Apply Lemma~\ref{lem:fibres}.

In case \textup{(ii)} the triangular minor in
Proposition~\ref{prop:graph} below has determinant
$30^{|R|-u}50^u$ after coarsening, where $u$ counts loops
in the coarser graph. Since coarsening cannot increase rank,
the original matrix again has full row rank. Under either sufficient condition, Lemma~\ref{lem:fermat} and the argument immediately following its proof include the Fermat classes. Neither of these later arguments uses this corollary.

For the claimed family it suffices to force an extra contact at each stage. Starting with no previous integers, at stage $j$ choose two distinct primes $q_j,r_j$ avoiding $2,3,5,11$ and every earlier nonzero $a_i^5-6^5$. Let $a_j$ be the least positive solution of
\[
 a_j\equiv1\pmod 6,\qquad a_j\equiv0\pmod{11},\qquad
 a_j\equiv6\pmod{q_jr_j},\qquad t_j=a_j/6 .
\]
The Chinese remainder theorem applies. Each label is smooth and nonzero and has a zero at $11$, since $6$ is a unit there and $a_j$ is a positive multiple of $11$. Indeed
$\gcd(a_j,6)=1$, hence $a_j\ne6$ and $t_j^5\ne1$. For
all $i<j$ the choice of the new primes gives
\[
 \{q_j,r_j\}\ \subset\
  \mathcal C_{t_j}\setminus
      \big(\mathcal C_{t_i}\cup\mathcal P_{t_i}\big),
 \qquad \mathcal P_{t_i}=\mathcal P_{t_j}=\{2,3\}.
\]
This proves distinctness of the parameters as well as the
required distinction between the toric sets. The new contacts distinguish both surfaces from all earlier ones, and the poles $2,3$ distinguish the two new surfaces from each other. The local test therefore applies to every finite sublist. The rational parameters constructed here meet both sufficient
conditions on every finite sublist.

To justify the application to a whole sequence, a polynomial
uses a finite set of indices $J_0$ and a finite set of additional
algebraically independent labels. The connected symplectic
projection on the former follows from the assumed arithmetic
input for $\{t_j:j\in J_0\}$, and adjoining the latter preserves
it by Lemma~\ref{lem:groups}. Thus each individual polynomial
is covered by the finite assertion.

The congruence at $11$ may be dropped for the trace argument.
It ensures separately that the simplicity test in
Theorem~\ref{B}\textup{(iv)} applies. To obtain existence without the arithmetic input, one may instead choose sufficiently large solutions of the congruences at each stage and impose the specialization test of Section~\ref{sec:hilbert} on $p(x)=x/6$ together with the preceding constant labels. This last choice need not be the least positive solution.
\label{idx:en16}\end{proof}

\subsection*{An exact criterion for the trace method}

There is a distinction between a coincidence in the two lists of surfaces and a dependence of trace functions. For example, two rows can share a single column without being proportional. Recording the two weights on each arrow gives an exact test and also explains which information may safely be forgotten when using only local data.
The combinatorics is a special case of Zaslavsky's representation of the matroid of a gain graph \cite[Theorem~2.1(a)]{Zas}. Dividing $30e_u+20e_v$ by $-30$ gives $-e_u+(-2/3)e_v$. The edge gain is thus $-2/3$ in that convention. We include the elementary kernel argument to make the treatment of loops and coincident isogeny classes explicit. The arithmetic content is the identification of the trace coordinates and the validity of the reduction to toric places.

\begin{prop}\label{prop:graph}
Fix a prime $\ell$ and a finite set $R\subseteq\Q\setminus\{0,1\}$.
For the connected group on these labels make a directed
multigraph with vertices the geometric isogeny classes of
the surfaces $P_{v,t}$, and with one arrow
$[P_{4,t}]_{\sim}\to[P_{3,t}]_{\sim}$ for each $t\in R$.
Let $A$ be the rational matrix whose row for $u\to v$ is
$30e_u+20e_v$. Without a separation assumption,
\[
 \operatorname{trdeg}_{\overline\Q_\ell}
       \overline\Q_\ell\big(m,(w_t)_{t\in R}\big)
                =1+\operatorname{rank}_{\Q}A .
\]
Thus the functions are algebraically independent if and only
if every connected component of the underlying undirected
multigraph is either a tree or has a unique cycle with
different numbers of forward and backward edges in one
traversal. A loop counts as a cycle of length one and parallel
edges can form a cycle of length two.

The same graph condition after identifying vertices with
identical sets of potentially totally toric places away from
five suffices for independence. In particular it suffices that
the sets $\mathcal C_t$ of Corollary~\ref{E} be pairwise distinct.
Under the hypotheses on $T,I,J$ of that corollary, with
$R=I\cap J\cap\Q$, full row rank of $A$ implies its conclusion
on $\rho_{I,J}$ including both Fermat classes.
\end{prop}
\begin{proof}\label{proof:loc17}\phantomsection\label{idx:st17}
\emph{Step 1. Reduction to a rank.}
Let $A=(a_{tj})$ be the incidence matrix of the graph, with one row
for each shared label $t$ and one column for each vertex. For an
arrow $u\to v$ with $u\ne v$ the row has entries $30$ at $u$ and $20$
at $v$, and for a loop at $u$ the single entry $50$. Density above
identifies the transcendence degree of $m,(w_t)_{t\in R}$ with
\[
 1+\operatorname{rank}(a_{tj}).
\]
Indeed a dependence of the rows gives a linear dependence of the
traces, and any independent set of rows gives dense trace
coordinates. To see the
upper bound as well, choose a maximal independent set $R_0$
of rows. For $t\notin R_0$ write $A_{t,\bullet}=\sum_{s\in R_0}c_{ts}A_{s,\bullet}$
with $c_{ts}\in\Q$. Equation~\eqref{eq:surface} gives
\[
                w_t=m A_{t,\bullet}u=\sum_{s\in R_0}c_{ts}w_s .
\]
The coordinates on $R_0$ together with $m$ are independent
by the preceding surjectivity argument. Thus they form a
transcendence basis even in the presence of loops. The functions are therefore algebraically independent
exactly when $A$ has full row rank. Different components give
disjoint diagonal blocks after permuting rows and columns, so the
condition is that every component has full row rank.

\emph{Step 2. The kernel on a connected component.}
Let the component have $n_0$ vertices and $n_1$ edges, and let $z$ be
a vector in the vertex variables with $Az=0$. Along each arrow
$u\to v$,
\[
 30z_u+20z_v=0,\qquad\text{that is}\qquad
 z_v=-\tfrac32\,z_u,\quad z_u=-\tfrac23\,z_v .
\]
Propagating from a root on a spanning tree gives one free parameter
and no others. Traversing an edge forward multiplies by $-3/2$ and
traversing it backward multiplies by $-2/3$. The value at each vertex
is therefore a nonzero scalar multiple of the root value, even when
only one vertex occurs. On a cycle with $f$ forward and $b$ backward
steps the parameter must be fixed by multiplication by
\[
 \left(-\tfrac32\right)^{f-b},
\]
which equals one exactly for $f=b$, in characteristic zero. Necessity
follows by transporting a nonzero root value around the cycle.
For sufficiency fix a spanning tree and choose any root value.
Each edge outside the tree determines a fundamental cycle
with the path between its two endpoints in the tree. Its
equation is satisfied by the transported values precisely
when the total multiplier is one or the root value is zero.
Thus balanced fundamental cycles impose no additional equation,
and a single unbalanced one forces every coordinate to vanish. Hence
\[
 \dim\ker A=\begin{cases}
  1&\text{if every cycle of the component has } f=b,\\
  0&\text{otherwise,}\end{cases}
 \qquad \operatorname{rank}A=n_0-\dim\ker A .
\]

\emph{Step 3. The three cases.}
A tree has $n_1=n_0-1$ and no cycle, so its row rank $n_0-1$ equals
its number of edges. If $n_1=n_0$ there is a unique cycle, and full
row rank $n_0$ is equivalent to $f\ne b$ on that cycle, exactly the
required imbalance. If $n_1>n_0$ the rank is at most $n_0<n_1$, which precludes
full row rank. In particular a loop contributes $50z_u=0$ and gives a
full-rank one-vertex component in isolation. For a double edge
between distinct vertices, equal orientations give a balanced
traversal and opposite orientations an unbalanced one.

\emph{Step 4. Coarser vertices.}
Assigning to each vertex its set of toric places is well defined by
isogeny invariance. Write $C$ for the zero-one matrix with
$C_{j,Q}=1$ if and only if the set of places of the vertex $B_j$ is
$Q$. Coarsening adds the columns of vertices with the same set and
replaces $A$ by $AC$, with
\[
 \operatorname{rank}(AC)\le\operatorname{rank}(A).
\]
Full row rank after this operation therefore suffices before it.
Failure of the coarsened test alone implies no failure of the
original rank condition.

\emph{Step 5. Distinct contact sets.}
The resulting arrows go from $\mathcal C_t$ to
$\mathcal C_t\cup\mathcal P_t$, where
$\mathcal P_t=\{p\ne5:\operatorname{ord}_p(t)<0\}$ as above. Suppose the $r$ initial sets
$\mathcal C_t$ are pairwise distinct. Select just the columns of
these sets and order both axes by increasing cardinality, breaking
ties identically. An off-diagonal nonzero entry in the row for
$\mathcal C_t$ must come from a terminal set strictly containing
$\mathcal C_t$, so its column occurs later. The square minor is upper
triangular. Its diagonal entry is $30$ for an ordinary arrow and $50$
for an arrow which becomes a loop after coarsening. If $u$ arrows
become loops, the minor has determinant
\[
 30^{\,r-u}\,50^{\,u}\ne0 .
\]
Thus a certificate of density need only use these finite sets. The
same argument using the terminal sets reverses triangularity if those
sets are pairwise distinct instead.

Under the hypotheses on the labels in Corollary~\ref{E} the
full-rank calculation supplies the constant coordinates for
Theorem~\ref{D}. The proof of that theorem adds the independent
variable labels, and the extension following
Lemma~\ref{lem:fermat} adds the two Fermat classes. No converse
from a linear dependence of the $w_t$ to a relation of classes
is used here.
\label{idx:en17}\end{proof}

For example, reversing the direction of one of two otherwise identical arrows between distinct vertices gives determinant of absolute value $|30^2-20^2|=500$. Two arrows in the same direction have identical rows. The latter case defeats this trace test but gives no polynomial identity in the Grothendieck ring.

\subsection*{The centre constraint at complex parameters}
The trace calculation at the start of this section is independent of the construction
of the two curve correspondences. Using that construction gives a
stronger range of parameters. For $t\ne0$ use the same equations
for $P_{v,t}$ over $\C$. For $t=0$ take $P_0$ to be the simple
surface of \cite[Corollary~11.2]{Series01}.

\begin{cor}[A required factor at every smooth label]\label{centres:all}
Let $t\in\C$ with $t^5\ne1$. Suppose there is a dominant rational
map $W_t\dashrightarrow D_t$ with resolution as in
Theorem~\ref{B}\textup{(iii)}. With $J=\prod_i\operatorname{Jac}(C_i)$
one has an isogeny decomposition over $\C$
\[
 J\sim B_t^{\rm req}\times B',\qquad
 B_t^{\rm req}=
 \begin{cases}
 P_{3,t}^{20}\times P_{4,t}^{30},&t\ne0,\\
 P_0^{50},&t=0 .
 \end{cases}
\]
For each simple isogeny class $U$ write $a_i(U)$ for its multiplicity
in the $i$th centre Jacobian. At $t=0$ one has
$\sum_i a_i(P_0)\ge50$. For $t\in\Q\setminus\{0,1,-1\}$ one has
\[
 \sum_i a_i(P_{3,t})\ge20,\qquad \sum_i a_i(P_{4,t})\ge30 .
\]
In both cases, with $\mathcal S$ the set of these required simple
classes, put $r_i=g(C_i)-2\sum_{U\in\mathcal S}a_i(U)$. Then
\[
       \sum_i g(C_i)\ \ge\ 100+\sum_i r_i
        \ \ge\ 100+\#\{i:g(C_i)\text{ odd}\}.
\]
At $t=-1$ the requirements are instead at least twenty copies of
$P_{3,-1}$ and sixty copies of an elliptic curve $E_-$ with
$P_{4,-1}\sim E_-^2$.
\end{cor}
\begin{proof}\label{pr:centres:all}
The identity $RT=1$ in the \hyperref[sec:cancel]{cancellation argument} makes $M_t(1)$
a rational Hodge summand of $H^1(J,\Q)$ without any monodromy
condition. At a nonzero label apply \cite[Theorem~A]{Series03}
over $\C$. Its curves, involutions and multiplicities are the
ones written above. At zero the Fermat computation in
\cite[proof of Corollary~11.2]{Series01} identifies
$M_0(1)$ with $H^1(P_0,\Q)^{\oplus50}$. Dualizing the summand
maps on homology and clearing the two denominators gives
homomorphisms with composite a nonzero multiplication map by
Riemann's theorem \cite[Theorem~6.8]{RiemannAV}. The connected
kernel of the surjection onto the prescribed factor therefore
gives the complement up to isogeny.

For the rational assertions use the individual calculation
\cite[Lemma~3.14 and Proposition~3.15]{Series03}, with the
same three-inertia argument as \cite[Proposition~12.6]{Series05}.
Away from $-1$ the two surfaces are simple and nonisogenous.
Thus the two multiplicities are counted separately. Each $r_i$
is the remaining dimension in its own simple decomposition. It
is nonnegative and has the parity of $g(C_i)$. Summing the
multiplicities proves both inequalities. At $-1$ one surface is
simple and the other is an elliptic square, giving $2\cdot30=60$
elliptic factors. They can contribute to odd genera, so the parity
argument is not asserted there.
\end{proof}
The symplectic projection in Hypothesis~\ref{hyp:sep} is still
needed in the nonzero case for the integral embedding and degree
restrictions in Theorem~\ref{B}. The isogeny constraint alone
does not produce a reverse map.

\section{Two constant classes at the Fermat fibre}\label{sec:fermat}

At $t=0$ the full diagonal symmetry breaks the middle cohomology into lines. The independent symplectic subgroups used at nonzero labels are unavailable. Instead we extract three independent functions on a torus using the Hodge--Tate weights of those lines and their Galois conjugates. We will keep the Tate coordinate throughout so that the result combines with the surface calculation.

To include both classes at zero, consider the connected algebraic monodromy group $T_0$ of $\Q_\ell(-1)\oplus H^3(D_0,\Q_\ell)$ over $\Q$, with scalars extended to $\overline\Q_\ell$. The finite extension adjoining $\mu_5$ does not alter it. Since the full diagonal group then commutes with the Galois action, Lemma~\ref{lem:characters} places $T_0$ in a diagonal torus. It is a connected closed subgroup of that torus, hence itself a torus. We use $v_0$ for the trace on the four constant-tuple lines, equivalently on $V_0$, and $w_0$ for the trace on the other lines.

\begin{lem}\label{lem:fermat}
For every prime $\ell$, including $\ell=5$, let $T_0$ be the
connected group on $\Q_\ell(-1)\oplus H^3(D_0,\Q_\ell)$ above.
Then the morphism
\[
 T_0\longrightarrow\mathbb A^3_{\overline\Q_\ell},\qquad
  g\longmapsto\big(m(g),\tr(g\mid S_0),\tr(g\mid M_0)\big)
\]
is dominant. Equivalently $m,v_0,w_0$ are algebraically
independent in $\overline\Q_\ell[T_0]$.
\end{lem}
\begin{proof}\label{proof:loc18}\phantomsection\label{idx:st18}
Fix a primitive fifth root and use the same root in the diagonal automorphisms and to write the eigencharacters. For each tuple $a$ of Lemma~\ref{lem:characters} let $\chi_a$ be its coordinate on the diagonal torus. Let $h_a$ be the Hodge--Tate weight of its line, in the convention that $\Q_\ell(-1)$ has weight one. We explain both the choice of weights and how they can be used for the algebraic group.

Take a finite number field extension containing the fifth roots over which the Galois image is in $T_0$, and fix a place above $\ell$. Work in the completion, enlarged to contain the coefficient field needed for the idempotents, and fix the embedding of that coefficient field into $\C_\ell$. By functorial smooth proper comparison \cite[Corollary~1.8]{Sch} we have
\[
 H^3_{\mathrm{\acute et}}(D_{0,\overline\Q},\Q_\ell)\otimes\C_\ell
 \simeq \bigoplus_{j=0}^3 H^{3-j}(D_0,\Omega^j)\otimes\C_\ell(-j),
\]
where coherent cohomology is over the local field. This uses proper comparison between the algebraic and analytic realizations. Apply the character projectors to this decomposition. Each projected left side is one-dimensional over $\C_\ell$, so exactly one $j=h_a$ occurs on the right. This argument uses a fixed embedding of coefficients even when $\ell$ does not split in the cyclotomic field. Duality into $\Q_\ell(-3)$ pairs opposite characters and gives $h_{-a}=3-h_a$. In this notation the projector is
\[
 e_a=|A|^{-1}\sum_{g\in A}\chi^{\rm fin}_a(g)^{-1}g^*,
\]
where $\chi^{\rm fin}_a$ is the finite character of $A$, distinct from the coordinate $\chi_a$ of the connected torus. All coefficients and all automorphisms in this formula are fixed by the chosen local Galois group. Thus after extension to $\C_\ell$ the projector commutes with the semilinear local action. For a tensor relation of projected lines the tensor product is taken over the common coefficient field and then extended via the fixed embedding. This is why the decomposition computes a labelled weight, even at $\ell=5$. The residue top form transforms by the product of the coordinate scalars. Thus one constant tuple has weight $3$ and its negative has weight $0$. More explicitly, let
$a_*=(1,1,1,1,1)$ in the convention that a pullback acts
on the residue form by the product of the scalars. The form
is the residue of
\[
 \frac{\displaystyle\sum_{i=0}^4(-1)^ix_i\,
     dx_0\wedge\cdots\wedge\widehat{dx_i}\wedge\cdots\wedge dx_4}
      {\displaystyle\sum_{i=0}^4x_i^5}.
\]
The numerator is multiplied by $\prod_i\zeta_i$ under
$x_i\mapsto\zeta_i x_i$, and the denominator is unchanged.
The space of top forms is one-dimensional, so no other
tuple can have weight three. Duality then excludes weight
zero on every tuple except $-a_*$. The other two constant tuples have weights $1$ and $2$, in some order. All nonconstant tuples have weight $1$ or $2$.

The assignments $m\mapsto 1$, $\chi_a\mapsto h_a$ define a cocharacter $\mu_0$ of $T_0$. Indeed a character $m^b\prod_a\chi_a^{b_a}$ trivial on $T_0$ restricts to the trivial local representation after the above finite extension. Additivity of Hodge--Tate weights on tensor products of lines and negation under duals \cite[\S2.4]{BC} therefore give
\[
 b+\sum_a b_a h_a=0.
\]
Consequently the one-parameter subgroup with these exponents satisfies every monomial equation of $T_0$. These equations cut out the torus, as follows by choosing an integral basis of the character lattice adapted to the saturated kernel of restriction to $T_0$.

An element of the absolute Galois group of $\Q$ carrying $\zeta_5$ to $\zeta_5^2$ normalizes the identity component $T_0$. Its conjugation permutes the eigenspaces by multiplication of tuples by $2$ or its inverse, according to the action convention. In fact the action on coefficient scalars is linear and the diagonal automorphisms are conjugated by squaring. By using this element or its inverse we obtain cocharacters $\mu_j$ with exponents $h_{\sigma^j a}$, where $\sigma a=2a$, and exponent $1$ on $m$. In particular $\sigma^2a=-a$.

Pull back the three functions along the homomorphism from $\Gm^3$ given by
\[
 (X,Y,Z)\longmapsto
 \mu_0(X)\mu_2(X)^{-1}\mu_1(Y)\mu_3(Y)^{-1}\mu_0(Z).
\]
The pullback of $m$ is $Z$. The line of $a$ contributes
\[
 X^{2h_a-3}Y^{2h_{\sigma a}-3}Z^{h_a}
\]
to its trace. Order the exponent triples lexicographically. In $v_0$ the leading exponent is $(3,\epsilon,3)$ with $\epsilon=\pm1$ since the tuple of weight three is unique. In $w_0$ it is $(1,1,2)$. Indeed the first two coordinates on each orbit are signs, and applying $\sigma$ changes $(u,v)$ to $(v,-u)$, passing through all four sign pairs. There are $200/4=50$ nonconstant orbits of size four.
Each of them contributes exactly one term with exponents
$(1,1,2)$ and coefficient one. Thus the leading terms of
the three functions on this torus are
\[
             Z,\qquad X^3 Y^\epsilon Z^3,\qquad
                     50XYZ^2.
\]
The coefficient $50$ is nonzero in $\overline\Q_\ell$ even
at the primes dividing $50$. For a monomial $m^a v_0^b w_0^c$ the leading exponent is
\[
 \begin{pmatrix}0&3&1\\0&\epsilon&1\\1&3&2\end{pmatrix}
 \begin{pmatrix}a\\b\\c\end{pmatrix}
 =\begin{pmatrix}3b+c\\\epsilon b+c\\a+3b+2c\end{pmatrix}.
\]
The matrix has determinant $3-\epsilon\in\{2,4\}$. The lexicographic order is translation invariant on $\Z^3$, so multiplying Laurent polynomials multiplies leading terms, including their nonzero coefficients. Distinct monomials in the three traces therefore have distinct leading exponents. In a finite linear combination the largest leading exponent cannot cancel. This proves the assertion.
\label{idx:en18}\end{proof}

The criterion in Lemma~\ref{lem:fibres} now admits an extension. If $(m,v_0,w_0,(w_t)_{t\in S})$ has dense image, one may include $[D_0],[W_0]$ in its conclusion. Indeed \eqref{eq:fd}--\eqref{eq:fw} recover $v_0$ from $F_{W_0}$ and $m$, then $w_0$ from $F_{D_0},v_0,m$. The inverse is polynomial. The independent symplectic groups fix these constant coordinates. In particular this extension applies under the full row rank condition of Proposition~\ref{prop:graph}. More
precisely the intermediate map in that case is
\[
  g\longmapsto
     \big(m(g),v_0(g),w_0(g),(w_t(g))_{t\in R}\big)
      \in\mathbb A^{3+|R|},
       \qquad R=I\cap J\cap\Q .
\] To see this, project first to the product of the Fermat torus and the surface group, with their common $m$. The projection of the connected derived group onto the derived surface group is surjective, since commutators lift, and its projection to a torus is trivial. We may therefore vary the surface traces independently over fixed Fermat coordinates as in Section~\ref{sec:shared}. Projection to the Fermat torus is surjective. Lemma~\ref{lem:fermat}, followed by the variable-label argument of Theorem~\ref{D}, gives the asserted density. This reasoning needs the surface group calculation for the shared rational labels. Density of each single pair $(m,w_t)$ alone would not imply this strengthened conclusion.

\section{Integral detection of every common label}\label{sec:split}

Ordinary traces treat a direct sum and a lattice extension alike.
Here the projection onto the four-dimensional summand of an original
has a denominator at five. This enables us to distinguish repeated
factors even if the other summands have identical characters.
We first explain exactly which integral information survives a
relation in the ring of varieties.

\subsection*{Retaining the lattice at one prime and the group at another}

For a smooth projective variety $X$ let
$H_{\Z}(X)=\bigoplus_i H^i(X,\Z)/\mathrm{tors}$, graded by $i$.
Use $[k]$ in this section for the operation of moving degree $i$ to
$i+2k$ and tensoring with $\Z(-k)$, the $k$th tensor power of the
top cohomology of a projective line. Its Galois character
after comparison is $m^k$. Write $R=\Z_{(5)}$ for the rational numbers
with denominator prime to five. This localization allows us to use an
arbitrary prime $\ell$ in Hypothesis~\ref{hyp:sep}.

For a finitely generated $F\subset\C$ let $\Gamma_F=\Gal(\overline F/F)$.
For $D=\Z$ or $R$, a lattice with comparison action means a finite
free $D$-module $P$ with a continuous $\Gamma_F$-action on
$P\otimes_D\Q_\ell$. A morphism is a $D$-linear map intertwining
these actions after scalar extension. In the graded version we use
finite direct sums, with actions and morphisms preserving degrees.
Write $\mathcal K_F$ for the group completion under direct sum of
isomorphism classes of \emph{ungraded} such $R$-lattices. Tensor
product makes it a commutative ring. Its defining relations involve
only direct sums. We never reduce the Galois action modulo five.

\begin{lem}[A split realization]\label{lem:split}
For a finite collection of smooth projective complex varieties $X_i$,
integers $k_i\ge0$ and $n_i\in\Z$, suppose that
\[
                    \sum_i n_i\Lef^{k_i}[X_i]=0\quad\text{in }\Kvar.
\]
There is a degree-preserving $R$-linear isomorphism
\[
 \bigoplus_{n_i>0}\big(H_{\Z}(X_i)[k_i]\otimes R\big)^{\oplus n_i}
 \ \simeq\
 \bigoplus_{n_i<0}\big(H_{\Z}(X_i)[k_i]\otimes R\big)^{\oplus(-n_i)}
\]
whose rational matrix after comparison at the chosen $\ell$
intertwines the actions of the absolute Galois group of a common
finitely generated field of definition in $\C$.
For products in this article the matrix therefore intertwines $G$
on the two sides. More generally, for any such field $F$, graded
or ungraded $R$-lattices with comparison action satisfy
\begin{equation}\label{eq:multcancel}
 P^{\oplus n}\oplus C\simeq Q^{\oplus n}\oplus C,\quad n\ge1
 \quad\Longrightarrow\quad P\simeq Q .
\end{equation}
In particular $\mathcal K_F$ is torsion-free as an abelian group.
\end{lem}
\begin{proof}\label{proof:loc19}\phantomsection\label{idx:st101}
This uses Bittner's presentation \cite[Theorem~3.1]{Bit} and
the principle of additive integral realization used by Efimov
\cite[\S\S2--3]{Efi}. We detail the cancellation to keep the
coefficient primes separate.

\smallskip\noindent\emph{Step 1. A stable isomorphism.}
Expand $\Lef=[\PP^1]-[\mathrm{pt}]$. Over $\C$, Bittner's
presentation expresses the resulting relation by finitely many
isomorphisms, disjoint unions and relations
\[
  [\operatorname{Bl}_Z X]+[Z]=[X]+[E]
\]
for smooth projective varieties, with $Z$ a smooth centre of positive
codimension $c$, and $E$ the exceptional divisor. We may take connected
centres by blowing up disjoint components successively. Choose one
finitely generated field of definition for all the data as in
Lemma~\ref{lem:spread}. We use the direct sum monoid of isomorphism
classes of graded finite free abelian groups equipped with an action
on their scalar extension to $\Q_\ell$ by this Galois group.
Morphisms are integral graded maps intertwining the rational actions.

Each displayed relation gives a direct sum isomorphism. Indeed,
writing $p$ for the blow-up, $j:E\to\operatorname{Bl}_Z X$,
$\pi:E\to Z$, and $h=c_1(\mathcal O_E(1))$, the decompositions are
\begin{align*}
 H_\Z(E)&\simeq \bigoplus_{s=0}^{c-1}H_\Z(Z)[s],\\
 H_\Z(\operatorname{Bl}_Z X)&\simeq H_\Z(X)\oplus
                        \bigoplus_{s=1}^{c-1}H_\Z(Z)[s].
\end{align*}
The maps from the right use $h^s\pi^*$ in the first line, and $p^*$
and $j_*(h^{s-1}\pi^*)$ in the second. For the integral formula
before removing torsion, apply the projective bundle theorem to the
first line. In the second, $p_*p^*=1$ and the map of relative
cohomology for the pairs $(X,Z)$ and $(\operatorname{Bl}_Z X,E)$
is an isomorphism since collapsing the closed sets gives homeomorphic
quotients. The positive powers in the projective bundle formula lift
up to sign since $j^*j_*=-h$. After subtracting such lifts a class
restricts to $\pi^*u$. By the relative isomorphism the boundary of
$u$ vanishes, so $u$ comes from $X$. Subtracting its pullback leaves
a class from relative cohomology, hence again a pullback. Independence
follows by restricting to $E$ and then using $p_*p^*=1$. All maps are
compatible with comparison, including the twists. Removing torsion
preserves direct sums.

Consequently the two formal sums have equal classes in the group
completion of this monoid. The projective line formula sends
$\Lef^k[X]$ to the class of $H_\Z(X)[k]$ by induction. If $P,Q$
are the positive and negative sums before localization, there exists
an object $C$ and an isomorphism $P\oplus C\simeq Q\oplus C$.
This is the defining equivalence relation of group completion.
In particular no exact sequence of arbitrary Galois modules has
been replaced by a split sequence.

\smallskip\noindent\emph{Step 2. Cancellation over $R$, including multiplicities.}
After localization Step~1 gives the premise of \eqref{eq:multcancel}
with $n=1$. We prove the general assertion directly. Put
$T'=P\oplus Q\oplus C$ and let $E$ be the image of its endomorphism
ring in $\operatorname{End}_{\F_5}(T'/5T')$. Use the endomorphisms
in the category just defined, so every element of $E$ has a lift
that intertwines the comparison actions. The projections onto the
three summands give orthogonal idempotents $e_P,e_Q,e_C$ in $E$.
For instance the reduction of maps $P\to Q$ is precisely $e_Q E e_P$,
by extending a map by zero or cutting down a lift by the projections.

The algebra $E$ is finite dimensional over $\F_5$. Let $J$ be its
Jacobson radical. By Artin--Wedderburn,
\[
 E/J=\prod_\nu\operatorname{End}_{D_\nu}(U_\nu)
\]
for finite-dimensional right vector spaces over division rings.
Apply reduction and then this quotient entrywise to the given block
isomorphism and its inverse. Their products are the respective
diagonal idempotents. Thus for each $\nu$ we obtain inverse maps
between
\[
 (e_P U_\nu)^{\oplus n}\oplus e_C U_\nu
 \quad\text{and}\quad
 (e_Q U_\nu)^{\oplus n}\oplus e_C U_\nu .
\]
Here idempotents denote their images on $U_\nu$. Equality of
dimensions implies $\dim_{D_\nu} e_P U_\nu=\dim_{D_\nu} e_Q U_\nu$.
This equality is in the integers, even when $5\mid n$.

Choose isomorphisms of these last spaces and their inverses in
each factor, extending by zero on the complementary summands.
Lift the resulting elements of the two corners of $E/J$ to maps
$f:P\to Q$ and $h:Q\to P$ over $R$. Such lifts exist by cutting
down arbitrary lifts as above. Modulo five, $hf-1_P$ and $fh-1_Q$
belong to the corresponding corners of the nilpotent ideal $J$.
Both composites are therefore invertible modulo five by a finite
geometric series. Their determinants are units of $R$, so both
are invertible over $R$. This gives a left and a right inverse
for $f$, which coincide and intertwine after comparison.
For an equality $n([P]-[Q])=0$ in $\mathcal K_F$, group completion
supplies precisely the common summand $C$ of \eqref{eq:multcancel}.
This proves torsion-freeness and, for $n=1$, cancels the summand
of Step~1. The action of $G$ on the stated products follows by
the finite-index argument of Lemma~\ref{lem:spread}.
\label{idx:en101}\end{proof}

We shall also use
$H_\Z(X\times Y)\simeq H_\Z(X)\otimes H_\Z(Y)$ by exterior product.
Indeed the integral K\"unneth sequence for finite cell complexes
splits as abelian groups with torsion quotient.
Equivalently one may diagonalize the differentials of bounded free
cellular complexes over $\Z$, splitting off elementary two-term
complexes with nonzero differential. Such terms are acyclic over $\Q$
and still contribute only torsion after tensoring. The remaining
terms give precisely exterior product on the free quotients.
No equivariance of a choice of splitting is needed.

\subsection*{The coefficient of maximal degree}

\begin{thm}[The full polynomial ring]\label{thm:fullring}
Let $T$ be any finite set of nonzero smooth labels satisfying
Hypothesis~\ref{hyp:sep} at one prime $\ell$. Then
\[
 \Z[L,x_t,y_t\mid t\in T\cup\{0\}]\lhook\joinrel\longrightarrow\Kvar,
 \qquad L\mapsto\Lef,\quad x_t\mapsto[D_t],\quad y_t\mapsto[W_t]
\]
is injective. In particular repeated isogeny factors of auxiliary
Jacobians impose no further restriction.
\end{thm}
\begin{proof}\label{proof:loc20}\phantomsection\label{idx:st102}
\emph{Step 1. A leading tuple.}
Collect like monomials in a purported nonzero relation. In each
monomial write $a_t,b_t$ for the exponents of $x_t,y_t$ at $t\in T$,
and $r_t=a_t+b_t$. The residual monomial has the form
$L^k x_0^i y_0^j$, with graded lattice
\[
       U=H_\Z(D_0^i\times W_0^j)[k]\otimes R .
\]
Choose a tuple $\mathbf r$ of maximal sum $r=\sum_t r_t$ in
the support. Every other tuple has some entry strictly smaller.
Apply Lemma~\ref{lem:split} to the relation and call its
isomorphism $f$. On both sides we will apply the same coefficient
of a polynomial family in the independent symplectic groups.
The coefficient vanishes on every other tuple. We need to
distinguish \emph{all} distributions $\mathbf a$ within the selected
tuple, even when the residual monomials are different.

\smallskip\noindent\emph{Step 2. Two choices per label.}
Fix a label $t\in T$. Temporarily write $B=B_t$ and $q=q_t$.
In a Smith basis of $B$ for $q^*:B\to L_t$ choose $v,w_0$ in the
two positions of elementary divisor one and $w_1$ in one of the
positions of elementary divisor five (Lemma~\ref{lem:index}).
Thus $q^*v,q^*w_0,5^{-1}q^*w_1$ are primitive over $R$. These choices
use the full graph map, not the restriction of its transpose to $P_t$.
Take $g_i\in\Sp(B\otimes\Q)$ with $g_i v=w_i$, by extending each
nonzero vector to a symplectic basis. Write
$\phi_v(z)=\langle v,z\rangle$ for the middle cup functional.
Use the two polynomial families
\[
             g_i(1+s\,v\otimes\phi_v)\qquad(i=0,1).
\]
The expression in parentheses preserves the alternating form since
the two linear terms cancel and $\langle v,v\rangle=0$.
Lemma~\ref{lem:groups} puts these actions in $G$ at the chosen
coefficient prime. On the threefolds, the coefficients of $s$
are zero outside middle degree. In middle degree they are
\begin{equation}\label{eq:linearIV}
 W_t:\quad w_i\otimes\phi_v,\qquad
 D_t:\quad 5^{-3}q^*w_i\otimes\phi_{q^*v}.
\end{equation}
Indeed on $H^3(D_t)$ the action of $g_i(1+s\,v\otimes\phi_v)$ is
\[
 (1-e)+q^*g_i(1+s\,v\otimes\phi_v)q_*/125,
 \qquad e=q^*q_*/125 .
\]
Its linear coefficient has the asserted form by adjunction
$\langle v,q_*z\rangle=\langle q^*v,z\rangle$. Both functionals
are primitive by unimodularity on the \emph{full} lattices. The
operators have rational Betti matrices even if they do not preserve
the lattices. In particular no integrality at $\ell$ is needed.

\smallskip\noindent\emph{Step 3. Simultaneous operators.}
Restore the indices. For $\eta\in\{0,1\}^T$ use choice $\eta_t$ at
$t$ with independent variable $s_t$. Take the coefficient $A_\eta$
of $\prod_t s_t^{r_t}$ in the action on each side. The isomorphism
$f$ intertwines these coefficients over $\overline\Q_\ell$, hence
over $\Q$ because all the matrices are rational. The degree in
$s_t$ cannot exceed the number of slots of label $t$, which proves
the claimed vanishing on the other tuples. On the selected tuple
only taking the linear term in every slot contributes. In particular
no factorial occurs. Denote by $H'$ the tensor product over $R$ of
the full graded lattices of the nonzero labels in this monomial.
On $H'\otimes U$ the operator takes the form
\begin{align}
 A_\eta(h\otimes u)&=
    5^{\lambda_\eta(\mathbf a)}z_\eta\otimes\psi(h)u,
       \label{eq:rankoneIV}\\
 \lambda_\eta(\mathbf a)&=-3\sum_t a_t+\sum_t\eta_t a_t.
       \notag
\end{align}
Here $z_\eta$ is the primitive tensor obtained by taking out the
indicated powers of five. The common functional $\psi$ is the
product of the primitive functionals in \eqref{eq:linearIV}, extended
by zero on the other degrees. It is independent of $\eta$ and
maps $H'$ onto $R$. A tensor product of primitive vectors over $R$
is primitive, as a product of unit coordinates is a unit.

\smallskip\noindent\emph{Step 4. Separating all multiplicities.}
Divide each side by the intersection of its lattice with the common
kernel of the $A_\eta$. Formula~\eqref{eq:rankoneIV} identifies the
quotient with the direct sum of the residual lattices $U$ for the
selected tuple, shifted in degree by $3r$, via $\psi\otimes 1$.
On this quotient consider for each $j\in\Z$ the submodule of
elements with lift $v$ such that $A_\eta v$ belongs to $5^j$ times
the original lattice inside its rational space. The condition is
independent of the lift. Its restriction to a summand $U$ is
\[
                5^{\max(0,j-\lambda_\eta(\mathbf a))}U.
\]
Indeed, pairing $z_\eta$ with a coordinate functional taking value
one on it gives the necessity of this divisibility. Sufficiency
follows from the displayed tensor formula. Distinct summands have
distinct target slots, so cancellation between them is impossible.
The induced isomorphism $\bar f$ and its inverse preserve this
submodule, since $f$ maps the full source lattice onto the target
lattice and intertwines each $A_\eta$ in the rational spaces.

Group the residual summands by the vector $\mathbf a$, writing
$U^+_{\mathbf a},U^-_{\mathbf a}$ for the two direct sums, with
zero allowed. For the corresponding matrix entries we obtain
\[
 \bar f_{\mathbf a',\mathbf a}(U^+_{\mathbf a})
 \subseteq 5^{d(\mathbf a,\mathbf a')}U^-_{\mathbf a'},\qquad
 d(\mathbf a,\mathbf a')=
 \max_{\eta}\bigl(0,\lambda_\eta(\mathbf a)-\lambda_\eta(\mathbf a')\bigr).
\]
The same formula holds for the inverse with the two signs exchanged.
A block
from $\mathbf a$ to $\mathbf a'$ vanishes modulo five if
$\lambda_\eta(\mathbf a)>\lambda_\eta(\mathbf a')$ for any
$\eta$, by taking $j=\lambda_\eta(\mathbf a)$. For a block to
contribute together with a block in the reverse direction to a
diagonal product modulo five, all these values must therefore agree.
But for the indicator $\mathbf e_t$ of a singleton we have
\[
 \lambda_{\mathbf e_t}(\mathbf a)-\lambda_{\mathbf0}(\mathbf a)=a_t .
\]
Thus in both products of $\bar f$ with its inverse only the diagonal
blocks contribute to the diagonal modulo five. They are mutually
inverse there. Each diagonal block is consequently an isomorphism
over $R$ between the two sums belonging to the same $\mathbf a$,
since the residue dimensions agree and the determinant is a unit.
Using the common kernel is crucial. Separate multisets of elementary
divisors would not suffice to identify their joint distribution.

\smallskip\noindent\emph{Step 5. The residual characters.}
Work again over $\overline\Q_\ell$. For $g\in G$ choose $\delta$
with $\delta^2=m(g)^3$. On each $V_t$, $t\in T$, the matrix
$\delta(g|_{V_t})^{-1}$ is symplectic. By Lemma~\ref{lem:groups}
we may multiply $g$ on the right by this tuple, keeping its Tate
and Fermat actions unchanged. The resulting element acts as
$\delta$ on every $V_t$ and $S_t$ and preserves the complementary
spaces. Hence it preserves the common kernel in Step~4 and acts on
each residual summand as $\delta^r$ times the original action of
$g$ on $U$. This follows directly from the functionals in
\eqref{eq:linearIV}, which kill the complements. The quotient formed
over $R$ has the same scalar extension as the rational kernel
quotient, by the explicit direct sum description.

More precisely, in the selected tuple let $p^\pm$ be the
quotient maps of Step~4 and $\widehat g$ the adjusted group element.
Write $\rho^\pm_U$ for the direct sums of the original residual
representations. On every selected tensor the $r$ functionals
each acquire one factor of $\delta$. On all other tensors the
quotient map is zero. Thus
\[
 p^\pm\widehat g=\delta^r\rho^\pm_U(g)p^\pm,\qquad
 \bar f\rho^+_U(g)=\rho^-_U(g)\bar f .
\]
The second identity follows from $p^- f=\bar f p^+$ and
surjectivity of $p^+$. Either square root gives the same identity.
Each invertible diagonal block from Step~4 therefore intertwines
the residual actions of $G$, after cancelling $\delta^r$.
For fixed $\mathbf r,\mathbf a$ the two sums have equal alternating
traces, with the common degree shift removed. Equivalently the
coefficient polynomial of the monomial
$\prod_{t\in T}x_t^{a_t}y_t^{r_t-a_t}$ vanishes at
$(m,F_{D_0},F_{W_0})$. These three functions are algebraically
independent by Lemma~\ref{lem:fermat} and the invertible change of
variables in \eqref{eq:fd}--\eqref{eq:fw}, since projection onto
the connected Fermat group is surjective. Every such coefficient
polynomial vanishes identically, contradicting the choice of
$\mathbf r$. If $r=0$ only the residual calculation is needed.
This proves the full polynomial assertion of Theorem~\ref{D}.
\label{idx:en102}\end{proof}

For example, at a single nonzero label and total multiplicity two,
the pairs of exponents $(\lambda_0,\lambda_1)$ are $(0,0)$,
$(-3,-2)$ and $(-6,-4)$ for zero, one and two originals respectively.
At two labels the two distributions $(1,0)$ and $(0,1)$ give the
same $\lambda_{\mathbf0}$, but the singleton choices separate them.
The method detects an integral distinction intrinsic to the quotient
map even when the auxiliary characters cannot distinguish the labels.

\subsection*{Arbitrary nonconstant parameters}

We remove the algebraic independence restriction in Step~6 of
Lemma~\ref{lem:groups}. This requires simultaneous monodromy only
on the rank-four blocks, once Theorem~\ref{thm:fullring} is
available. The auxiliary rank-two blocks can be related.

\begin{lem}[Long's joint monodromy lemma, in the pencil coordinate]
\label{lem:longIV}
On a smooth irreducible complex algebraic variety let
$t_1,\dots,t_s$ be nonconstant rational functions with pairwise
distinct fifth powers. Restrict to a nonempty open on which all
are regular, nonzero and smooth parameters. The connected
geometric monodromy on the sum of the pulled-back $V_{t_i}$ is
\[
                         \prod_{i=1}^s\Sp(V_{t_i}).
\]
The assertion holds for topological and for geometric \'etale
monodromy in characteristic zero.
\end{lem}
\begin{proof}\label{proof:loc21}\phantomsection\label{idx:st103}
This is \cite[Lemma~7.1]{Long} with $z_i=(5t_i)^{-5}$.
We include the argument of Long, with the period computed on
the original hypersurface, to verify the change of model and
the absence of any arithmetic period hypothesis.

\smallskip\noindent\emph{Step 1. The possible identification.}
It is enough to obtain the full group on a curve. Take a smooth
point where all differentials are nonzero and the fifth powers
have distinct values. Choose a tangent line in none of the
kernels, cut out a smooth curve germ by regular functions with
independent differentials annihilating the line and take the
smooth open of the component through the point. On this curve
each map to the parameter line has finite-index image on
fundamental groups, since it is a finite covering after deleting
finitely many values and their inverse images. Removing additional
points in the target does not decrease the image in its original
fundamental group. Thus each connected projection is $\Sp_4$ by
Katz as in Lemma~\ref{lem:groups}.

The radical of the joint Lie algebra projects to zero in every
simple factor. Exactly one simple ideal maps isomorphically
onto each factor by the argument of Lemma~\ref{lem:groups}.
If the product is proper, two factors share an ideal. Their
standard representations are then isomorphic since type $C_2$
has no diagram automorphism. On passing to the finite cover of
the curve realizing the connected group, this gives an isomorphism
of complex local systems. It respects the Hodge filtration.
Indeed its Hodge components are flat by the theorem of the fixed
part \cite[Theorem~7.22]{Schmid} applied to the Hom variation on
the smooth open algebraic curve. Every nonzero flat map between
these irreducibles has rank four. A nonzero shift of Hodge indices
would kill at least one extreme line, so only type $(0,0)$ occurs.
In particular the two projective period vectors of the top lines
are identified by a constant projective transformation.

\smallskip\noindent\emph{Step 2. The logarithm flag.}
Work on $S_t$ using the algebraic isomorphism $q_t^*$.
In the chart $x_0=1$ take the residue of
\[
 \frac{\bigwedge_{i=1}^4d\log x_i}
 {1-(1+\sum_{i=1}^4 x_i^5)/(5t\prod_{i=1}^4x_i)} .
\]
Cancelling the coordinate factors gives the degree-five
hypersurface residue, a generator of the invariant top line.
For $|t|>1$ integration of the rational form over $|x_i|=1$,
divided by $(2\pi i)^4$, gives
\[
 f(z)=\sum_{k\ge0}\frac{(5k)!}{(k!)^5}z^k,\qquad z=(5t)^{-5}.
\]
Indeed the geometric expansion converges uniformly and a
constant term requires equal multiplicities of all five
monomials. The torus bounds in the ambient affine chart by
filling the first circle. The Thom sequence for the complement
therefore gives it as a tube around a three-cycle in the
hypersurface. Integration in the normal circle identifies this
function up to a nonzero constant with a period of the residue.
Locally transport one lift, since the fixed torus stays in the
complement. The orbit of the corresponding nonzero covector
on $S_t$ spans the dual by irreducibility. Hence every period
satisfies the equation of this series, and the map from covectors
to period functions is injective since its kernel is invariant.

Writing $\theta=z\,d/dz$, the equation and its normalized solutions
are obtained directly from
\[
 \mathcal L=\theta^4-5z\prod_{j=1}^4(5\theta+j),\qquad
 F_\rho=z^\rho\sum_{k\ge0}c_k(\rho)z^k,\quad c_0=1,\quad
 \frac{c_{k+1}}{c_k}=
 \frac{5\prod_{j=1}^4(5k+5\rho+j)}{(k+1+\rho)^4}.
\]
The ratios converge uniformly to $5^5$ near $\rho=0$, so the
series after removing $z^\rho$ is holomorphic in both variables
near the origin. Since $\mathcal L F_\rho=\rho^4 z^\rho$, the
first four derivatives of orders zero through three at zero give
a basis on a sector, with distinct logarithmic degrees. Local
monodromy at $z=0$ is a single unipotent block of length four.
In particular this remains so at any pole of $t$ even after
ramified pullback. The other parameter values cannot give this
block. The family is smooth at all finite $t$ except fifth roots
of unity, where $(T-1)^2=0$ by the local node computation in
Lemma~\ref{lem:translate} below, independent of the conditions
on pairs of functions. This relation persists under taking powers.

\smallskip\noindent\emph{Step 3. The first correction.}
Take a pole of the first parameter on the completed covering curve.
The second parameter must have a pole there by the block size.
Following \cite[(7.1)]{Long}, let
\[
 \tau(z)=\frac{\partial_\rho F_\rho|_0}{f}
          =\log z+\frac{g}{f},\qquad
 R_2(z)=\frac{\partial_\rho^2F_\rho|_0}{f}
          =\tau(z)^2+\Delta(z),
 \qquad \Delta=\frac{h}{f}-\left(\frac{g}{f}\right)^2 ,
\]
where $g,h$ are the first and second $\rho$ derivatives of
$\sum c_k(\rho)z^k$ at zero. Both vanish at $z=0$.
Expanding $5\prod_{j=1}^4(5\rho+j)/(1+\rho)^4$ gives
$120+770\rho+575\rho^2+O(\rho^3)$, hence $\Delta'(0)=1150$.
For the two pullbacks write $z_1,z_2$ for their local arguments.
The successive kernels of powers of monodromy minus the identity
are the spaces of periods of logarithmic degree at most zero,
one, two and three. The constant identification of flat covectors
preserves this flag. The varying scalar between generators of
the two top lines cancels on dividing by their degree-zero periods.
We obtain constants with
\[
 \tau(z_2)=a\tau(z_1)+b,\qquad
 R_2(z_2)=A R_2(z_1)+B\tau(z_1)+C.
\]
If $e_i$ is the vanishing order of $z_i$, comparison of logarithms
gives $a=e_2/e_1$. Since $\tau(z_1)$ is unbounded along a radial
path and both corrections tend to zero, subtracting the square
in the second equation gives $A=a^2$, $B=2ab$, $C=b^2$.
Thus $\Delta(z_2)=a^2\Delta(z_1)$. Its simple zero forces
$e_1=e_2$, giving $a=1$. Local invertibility then gives
$z_1=z_2$ as germs and hence as functions, contradicting the
assumption. This excludes the common ideal. Comparison as in
Step~6 of Lemma~\ref{lem:groups} proves the \'etale assertion.
\label{idx:en103}\end{proof}

\begin{cor}[Arbitrary transcendental labels]\label{cor:anyIV}
Any set of distinct transcendental labels satisfies
Hypothesis~\ref{hyp:sep} on each finite subset at every prime.
It may be adjoined to any algebraic labels satisfying that
hypothesis at a given prime, preserving it at that prime.
\end{cor}
\begin{proof}\label{proof:loc22}\phantomsection\label{idx:st104}
Work with a finite list and an irreducible component over
$\overline\Q$ of its algebraic locus containing the corresponding
generic point. Each transcendental coordinate is nonconstant,
and distinct fifth powers remain distinct as functions. Pass to
a smooth open defined over a number field enlarged to define
the component and the constant labels. The geometric action
of Lemma~\ref{lem:longIV} is trivial on the constants and the
Tate line. It occurs in the image over the function field by
normality of the base as in Lemma~\ref{lem:groups}. The projection
onto the constant group is surjective by Lemma~\ref{lem:spread}.
The multiplier adjustment of Step~7 of Lemma~\ref{lem:groups}
combines the two projections.
\label{idx:en104}\end{proof}

\begin{thm}[Bounded-degree specialization]\label{thm:ctIV}
Let $C$ be a smooth geometrically connected curve over a number
field $K$. Fix nonconstant functions $p_1,\ldots,p_s\in K(C)$
with pairwise distinct fifth powers, an integer $d\ge1$ and a
nonempty finite set of primes $\Lambda$. One may also fix a finite
set $T_c$ of algebraic labels satisfying Hypothesis~\ref{hyp:sep}
at every $\ell\in\Lambda$. At all but finitely many closed points
$x$ of $C$ with $[\kappa(x):K]\le d$, the labels
\[
                T_x=T_c\cup\{p_i(x):1\le i\le s\}
\]
are defined, nonzero, smooth and distinct, and satisfy that
hypothesis at every $\ell\in\Lambda$. In particular
$\Lef,[D_t],[W_t]$ for $t\in T_x\cup\{0\}$, taking $\Lef$ once,
are algebraically independent. One may adjoin arbitrary distinct
transcendental labels.
\end{thm}
\begin{proof}\label{proof:loc23}\phantomsection\label{idx:st105}
Remove the finitely many poles, zeros, fifth roots of unity and
equalities of fifth powers. We may enlarge $K$ to define all
constants. Indeed every original point of degree at most $d$
has a lift of degree at most $d$ over the enlarged field, and
finite extensions preserve the connected groups.

At a fixed $\ell$ use the joint representation on the middle
mirror spaces on this open curve, including the constant
parameters. There is a stable lattice by compactness. Its
geometric image $\Gamma$ has Zariski closure the full product
on the moving entries and trivial action on the constants by
Lemma~\ref{lem:longIV}. Its $\ell$-adic Lie algebra after scalar
extension is an ideal of the sum of the moving symplectic Lie
algebras. Indeed it is stable under conjugation by $\Gamma$,
and the stabilizer of the subspace is Zariski closed.
Each projection is nonzero. Otherwise the corresponding compact
linear group would have Lie dimension zero and be finite,
contradicting Zariski density. More explicitly in a sufficiently
deep principal congruence subgroup the logarithm is injective,
and its values lie in the Lie algebra by taking powers with
$\ell$-adic exponents. A zero projection would kill this open
subgroup on the indicated factor. Thus the ideal contains
every simple summand by taking brackets with that summand alone.
In particular the geometric Lie algebra is perfect, precisely
the GLP condition of Cadoret and Tamagawa.

Apply \cite[Theorem~1.1]{CT} on this smooth curve over a field
finitely generated over $\Q$. Except at finitely many points
of the specified degree, the specialized arithmetic image is
open in the arithmetic image over the curve. Its index is finite
by compactness, so both have the same connected Zariski closure.
The latter contains all moving symplectic factors, and projects
onto the constant group by geometric connectedness of the curve.
As in Corollary~\ref{cor:anyIV} this gives the full symplectic
product. Intersect the good sets for the finitely many primes
and apply Theorem~\ref{thm:fullring} and Corollary~\ref{cor:anyIV}.
\label{idx:en105}\end{proof}

For $C=\mathbb A^1_\Q$ and $d=1$ even the lists $(x,1/x)$
are covered. Both functions take a fifth root of unity at exactly
the same points. Thus the local separation in \eqref{eq:contactIV}
can fail at every candidate point. Starting from $T_c=\varnothing$
and then taking the preceding finite union as constants proves
the iteration assertion for any list of distinct nonconstant
rational functions over $\Q$. A finite exceptional set at each
step permits any prescribed arithmetic progression. We assert
no uniform exceptional set as the constants change.

\section{Rational families by simultaneous specialization}\label{sec:hilbert}

We now replace the prescribed rational fibres by a family
over a rational parameter line. The inputs are the smooth
families, their geometric monodromy and the calculation on
the Fermat torus. Fix $p_1,\ldots,p_r$ as in Theorem~\ref{F}. Over
\[
 U_c=\mathbb A^1_\Q\setminus\bigcup_{i=1}^rp_i^{-1}(\mu_5\cup\{\infty\})
\]
pull back both families by $t_i=p_i(x)$. Use the direct sum of their third cohomologies together with the Tate line and the Fermat third cohomologies, all with $\Q_\ell$ coefficients. This is a lisse representation by smooth proper base change. The constant summands may also include any fixed finite list of rational fibres. In this section the connected group of a family means the identity component of the Zariski closure of its arithmetic fundamental group image over $\overline\Q_\ell$.

\begin{lem}\label{lem:translate}
Let $p_1,\ldots,p_r$ satisfy \eqref{eq:contactIV}. Fix $\ell$
and any finite set of constant smooth rational fibres as above.
Write $G_*$ and $G_{\rm c}$ for the connected arithmetic groups
on the full representation over $U_c$ and on its constant
summands, and $\pi:G_*\to G_{\rm c}$ for restriction.
For every $i$ there exists a connected subgroup $K_i$ of the
geometric group in $\ker\pi$ acting trivially on the summands
at every $j\ne i$. For the character plane $U_{014,i}$
represented by $(0,0,0,1,4)$ one has
\[
 \pr_{S_{p_i}}K_i=\Sp(S_{p_i}),\qquad
 \pr_{U_{014,i}}K_i=\mathrm{SL}(U_{014,i}).
\]
Thus the moving summands satisfy Hypothesis~\ref{hyp:sep}.
For any dominant morphism $\Phi:G_{\rm c}\to\mathbb A^h$,
$h\ge0$, the map
\[
 G_*\longrightarrow\mathbb A^{h+r},\qquad
 g\longmapsto\big(\Phi(\pi(g)),(w_{p_i}(g))_{i=1}^r\big)
\]
is dominant over $\overline\Q_\ell$.
\end{lem}
\begin{proof}\label{proof:loc24}\phantomsection\label{idx:st19}
\emph{Examples of the hypothesis.}
For polynomials, \eqref{eq:contactIV} says exactly that the sets $p_i^{-1}(\mu_5)$ are pairwise distinct. In particular $p_i=x^{n_i}$ gives sets of cardinality $5n_i$, even when some sets are nested. For distinct affine functions $p_i=a_ix+c_i$, the sets can intersect at rational points, but their four nonrational points each occur in just one set. Indeed if $p_i(x_0)=\zeta$ is a primitive fifth root and $p_j(x_0)$ is a fifth root, the latter is $u\zeta+v$ with $u=a_j/a_i\ne0$ and $v=c_j-u c_i$ rational. It cannot be $1$. Writing it as $\zeta^d$ with $1\le d\le4$ gives a polynomial $X^d-uX-v$ vanishing at $\zeta$. Its degree is at most four and it has at most three nonzero coefficients. It cannot be a nonzero multiple of $1+X+X^2+X^3+X^4$. Thus $d=1,u=1,v=0$ and the functions coincide.

\smallskip
\noindent\emph{Individual projections.}
Use topological monodromy and comparison as in Lemma~\ref{lem:groups}. A nonconstant rational function $p_i$ induces a subgroup of finite index in the fundamental group of the pencil base. Indeed remove its branch values together with the images of the finitely many omitted points in the source. Above the smaller base the preimage is connected and finite étale, and filling punctures surjects on fundamental groups. Thus the connected projected groups are unchanged. On $S$ and on the character space $U_{014}$ corresponding to $(0,0,0,1,4)$ they are respectively $\Sp_4$ and $\mathrm{SL}_2$ by Lemmas~\ref{lem:groups} and~\ref{lem:onew}. For the purposes of geometric monodromy identify the mirror summand with $S$ by the relative graph of Lemma~\ref{lem:index}.

\smallskip
\noindent\emph{Local monodromy of the entire original.}
We need a statement also for any of the other rank-two spaces on which the geometric Lie algebra acts nontrivially. Around each $\zeta\in\mu_5$ the monodromy $T$ on $H^3(D_t)$ satisfies $(T-1)^2=0$. Here are the local details. The singular equations require all coordinates to be nonzero, and on $x_0=1$ they give
\[
 x_i^5=1,\quad \prod_{i=1}^4x_i=\zeta^{-1}.
\]
Indeed multiplying a partial derivative by its homogeneous
coordinate gives $x_i^5=\zeta\prod_jx_j$ for every $i$. If
one entry were zero all would vanish. With $x_0=1$ the first
three remaining coordinates can be prescribed arbitrarily
in $\mu_5$, and the fourth is uniquely determined by the
product equation.
There are $125$ such points. In local coordinates $x_i=\alpha_i\exp z_i$ at one of them the Hessian of the equation at $t=\zeta$ is $25 I_4-5\mathbf1\mathbf1^{\mathsf T}$, with eigenvalues $25,25,25,5$. The parameter derivative is $-5\zeta^{-1}$. Explicitly, the
equation in the logarithmic coordinates is
\[
    1+\sum_{i=1}^4\exp(5z_i)
             -5t\zeta^{-1}\exp\!\left(\sum_{i=1}^4z_i\right)=0.
\]
At $t=\zeta$ the quadratic term is
$\tfrac12(25\sum_i z_i^2-5(\sum_i z_i)^2)$. Its associated
matrix is scalar $25$ on the sum-zero subspace and scalar
$5$ on the span of $\mathbf1$. The total space is smooth there and the projection has a nondegenerate critical point.

To see the asserted unipotence directly, use disjoint small Morse balls. In each the holomorphic Morse lemma gives the model $\sum_{j=1}^4 z_j^2=\delta$ in a nearby fibre. For positive real $\delta$, writing $z=u+iv$ gives $u\cdot v=0$ and $|u|^2=\delta+|v|^2$. Contracting $v$ to zero and rescaling $u$ in its direction retracts the local fibre onto $S^3$. Monodromy is induced by $z\mapsto-z$, by lifting the loop via multiplication by $\exp(i\theta/2)$. The antipodal map has degree $+1$ on $S^3$. On the complement of the interiors the family with boundary is a proper submersion over the full small disc, with the same property on the boundary by transversality. It is differentiably locally trivial there by integration of horizontal lifts tangent to the boundary. The boundary transversality in the quadratic coordinates follows since the squared norm on the local fibre has critical value only $|\delta|$. By excision the relative homology of the nearby fibre modulo the union of the closed local pieces is that of the exterior modulo its boundary. Its monodromy is therefore trivial. The exact homology sequence of the pair now puts $(T-1)H_3$ in the image of the homology of the local pieces, which $T-1$ kills. For the
nearby fibre $X$ and the union $B$ of its local pieces, the
relevant fragment is
\[
 H_3(B,\Q)\xrightarrow{i_*} H_3(X,\Q)
                      \xrightarrow{j_*}H_3(X,B,\Q).
\]
The monodromies on the outer terms have just been computed
to be trivial. Therefore $j_*(T-1)=0$ and $(T-1)i_*=0$,
so $\operatorname{im}(T-1)\subseteq\ker j_*=
\operatorname{im}i_*\subseteq\ker(T-1)$. Dualizing proves the assertion on $H^3$.

The five meridians act by conjugate matrices on each fixed character space. Indeed scaling one homogeneous coordinate by a fifth root rotates the pencil by its inverse and commutes with $H$. A path between base points supplies the comparison. If one meridian acts trivially then so do all five, and these generate the fundamental group of the affine pencil base. Thus on any character space with nontrivial connected geometric image the logarithm $N=T-1$ is nonzero at \emph{every} fifth root. At a preimage of ramification index $a$ it becomes
\[
 T^a=1+aN,\qquad \log(T^a)=aN\ne0
\]
up to conjugation. At points over the smooth affine base the local action is trivial. This also works in a local coordinate at infinity on the source line.

\smallskip
\noindent\emph{Excluding shared simple ideals.}
Let $\mathfrak g$ be the Lie algebra of the joint connected geometric group, and choose a Levi subalgebra. For each $i$ and each of the two selected spaces at $i$ there is a unique simple ideal $\mathfrak a$ of this Levi subalgebra mapping onto the prescribed simple Lie algebra. The reason is the same as in Lemma~\ref{lem:groups}, applied to one projection at a time. On the selected space all other simple ideals and the radical act trivially.

Suppose this $\mathfrak a$ also acts nontrivially on a space at $j\ne i$. If the latter is $S$ its image is an ideal of the full $\mathfrak{sp}_4$ there, so it maps isomorphically onto that algebra. Otherwise the space has rank two, and the image is a nonzero simple subalgebra of $\mathfrak{sl}_2$, since traces vanish on brackets. It is all of $\mathfrak{sl}_2$, since a proper subalgebra has dimension at most two and is solvable. Other simple ideals then act trivially by commutation, and the radical acts by scalars because its projection modulo scalars is a solvable ideal in $\mathfrak{sl}_2$. On both spaces, therefore, a Lie element has zero projection modulo scalars precisely when its $\mathfrak a$-component vanishes.

Take the point in \eqref{eq:contactIV}, in either order. Some positive power of its meridian lies in the connected geometric group. Its projections to the two spaces just considered are a nontrivial unipotent and the identity, in one order or the other. The pair lies in the projected connected group. Its logarithm belongs to the projected Lie algebra, since the integer powers are dense in the algebraic one-parameter unipotent subgroup. The logarithm has one nonzero nilpotent entry and one zero entry. Writing
$h$ for the power that enters the connected group, the
projected matrices are $(1+haN,1)$ up to order and conjugation.
Their powers are $(1+nhaN,1)$ for $n\in\Z$, so the entire
line $(1+zhaN,1)$ belongs to the projected group. Its tangent
vector $(haN,0)$ is in the image of the joint Lie algebra,
as morphisms of algebraic groups are separable onto their
images in characteristic zero. A nonzero nilpotent cannot be
a scalar, so the first coordinate is still nonzero modulo
scalars. This contradicts the simultaneous vanishing modulo scalars proved above. Using the projection to the pair avoids any condition at the other labels, which could even have poles at this point.

It follows that both selected ideals for $i$ act trivially at every other label. Let $K_i$ be the identity component of the kernel of the geometric projection to all other labels. Its Lie algebra contains both ideals, so it projects onto $\Sp_4$ and $\mathrm{SL}_2$ in the two selected actions. It fixes constants. The $K_i$ commute and their product acts independently because they have disjoint supports. Indeed on
the full direct sum the action of $K_i$ is the identity
outside the summands at $i$. Hence for $i\ne j$ the two
operators commute separately on each summand. Moreover the
projection of $K_i$ on $S_{p_i}$ preserves the cup pairing
because geometric monodromy fixes the Tate line. The Lie
algebra surjectivity therefore gives the full symplectic
group there. In particular $w_{p_i(x)}$ is nonconstant on $K_i$ by the positive multiplicities of torus weights as in Lemma~\ref{lem:onew}.

In the connected arithmetic group choose the open set on which this variation persists under right translation for every $i$. Explicitly, for each $i$ choose two elements of $K_i$ with distinct traces on the complementary summand. The condition that their right translates by $g$ still have distinct traces is open and holds at the identity. For each $g$ in the intersection, varying the $K_i$ gives a dense set in the product of the new trace lines with all constant coordinates fixed.

Since $U_c$ is geometrically connected, its arithmetic fundamental group surjects onto $\Gal(\overline\Q/\Q)$. Hence the connected group projects onto the connected group of the constants. The common open set is dense, so its images under the given constant functions are dense. A polynomial vanishing on the joint image has all its coefficients in the new trace variables zero on this dense set of constant coordinates. It vanishes identically.
\label{idx:en19}\end{proof}

\subsection*{Retaining all selected images}
Local monodromy controls the geometric representation over the function field. To pass to rational points we must preserve the chosen representations simultaneously. For each fixed prime a single finite quotient suffices to detect the full compact image. The proof below includes the lifting argument because the prime two is allowed.

\begin{lem}\label{lem:hilbert}
Let $U'\subset\mathbb A^1_\Q$ be nonempty and open, and let
$\Lambda$ be a finite set of primes. Fix a geometric generic
point $\bar\eta$ and continuous representations
\[
 \rho_\ell:\pi_1(U',\bar\eta)\longrightarrow
                \mathrm{GL}_{d_\ell}(\Q_\ell),\qquad \ell\in\Lambda .
\]
There exists a thin subset $\mathcal E\subset\Q$ containing
$\Q\setminus U'(\Q)$ such that for every $x\notin\mathcal E$
in $\Q$ and every $\ell\in\Lambda$,
\[
 \rho_\ell\big(x_*\Gal(\overline\Q/\Q)\big)
       =\rho_\ell\big(\pi_1(U',\bar\eta)\big).
\]
Here $x_*$ is defined using an étale path to $\bar\eta$.
For all integers $N\ge1$ one has
$\#(\mathcal E\cap\{1,\ldots,N\})
            \ll_{U',(\rho_\ell)_\ell}\sqrt N\log(2N)$.
\end{lem}
\begin{proof}\label{proof:loc25}\phantomsection\label{idx:st20}
Fix one prime. The image $\Gamma$ is compact and stabilizes a lattice. Indeed the orbit of any lattice is finite by openness of its stabilizer and compactness, and the sum over that orbit works. In an integral basis let $\Gamma_a$ denote the kernel modulo $\ell^a$. For $a\ge2$ the map
\[
 \Gamma_a/\Gamma_{a+1}\hookrightarrow M_d(\F_\ell),\qquad
 1+\ell^a X\longmapsto X\bmod\ell
\]
is an additive injection, where $d$ is the rank. Its images form an increasing sequence of subspaces, since
\[
 (1+\ell^a X)^\ell\equiv 1+\ell^{a+1}X\pmod{\ell^{a+2}}.
\]
Indeed the terms of order at least two have valuation at least $2a\ge a+2$, including for $\ell=2$. These subspaces eventually stabilize by finite dimension. Fix $a$ after stabilization. To
record the lifting step, let $D_b$ denote the image in
$M_d(\F_\ell)$ at level $b$. For every $b\ge a$ the power
map on representatives induces
\[
 \Gamma_b/\Gamma_{b+1}\longrightarrow
        \Gamma_{b+1}/\Gamma_{b+2},
        \qquad [1+\ell^b X]\longmapsto[1+\ell^{b+1}X].
\]
In the displayed coordinates this is the inclusion
$D_b\subseteq D_{b+1}$, hence it is bijective because both
equal $D_a$. In particular the assertion at all subsequent
levels follows from one stabilized image, without assuming
that the congruence filtration of $\Gamma$ is the full
filtration of the ambient linear group.

Suppose a closed subgroup $\Gamma'\subset\Gamma$ maps onto $\Gamma/\Gamma_{a+1}$. Lifting the classes of $\Gamma_a$ gives surjectivity of $\Gamma'\cap\Gamma_a$ onto $\Gamma_a/\Gamma_{a+1}$. Taking successive $\ell$th powers then gives surjectivity of $\Gamma'\cap\Gamma_b$ onto every $\Gamma_b/\Gamma_{b+1}$ for $b\ge a$. Given a lift correct modulo $\ell^b$, multiply it by such an element to correct the error modulo $\ell^{b+1}$. Thus $\Gamma'$ is dense in $\Gamma$ and closed, so equals $\Gamma$. Explicitly, for target $\gamma$ and approximation $\gamma_b'\in\Gamma'$ let $\varepsilon_b=(\gamma_b')^{-1}\gamma\in\Gamma_b$. Choose $\delta_b\in\Gamma'\cap\Gamma_b$ with $\delta_b^{-1}\varepsilon_b\in\Gamma_{b+1}$. Setting $\gamma'_{b+1}=\gamma'_b\delta_b$ gives the convergent sequence of approximations. This proof gives existence of a suitable finite quotient and no uniform bound on its level.

The quotient $\Gamma/\Gamma_{a+1}$ defines a connected finite étale Galois cover of $U'$. It is integral over $\Q$ because it is connected and smooth. Its geometric connectedness is unnecessary. By \cite[Proposition~3.3.1]{Ser} the fibre over a rational point outside a thin set is connected. On the geometric fibre the quotient group acts regularly, so transitivity of the specialized image is equivalent to surjectivity to this quotient. The image is compact and the preceding argument gives equality with $\Gamma$. Equivalently, a defective image would give a rational point above the parameter on a quotient cover by a proper subgroup, of degree at least two. More explicitly if $Q=\Gamma/\Gamma_{a+1}$, the bad points lie in
\[
 \bigcup_{J<Q\ \mathrm{proper}}\operatorname{im}\big((\widetilde U'/J)(\Q)\longrightarrow U'(\Q)\big).
\]
A point with specialized image in a conjugate of $J$ fixes a coset in $Q/J$, hence supplies a rational point in this fibre of the quotient. Each quotient is integral of degree $[Q:J]\ge2$ and there are finitely many subgroups. Conversely,
a rational point on this quotient above $x$ gives a
Galois-fixed coset $uJ$, so the image of the specialized
group in $Q$ lies in $uJu^{-1}$. This description works for
a cover with a nontrivial constant subextension as well. If
$Q$ is trivial the union over proper subgroups is empty.
Conjugating $x_*$ by a different choice of path preserves
the condition of having full image.

Take the union of these exceptional sets for $\ell\in\Lambda$
and add the finitely many omitted rational points. The result
is thin in $\mathbb A^1(\Q)$. Applying the estimate of
S.~D.~Cohen in \cite[Theorem~3.4.4]{Ser} with one variable
to this fixed thin set gives the claimed bound. The implicit
constant may depend on the finite quotients at all selected
primes.
\label{idx:en20}\end{proof}

\begin{proof}[Proof of Theorem~\ref{F}]\label{proof:loc26}\phantomsection\label{idx:st21}
\emph{Step 1. Formulation with a finite set of constants.}
Write $E=\overline\Q_\ell$ for the moment and work at one
$\ell\in\Lambda$. For a finite set $C$ of distinct smooth
nonzero rational labels, let $G_{C,\ell}$ be the connected
group of the constant representation on the Tate line, the
Fermat summands and all the summands of the labels in $C$.
We will maintain the pair of conditions
\[
 \begin{aligned}
 \pr_{(V_t)_{t\in C}}(G_{C,\ell})
       &\supseteq \prod_{t\in C}\Sp(V_t),\\
 \Phi_C=(m,v_0,w_0,(w_t)_{t\in C}):
 G_{C,\ell}&\longrightarrow\mathbb A_E^{3+|C|}
       \quad\text{is dominant}.
 \end{aligned}                                      \tag{$\dagger$}\label{eq:jointIV}
\]
For the empty list the first assertion is vacuous and the
second is Lemma~\ref{lem:fermat}. The use of $V_0$ in the
constant representation makes no difference to that lemma,
since $q_0^*$ identifies it with $S_0$ on the connected group.
Starting from
these two assertions for $C$, we prove that one simultaneous specialization adds all $r$
new labels while preserving both assertions.

\smallskip
\noindent\emph{Step 2. The family over the parameter line.}
Remove from $U_c$ the zeros of $p_i$, $p_i-t$ for $t\in C$
and $p_i-p_j$ for $i\ne j$. None is the zero function, by
nonconstancy and \eqref{eq:contactIV}. This removes finitely
many points and leaves an open $U_C$. Its fundamental group
surjects onto that of $U_c$, since restricting a connected
finite étale cover to a nonempty open preserves connectedness
on a normal integral curve. Let $G_{*,\ell}$ be the connected
group on this open for the direct sum of the constant
representation and both moving families for every $p_i$.
The projection
\[
             \pi:G_{*,\ell}\longrightarrow G_{C,\ell}
\]
is onto. Indeed $U_C$ is geometrically connected, so absolute
Galois acts through the full quotient on constants. Passing to
identity components preserves surjectivity by the finite-index
argument in Lemma~\ref{lem:spread}. In the identity component of the kernel
of this projection Lemma~\ref{lem:translate} supplies the
independent geometric subgroups $K_i$. In particular
\[
  \pr_{(V_{p_i})_i}(\ker\pi)\supseteq
                   \prod_{i=1}^r\Sp(V_{p_i}).
\]
If $C\ne\varnothing$, choose any old symplectic tuple,
lift it first to $G_{C,\ell}$ by \eqref{eq:jointIV} and then to an element
$g\in G_{*,\ell}$. The common multiplier is $m(g)^3=1$,
as one sees on any old factor. Thus $g|_{V_{p_i}}$ is
symplectic for every $i$. Given prescribed new symplectic
entries $s_i$, multiply $g$ on the right by an element of
$\ker\pi$ with entries $(g|_{V_{p_i}})^{-1}s_i$.
This gives the desired full tuple. If $C=\varnothing$ use
the kernel directly. Independently, the last assertion of
Lemma~\ref{lem:translate} applied to $\Phi_C$ gives
\[
 \overline{\big(\Phi_C\circ\pi,w_{p_1},\ldots,w_{p_r}\big)
                      (G_{*,\ell})}
          =\mathbb A_E^{3+|C|+r}.
\]
Here and below the bar on an image means Zariski closure.
This uses joint variation of the complementary traces over
the same constants.

\smallskip
\noindent\emph{Step 3. A single exceptional set for the selected primes.}
For every $\ell\in\Lambda$ use the full direct sum just
described, defined with $\Q_\ell$ coefficients before splitting
characters. Let $\Gamma_\ell$ denote its compact image, and
$Q_\ell^{\rm fin}$ the finite quotient constructed in
Lemma~\ref{lem:hilbert}. For the corresponding cover
$\widetilde U_{\ell}\to U_C$ put
\[
 \mathcal E_C=(\mathbb A^1\setminus U_C)(\Q)\ \cup\
 \bigcup_{\ell\in\Lambda}\ \bigcup_{J\subsetneq Q_\ell^{\rm fin}}
 \operatorname{im}\big((\widetilde U_{\ell}/J)(\Q)
                               \longrightarrow U_C(\Q)\big),
\]
where $J$ runs over proper subgroups. This is a finite union
of thin sets. For $x\in\Q\setminus\mathcal E_C$ the specialized
compact image at each selected prime is $\Gamma_\ell$ after
transport along a path, by the lifting argument of that lemma.
The paths identify the marked summands. The invariant projector
is the average over $H$ and is unchanged by any permutation
of $H$ induced by arithmetic transport. Alternatively, adjoining
$\mu_5$ changes the fundamental group images by finite index
and preserves their connected closures. Thus the two assertions
in \eqref{eq:jointIV} hold at every selected prime with
\[
                     C'=C\cup\{p_1(x),\ldots,p_r(x)\}.
\]
All the labels are smooth, nonzero and pairwise distinct even
modulo fifth roots of unity, since taking fifth powers is
injective on $\Q$. By Lemma~\ref{lem:hilbert},
\[
 \#\big(\mathcal E_C\cap[1,N]\cap\Z\big)
       =O_{C,p_1,\ldots,p_r,\Lambda}(\sqrt N\log(2N)).
\]
Taking $C=\varnothing$ gives the asserted exceptional set.
Only separate fullness of the images at the finitely many
primes has been used. In detail if
$\rho_{\ell,x}$ denotes the transported specialization and
$\rho_\ell$ the representation over $U_C$, then
\[
 \begin{aligned}
 G_{C',\ell}
   &=\overline{\rho_{\ell,x}(\Gal(\overline\Q/\Q))}^{\,\circ}\\
   &=\overline{\rho_\ell(\pi_1(U_C))}^{\,\circ}=G_{*,\ell}.
 \end{aligned}
\]
Both equalities are in the group of the identified direct
sum after passage to algebraic coefficients. In particular each polynomial trace identity on the
marked sum holds on one connected group if and only if it
holds on the other. No assertion about the closure of the
simultaneous image in an adelic product is needed.

\smallskip
\noindent\emph{Step 4. The passage from traces to classes.}
Take one prime in the nonempty set $\Lambda$. By the first
assertion of \eqref{eq:jointIV} for $C'$ and Lemma~\ref{lem:groups},
independent symplectic translations vary $v_t$ for $t\in C'$
while fixing all coordinates of $\Phi_{C'}$. For any starting
element each new trace takes infinitely many values by the
matrix-span argument of Lemma~\ref{lem:fibres}. A polynomial
in these trace variables vanishing on the resulting product
of infinite sets must have all coefficients zero at the fixed
coordinates. Their joint density in \eqref{eq:jointIV} then makes every
coefficient identically zero. We obtain density in
$3+2|C'|$ coordinates. To see exactly how this gives the
claimed ring statement, the inverse trace change of variables
at each $t\in C'\cup\{0\}$ is
\[
 \begin{aligned}
 v_t&=1+101m+101m^2+m^3-F_{W_t},\\
 w_t&=F_{W_t}-F_{D_t}-100m-100m^2 .
 \end{aligned}
\]
Together with \eqref{eq:fd}--\eqref{eq:fw} this is a
polynomial automorphism with the Tate coordinate fixed.
Lemma~\ref{lem:spread} would send a relation in $\Kvar$
to a polynomial vanishing on this dense image. Since
$\Z\hookrightarrow E$ is injective, every coefficient would
be zero.

\smallskip
\noindent\emph{Step 5. Iteration and adjoining parameters.}
Start with $C=\varnothing$. After $j$ choices take
$C=\{p_i(x_b):1\le i\le r,\ 1\le b\le j\}$, which by
induction satisfies \eqref{eq:jointIV} at all selected primes.
For a prescribed class $a\bmod b$ with $b\ge1$,
put
\[
 A_{a,b}(N)=\#\{n:1\le n\le N,\ n\equiv a\bmod b,\
                                  n\notin\mathcal E_C\}.
\]
Counting integers in the progression before removing the
exceptional set gives a constant $K_C$ depending on $C$,
the functions and $\Lambda$, with
\[
 A_{a,b}(N)\ \ge\ \left\lfloor\frac Nb\right\rfloor
                     -K_C\sqrt N\log(2N).
\]
This lower bound tends to infinity with all earlier choices
and $b$ fixed, since $\log(2N)/\sqrt N\to0$.
Choose one larger than every previous choice and apply
Steps~2--4. Each finite sublist lies in a finite initial union,
so projection preserves the group assertion and restriction
of variables preserves independence. In particular the choice
$r=1$, $p_1(x)=x$ gives an increasing sequence of positive
integer labels.

Finally take any finite sublist of the extra algebraically
independent parameters. Their geometric groups over the
rational constants act on the separate factors by the product
construction in Step~6 of Lemma~\ref{lem:groups}. They give
the required symplectic projections in the kernel of the
map to the constants. The multiplier argument of Step~2
applies again. The trace variation argument in the proof of
Theorem~\ref{D} gives joint density over the fixed coordinates
$\Phi_C$, and Step~4 gives independence. Every polynomial
uses only finitely many variables, which proves the assertion
for arbitrary cardinalities.

In particular the thin set chosen at a given step is
independent of the later choice of algebraically independent
parameters. Their adjunction takes place over the specialized
constants, so it requires no further exclusion of rational
points in that step.
\label{idx:en21}\end{proof}

One may also replace all $p_i(x)$ simultaneously by $p_i(f(x))$ for a fixed nonconstant $f\in\Q(x)$, with a constant in the estimate depending on $f$. Indeed over the generic point this is a finite extension of parameter fields, preserving the connected algebraic group by Lemma~\ref{lem:spread}. Equivalently one may remove branch points to obtain a finite étale map of nonempty opens and a subgroup of finite index. Apply Lemma~\ref{lem:hilbert} anew on the source line to these composed families. This avoids any inference that the inverse image of a thin set must be thin.

\subsection*{Dominant parametrizations and rational heights}
We prove the multidimensional assertion of the introduction. Take integers $d\ge r\ge1$ and a dominant rational map
\[
 f=(f_1,\ldots,f_r)\colon\mathbb A^d_\Q\dashrightarrow\mathbb A^r_\Q .
\]
Remove the poles, the individual loci $f_i=0$, $f_i^5=1$ and all equalities $f_i^5=f_j^5$ for $i\ne j$. Each removal is proper by dominance. Over the remaining open $U'$ take the same joint representations as in Theorem~\ref{F}, with $t_i=f_i$. At the generic point the $f_i$ are algebraically independent, so the geometric actions in Lemmas~\ref{lem:groups} and~\ref{lem:onew} on independent parameters give the required symplectic projections and trace variation over $\Q(f_1,\ldots,f_r)$. They fix the constant summands. The arguments of Theorem~\ref{D} and Section~\ref{sec:fermat} give density including $m,v_0,w_0$. Passage to $\Q(x_1,\ldots,x_d)$ preserves the connected group by Lemma~\ref{lem:spread}, since the extension is finitely generated even for $d>r$. The group is also the connected group over $U'$, since a connected finite étale cover of this normal integral open remains connected at its generic point.

For each selected prime apply the congruence argument of Lemma~\ref{lem:hilbert} unchanged to the compact image of $\pi_1(U')$. Each bad specialization again lies in the image of the rational points of a finite quotient cover of degree at least two. Including the removed proper closed sets gives a thin set in $\mathbb A^d(\Q)$, in the sense of a finite union of such images and proper closed subsets. The full images at all other points give the asserted result by Lemma~\ref{lem:fibres} and its Fermat extension. Cohen's estimate \cite[Theorem~3.4.4]{Ser} bounds the number of excluded integer vectors by
\[
 O_{f,\Lambda}\big(N^{d-1/2}\log(2N)\big)
 \quad\text{in }[-N,N]^d.
\]
For instance $f_i=x_i$ gives density one in independent integer boxes. For $r>1$ the one-variable assertion on full compact images uses its separate local argument, since these curves are never dominant over $\mathbb A^r$.

For a height version replace the $d$ variables by $x_i=a_i/b_i$. This gives a dominant rational map from $\mathbb A^{2d}$ and we apply the assertion just proved there. Each vector of rationals of individual heights at most $N$ has a unique representation with $\gcd(a_i,b_i)=1$, $1\le b_i\le N$ and $|a_i|\le N$. Thus at most $O_{f,\Lambda}(N^{2d-1/2}\log(2N))$ such vectors are exceptional. The total number has order $N^{2d}$. Indeed even among positive pairs in $[1,N]^2$ the number with a common divisor is bounded above by $N^2\sum_{k\ge2}k^{-2}<N^2$, leaving a fixed positive proportion of coprime pairs. For one-parameter lists in Theorem~\ref{F} one obtains the corresponding $O(N^{3/2}\log(2N))$ bound by the same substitution $x=a/b$. In that case start with the connected group already computed in Lemma~\ref{lem:translate} and use the purely transcendental extension $\Q(a/b)\subset\Q(a,b)$ before applying the finite quotient argument in two variables.

\section{Consequences and limits}\label{sec:limits}

The stable birational classification gives cancellation against any common product of factors in the stated range. Theorem~\ref{C} gives the same cancellation for derived equivalence. We can also cancel classes of other varieties.

\begin{cor}[Localization and $\Lef$-equivalence]\label{cor:locIV}
Let $A$ be the polynomial subring in Theorem~\ref{thm:fullring}
and let $S\subset A\setminus\{0\}$ be any multiplicative subset.
Then $S^{-1}A\to S^{-1}\Kvar$ is injective. For the products
$X,Y$ with fixed models as in Theorem~\ref{C}, equality after inverting $\Lef$
or after inverting all the classes $[\mathrm{GL}_n]$, $n\ge1$,
is equivalent to $X\simeq Y$.
\end{cor}
\begin{proof}\label{proof:loc27}\phantomsection\label{idx:st106}
If $a/s$ maps to zero, then $ua=0$ in $\Kvar$ for some $u\in S$.
This equality holds in the subring $A$, a domain, so $a=0$.
Choosing the columns of a frame successively gives
$[\mathrm{GL}_n]=\prod_{i=0}^{n-1}(\Lef^n-\Lef^i)$.
Indeed the next column avoids the tautological rank-$i$
subbundle of the trivial rank-$n$ bundle on the space of
independent $i$-tuples. These classes therefore belong to
$A\setminus\{0\}$. Apply injectivity to $[X]-[Y]$ and then
Theorem~\ref{C}.
\label{idx:en106}\end{proof}

Proposition~\ref{prop:graph} makes it possible to test many rational labels without separating every pair of surfaces. Distinct characters of a torus can still satisfy monomial relations. Theorem~\ref{thm:fullring} bypasses that issue for all shared labels. Under \cite[Theorem~A]{PMmon}, even the entire collection of original and mirror classes with rational or transcendental labels is algebraically independent together with $\Lef$, subject only to choosing one representative per fifth power. Any relation would involve only a finite list, to which Theorem~\ref{GIV} applies. The argument gives no automatic symplectic projection for a prescribed collection of algebraic irrational labels.

The reverse-map problem concerns exceptional cohomology, while the trace and degree arguments require only the actions on the indicated spaces. Neither the Hodge conjecture nor an integral Tate surjectivity assertion for the full original pencil is proved or used here.

\subsection*{Cancellation against arbitrary nonempty varieties}

In Corollary~\ref{cor:locIV} the denominators belong to the polynomial ring itself. A different argument allows denominators from outside that ring. An auxiliary variety may even carry copies of the same symplectic representations as the factors being classified.

\begin{thm}[External cancellation]\label{thm:external}
Let $A$ be the polynomial subring of Theorem~\ref{thm:fullring},
under Hypothesis~\ref{hyp:sep} at one prime. Suppose that $b\in\Kvar$
has a finite presentation
\[
 b=\sum_i n_i[Z_i],\qquad n_i\in\Z,\quad \dim Z_i\le d,\quad
 h:=\sum_i n_i h_d(Z_i)\ne0 ,
\]
where $h_d$ counts irreducible components of dimension $d$. Then
\[
              \operatorname{Ann}_{\Kvar}(b)\cap A=0 .
\]
Consequently $A$ embeds in the localization of $\Kvar$ at all
such classes, in particular at the classes of all nonempty complex
varieties. For any nonempty complex variety $Z$ and fixed models
$X,Y$ as in Theorem~\ref{C},
\[
        [Z\times X]=[Z\times Y]\text{ in }\Kvar
                      \quad\Longleftrightarrow\quad X\simeq Y .
\]
\end{thm}
\begin{proof}\label{proof:loc28}
\emph{Step 1. Top components.}
For each $Z_i$ choose disjoint smooth affine dense opens in the
$d$-dimensional components, avoiding all the other components.
Resolve their projective closures by \cite{Hir}, shrinking the opens
if necessary. Each resulting smooth connected projective
$Z_{i,\alpha}$ has dimension $d$. The omitted sets in $Z_i$ and
the new boundaries have smaller dimension. Applying the same
construction to these sets, with points as the initial case,
gives a finite decomposition
\[
 [Z_i]=\sum_{\alpha=1}^{h_d(Z_i)}[Z_{i,\alpha}]
       +\sum_\beta c_{i,\beta}[Y_{i,\beta}],
 \qquad \dim Y_{i,\beta}<d ,
\]
with $c_{i,\beta}\in\Z$ and $Y_{i,\beta}$ smooth projective.
This works for singular, reducible and nonproper $Z_i$.

\smallskip\noindent\emph{Step 2. The leading coefficient is a non-zero-divisor.}
Write $a\in A$ as a signed sum of monomials and suppose $ba=0$.
Expand this relation using Step~1. Choose a single finitely generated
field $F$ as in Lemma~\ref{lem:split}, including the data of the
expanded relation and its Bittner presentation. Enlarge it to
define each top component separately and descend each model
geometrically connected. All calculations below take place in
the single ring $\mathcal K_F$ of that lemma. For a graded lattice
$P$ write $P(u)=\sum_j[P_j]u^j$. Let $P,Q$ be the two direct
sums for the positive and negative terms of $a$, incorporating
powers of $\Lef$ by the shifts $[k]$. Let $B(u)$ be the signed
sum of the graded realizations in Step~1 with weights $n_i$.
Exterior product on the free quotients and Lemma~\ref{lem:split}
give
\begin{equation}\label{eq:topvirtual}
 \begin{aligned}
   (P(u)-Q(u))B(u)&=0 &&\text{in }\mathcal K_F[u],\\
   B(u)&=h\,\tau^d u^{2d}+\sum_{0\le j<2d}B_j u^j,
     &\tau&=[R(-1)] .
 \end{aligned}
\end{equation}
Indeed each $Z_{i,\alpha}$ contributes one top Tate line by the
trace isomorphism. Lower-dimensional terms have no cohomology in
degree $2d$. The calculation only uses smooth projective
realizations. It imposes no splitting on mixed cohomology of $Z_i$.

The line $\tau$ is a unit with inverse its dual. Multiplication
by the nonzero integer $h$ is injective by
\eqref{eq:multcancel}, including when $5\mid h$. If $j$ were the
largest index with $[P_j]-[Q_j]\ne0$, the coefficient of $u^{j+2d}$
in \eqref{eq:topvirtual} would be
\[
              h\tau^d([P_j]-[Q_j])\ne0 .
\]
Thus $[P_j]=[Q_j]$ in every degree. Group completion and
\eqref{eq:multcancel} with $n=1$ give a graded intertwiner
$P\simeq Q$ over $R$. In particular we have retained the
lattices at five throughout, even when $\ell\ne5$.

\smallskip\noindent\emph{Step 3. Detection.}
By Lemma~\ref{lem:spread} the intertwiner respects the connected
group on the original factors. Starting with precisely such an
intertwiner, Steps~1--5 of Theorem~\ref{thm:fullring} force every
coefficient of $a$ to vanish. This deduction uses no action of
that group on any auxiliary variety in Step~1.

Over $\C$ the product of two irreducible varieties is irreducible
and dimensions add. Thus the product of two allowed presentations
has top count $hh'$ in dimension $d+d'$, again nonzero. This
proves multiplicative closure. The case $a=1$ shows that zero
is excluded. An element of $A$ which vanishes in the localization
is annihilated by one such product, so is zero. A nonempty $Z$
has $h_{\dim Z}(Z)>0$. Taking $a=[X]-[Y]$ proves the forward
implication by Theorem~\ref{C}. An isomorphism gives the converse
by taking its product with the identity of $Z$. This finishes
the localization assertion of Theorem~\ref{D}.
\end{proof}

For instance one may cancel a common elliptic curve even though
its topological Euler characteristic is zero. If $C$ is a smooth
connected projective curve, $5[C]-[\mathrm{pt}]$ is also allowed,
with $h=5$. For $[C]-[\PP^1]$ these two leading contributions
cancel, and this presentation gives no conclusion. The theorem
controls the annihilator inside $A$. Zero divisors in the ambient
ring remain possible \cite{Bor}.

\section{Code and reproducibility}
The computational supplement is identified in \cite{ZenodoCode}. The separate archive contains the source programs, input data and runnable instructions. The proofs do not require a repository or a numerical computation. In particular Theorem~\ref{thm:external} follows by formal polynomial comparison and integral cancellation. The finite checks below concern only the indicated special tests.

The check in \texttt{graph\_iv.py} uses Python~3 and its standard library. For each $1\le n\le4$ and $0\le k\le5$ enumerate multisets of $k$ ordered pairs of vertices from $\{1,\ldots,n\}^2$. Insert the row $30e_u+20e_v$ for each pair $(u,v)$, adding the entries for loops. Compare exact elimination with the propagation criterion of Proposition~\ref{prop:graph}. The number of cases and the number of matrices of full row rank are respectively
\[
 \sum_{n=1}^4\sum_{k=0}^5\binom{n^2+k-1}{k}=22483,\qquad 2060 .
\]
Among these cases, $152$ have distinct initial vertices and
weakly increasing endpoints $u\le v$ on every edge. All have
full row rank, in agreement with the triangular minor argument.
The comparison concerns abstract graphs. It neither determines
the isogeny classes of particular Jacobians nor tests equality
in the Grothendieck ring.

The script \texttt{geometry\_checks.py}
uses Python~3.9 or later with assertions enabled. The tests
for this article enumerate $1365$ single-label matches with
all four multiplicities between zero and eight and equal
total dimensions. They check the parity identity
$\nu-|u-v|=2\min(u,v)$ with $\nu=u+v$. The norm test finds
$304$ nonzero elements in the power basis of $\Z[\zeta_5]$
with all four coefficients in $[-6,6]$ and rational relative
norm. It checks the valuations at primes $l\equiv2,3,4\bmod5$.
Neither calculation decides existence of a dominant rational
map in the reverse direction.

\section*{Provenance statement}
The author thanks a colleague for a critical reading and suggestions
on the exposition. A colleague also contributed to the separation argument,
the use of product traces and the discussion of Grothendieck
classes. Claude assisted the contributor. OpenAI Codex assisted
with mathematical review, additional arguments, source checks
and manuscript preparation.

\end{document}